\documentclass[10pt]{amsart}
\usepackage{amssymb,amsmath,booktabs,array}
\usepackage[margin=0.95in]{geometry}
\usepackage{enumitem,needspace}
\setlist{itemsep=1.5pt, topsep=3pt, parsep=0pt}

\usepackage{tikz}
\usetikzlibrary{positioning,shapes.geometric}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}
\hypersetup{
  pdftitle={Bresinsky's problem (1975) has an affirmative answer for three equal-step pairs},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\kk}{\Bbbk}
\newcommand{\edim}{\operatorname{edim}}

\newcommand{\Betti}{\operatorname{Betti}}

\newcommand{\SUP}{S_{\mathrm{UP}}}
\newcommand{\SDN}{S_{\mathrm{DN}}}
\newcommand{\IUP}{\mathcal{I}_{\mathrm{UP}}}
\newcommand{\DUP}{\mathcal{D}_{\mathrm{UP}}}
\newcommand{\IDN}{\mathcal{I}_{\mathrm{DN}}}
\newcommand{\DDN}{\mathcal{D}_{\mathrm{DN}}}
\newcommand{\ZUP}{Z_{\mathrm{UP}}}
\newcommand{\ZDN}{Z_{\mathrm{DN}}}

\title[Bresinsky's problem (1975) for three equal-step pairs]{Bresinsky's problem (1975) has an affirmative answer for three equal-step pairs}
\author{Dave Goel}
\gdef\fnone{\raggedright Expanded version, with further results~\cite{GoelBExp}: \url{https://hexagonmath.org/2611.01490}\spacefactor=3000 }
\gdef\fntwo{\raggedright Theorem~\ref{thm:main} is proved in Lean~4 from Lean's three standard axioms alone, and checked with lake comparator using nanoda~0.4.32: \url{https://github.com/david44hello/paper_bresinsky-1975-problem-e6-equal-step/tree/v2.00/lean}\spacefactor=3000 }

\begin{document}

\maketitle\footnotetext[1]{\fnone}\footnotetext[2]{\fntwo}

\vspace{-10pt}
\begin{center}
\footnotesize First version: November 30, 2026. This version (2.00): December 1, 2026.
\end{center}
\vspace{-6pt}

\begin{abstract}
A numerical semigroup $H = \langle g_0, \dots, g_{e-1} \rangle \subseteq \N$ of embedding dimension $e$ is \emph{symmetric} if its Frobenius number $F = F(H)$ (the largest integer not in $H$) satisfies $z \in H \iff F - z \notin H$ for every integer $z \in \Z$---equivalently, the monomial curve ring $\kk[H] = \kk[t^{g_0}, \dots, t^{g_{e-1}}]$ is Gorenstein. Bresinsky (1975) proved that the minimal presentation cardinality $\rho(H)$ (the fewest equations between sums of generators from which all other equations follow) is at most $5$ for all symmetric $4$-generated numerical semigroups and asked whether $S(e) := \sup\{\rho(H) : H \text{ symmetric},\; \edim(H) = e\}$ is finite for every $e$. In companion papers, we showed that the answer is affirmative for $e = 5$ ($S(5) \le 60$ proved without a computer; $S(5) \le 41$ with a computer check) and negative for every $e \ge 8$ ($S(e) = \infty$), leaving only $e \in \{6, 7\}$ open.

The $e = 8$ family with unbounded $\rho$ consists of four generator pairs sharing a common positive difference $\delta$, raising the question of whether three equal-step pairs already produce unbounded presentations in embedding dimension $e = 6$. We prove by a self-contained, computer-free argument that they do not: every symmetric $6$-generated numerical semigroup whose minimal generators form three equal-step pairs $g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$ satisfies $\rho(H) \le 249$ (the bound is probably far from sharp: the largest value we have found is $22$). A \emph{Betti element} is an element $h \in H$ at which a new relation is needed, meaning that the generators usable in factorizations of $h$ fall into disconnected groups. Using a three-dimensional box-partition duality between the submonoids generated by $g_1, g_3, g_5$ and by $g_0, g_2, g_4$, we establish two sharp structural bounds: at most $3$ Betti elements split into all three pairs, and every contiguous run $h, h + \delta, h + 2\delta, \dots$ of Betti elements splitting into the same two pairs has length at most $3$. All other contributions to $\rho(H)$ are bounded by a fixed constant plus a count in terms of these runs, yielding $\rho(H) \le 249$.\footnotemark[1] These results are verified in Lean.\footnotemark[2]
\end{abstract}

\section{Introduction}

Let $H = \langle g_0, \dots, g_{e-1} \rangle \subseteq \N$ be the set of all sums $a_0 g_0 + \dots + a_{e-1} g_{e-1}$ with integers $a_i \ge 0$ (for example, $\langle 3, 5 \rangle = \{0, 3, 5, 6, 8, 9, 10, \dots\}$). It is a \emph{numerical semigroup} of \emph{embedding dimension} $\edim(H) = e$ when $g_0, \dots, g_{e-1}$ are distinct positive integers with $\gcd(g_0, \dots, g_{e-1}) = 1$ and no generator is a nonnegative integer combination of the others. A \emph{relation} of $H$ is an equality $\sum a_i g_i = \sum b_i g_i$ with nonnegative integers $a_i, b_i$; let $\rho(H)$ denote the cardinality of a minimal presentation of $H$---the fewest relations from which all other relations follow (equivalently, over any field $\kk$, the minimum number of binomial generators of the defining toric ideal of the affine monomial curve ring $\kk[H] = \kk[t^{g_0}, \dots, t^{g_{e-1}}]$). The semigroup $H$ is \emph{symmetric} if its Frobenius number $F(H) := \max(\Z \setminus H)$ satisfies $z \in H \iff F(H) - z \notin H$ for every $z \in \Z$, which by Kunz's theorem~\cite{K70} holds if and only if $\kk[H]$ is Gorenstein.

\begin{figure}[p]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  scale=0.855, transform shape,
  box/.style={draw=black!65, rounded corners=2.5pt, inner sep=2.5pt, align=center},
  hdr/.style={font=\footnotesize\bfseries, align=center}
]
\definecolor{knownGreen}{RGB}{176,220,178}
\definecolor{newGreen}{RGB}{34,122,68}
\definecolor{midGreen}{RGB}{98,176,118}
\definecolor{partialAmber}{RGB}{246,214,132}
\definecolor{failRed}{RGB}{192,52,46}
\definecolor{openGrey}{RGB}{224,226,230}
\definecolor{accentBlue}{RGB}{44,98,162}

\node[fill=knownGreen, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg1) at (0.0, 20.62) {};
\node[right=4pt of lg1, anchor=west] {Previously known};
\node[fill=newGreen, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg2) at (4.55, 20.62) {};
\node[right=4pt of lg2, anchor=west] {New full bound (this paper)};
\node[fill=midGreen, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg3) at (9.65, 20.62) {};
\node[right=4pt of lg3, anchor=west] {Weighted $e = 6$ (expanded~\cite{GoelBExp})};

\node[fill=partialAmber, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg4) at (0.0, 20.08) {};
\node[right=4pt of lg4, anchor=west] {Partial / paired-slot (expanded~\cite{GoelBExp})};
\node[fill=failRed, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg5) at (6.05, 20.08) {};
\node[right=4pt of lg5, anchor=west] {Fails ($S(e) = \infty$)};
\node[fill=openGrey, draw=black!50, minimum width=0.40cm, minimum height=0.25cm] (lg6) at (10.35, 20.08) {};
\node[right=4pt of lg6, anchor=west] {Open};

\node[hdr, anchor=west] at (-0.25, 19.34) {(a) Before and after on Bresinsky's problem (1975) across embedding dimensions $e$};

\node[font=\footnotesize\bfseries, anchor=east, text=black!75] at (0.95, 18.36) {Before};
\node[box, fill=knownGreen, minimum width=1.36cm, minimum height=1.06cm] at (1.72, 18.36) {\textbf{$e = 3$}\\[-1pt]{\scriptsize $S(3) = 2$}};
\node[box, fill=knownGreen, minimum width=1.36cm, minimum height=1.06cm] at (3.20, 18.36) {\textbf{$e = 4$}\\[-1pt]{\scriptsize $S(4) = 5$}};
\node[box, fill=knownGreen, minimum width=2.12cm, minimum height=1.06cm] at (5.06, 18.36) {\textbf{$e = 5$}\\[-1pt]{\scriptsize $S(5) \le 60$~\cite{GoelFocused}}\\[-1pt]{\scriptsize ($\le 41$~\cite{GoelExp})}};
\node[box, fill=openGrey, draw=black!70, minimum width=4.36cm, minimum height=1.06cm] (b_e6) at (8.42, 18.36) {\textbf{$e = 6$: Open}\\[-1pt]{\scriptsize no uniform bound for}\\[-1pt]{\scriptsize $3$ equal-step pairs}};
\node[box, fill=openGrey, minimum width=1.18cm, minimum height=1.06cm] at (11.31, 18.36) {\textbf{$e = 7$}\\[-1pt]{\scriptsize Open}};
\node[box, fill=failRed, text=white, minimum width=2.24cm, minimum height=1.06cm] at (13.14, 18.36) {\textbf{$e \ge 8$}\\[-1pt]{\scriptsize $S(e) = \infty$~\hypersetup{citecolor=white}\cite{GoelFocused}}};

\node[font=\footnotesize\bfseries, anchor=east, text=newGreen!90!black] at (0.95, 16.78) {After};
\node[box, fill=knownGreen, minimum width=1.36cm, minimum height=1.22cm] at (1.72, 16.78) {\textbf{$e = 3$}\\[-1pt]{\scriptsize $S(3) = 2$}};
\node[box, fill=knownGreen, minimum width=1.36cm, minimum height=1.22cm] at (3.20, 16.78) {\textbf{$e = 4$}\\[-1pt]{\scriptsize $S(4) = 5$}};
\node[box, fill=knownGreen, minimum width=2.12cm, minimum height=1.22cm] at (5.06, 16.78) {\textbf{$e = 5$}\\[-1pt]{\scriptsize $S(5) \le 60$~\cite{GoelFocused}}\\[-1pt]{\scriptsize ($\le 41$~\cite{GoelExp})}};

\begin{scope}
  \clip[rounded corners=2.5pt] (6.24, 16.10) rectangle (10.60, 17.46);
  \fill[openGrey] (6.24, 16.96) rectangle (10.60, 17.46);
  \fill[newGreen] (6.24, 16.10) rectangle (10.60, 16.96);
\end{scope}
\draw[draw=black!85, line width=1.1pt, rounded corners=2.5pt] (6.24, 16.10) rectangle (10.60, 17.46);
\draw[black!55, line width=0.5pt] (6.24, 16.96) -- (10.60, 16.96);
\node[font=\scriptsize\bfseries, text=black!85] at (8.42, 17.21) {$e = 6$: general case open};
\node[font=\scriptsize\bfseries, text=white, align=center] at (8.42, 16.53) {$3$ equal-step pairs: $\rho \le 249$\\[-1pt]{\scriptsize (Theorem~\ref*{thm:main})}};

\node[box, fill=openGrey, minimum width=1.18cm, minimum height=1.22cm] at (11.31, 16.78) {\textbf{$e = 7$}\\[-1pt]{\scriptsize Open}};
\node[box, fill=failRed, text=white, minimum width=2.24cm, minimum height=1.22cm] at (13.14, 16.78) {\textbf{$e \ge 8$}\\[-1pt]{\scriptsize $S(e) = \infty$~\hypersetup{citecolor=white}\cite{GoelFocused}}};

\draw[->, >=stealth, line width=1.2pt, newGreen] (8.42, 17.80) -- (8.42, 17.42);

\node[hdr, anchor=west] at (-0.25, 15.66) {(b) Why three equal-step pairs ($e = 6$) cannot diverge like four pairs ($e = 8$), and where they sit in $e = 6$};

\node[box, fill=openGrey, draw=black!60, minimum width=14.50cm, minimum height=0.56cm, anchor=south west] at (0.05, 14.78) {};
\node[font=\scriptsize, align=center, text=black!85] at (7.30, 15.06) {\textbf{Before:} four pairs ($e = 8$) diverge~\cite{GoelFocused,GoelExp}; no uniform bound on $\rho(H)$ was known for the $e = 6$ families below};
\draw[->, >=stealth, line width=1.1pt, newGreen] (3.575, 14.74) -- (3.575, 14.16);
\draw[->, >=stealth, line width=1.1pt, newGreen] (10.975, 14.74) -- (10.975, 14.16);
\node[font=\scriptsize\bfseries, text=newGreen!90!black, anchor=west] at (3.72, 14.45) {After: why $3$ pairs stop};
\node[font=\scriptsize\bfseries, text=newGreen!90!black, anchor=west] at (11.12, 14.45) {After: nested $e = 6$ map};

\begin{scope}[shift={(0.05, 8.20)}]
  \node[box, fill=failRed!10, draw=failRed!80, line width=0.9pt, minimum width=7.05cm, minimum height=2.76cm, anchor=south west] at (0, 3.12) {};
  \node[font=\footnotesize\bfseries, text=failRed!90!black, anchor=north west] at (0.20, 5.76) {Four equal-step pairs ($e = 8$, $H_8(m)$~\cite{GoelFocused,GoelExp})};
  \node[font=\scriptsize, align=flush left, text width=6.60cm, anchor=north west, text=black!88] at (0.20, 5.22) {
    The four odd-indexed generators $g_1, g_3, g_5, g_7$ admit a balanced two-against-two equation ($g_3 + g_5 = g_1 + g_7$):\\[3pt]
    $\bullet$ Repeating it creates arbitrarily long runs of Betti elements;\\[1.5pt]
    $\bullet$ Result: $\rho(H_8(m)) = 10m + 9 \to \infty$ (so $S(8) = \infty$).
  };

  \node[box, fill=newGreen!12, draw=newGreen, line width=1.1pt, minimum width=7.05cm, minimum height=2.92cm, anchor=south west] at (0, -0.02) {};
  \node[font=\footnotesize\bfseries, text=newGreen!90!black, anchor=north west] at (0.20, 2.78) {Three equal-step pairs ($e = 6$, this paper)};
  \node[font=\scriptsize, align=flush left, text width=6.60cm, anchor=north west, text=black!88] at (0.20, 2.24) {
    Among three odd-indexed generators $g_1, g_3, g_5$, every minimal equation isolates one generator on one side:\\[3pt]
    $\bullet$ No $2$-vs-$2$ step; runs hit boundary barriers in $\le 3$ terms;\\[1.5pt]
    $\bullet$ Sharp $K_{\max} \le 3$, $M_3 \le 3 \implies \rho(H) \le 249$ (Thm.~\ref*{thm:main}).
  };
\end{scope}

\begin{scope}[shift={(7.40, 8.20)}]
  \node[box, fill=openGrey, minimum width=7.15cm, minimum height=5.90cm, anchor=south west] at (0, -0.02) {};
  \node[font=\footnotesize\bfseries, anchor=north west, text=black!85] at (0.20, 5.76) {All symmetric $e = 6$ (general): \textbf{OPEN}};

  \node[box, fill=partialAmber!85, minimum width=6.75cm, minimum height=4.84cm, anchor=south west] at (0.20, 0.14) {};
  \node[font=\scriptsize\bfseries, anchor=north west, text width=6.35cm, align=flush left, text=black!85] at (0.36, 4.88) {Single four-sum ($g_0{+}g_3 = g_1{+}g_2$, arb.\ $g_4, g_5$)~\cite{GoelBExp}:\\[-1pt]{\normalfont paired-slot relations bounded; total $\rho$ still open}};

  \node[box, fill=midGreen!75, minimum width=6.35cm, minimum height=3.48cm, anchor=south west] at (0.40, 0.30) {};
  \node[font=\scriptsize\bfseries, anchor=north west, text width=5.95cm, align=flush left, text=black!90] at (0.56, 3.70) {One weighted pair ($D \ge 1$)~\cite{GoelBExp}:\\[2pt]{\normalfont $g_0$ weighted: $\rho \le 37D{+}336$;\; $g_5$: $\rho \le 36D{+}333$}};

  \node[box, fill=newGreen, text=white, draw=black!75, line width=1pt, minimum width=5.95cm, minimum height=2.04cm, anchor=south west] at (0.60, 0.46) {};
  \node[text=white, text width=5.65cm, align=center] at (3.575, 1.48) {
    {\footnotesize\bfseries Three Equal-Step Pairs}\\[-1pt]
    {\footnotesize\bfseries ($e\,{=}\,6$, this paper)}\\[3pt]
    {\scriptsize $g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$\\[2pt]
    \textbf{Full $\rho(H) \le 249$}\quad (sharp $K_{\max} \le 3$, $M_3 \le 3$)}
  };
\end{scope}

\node[hdr, anchor=west] at (-0.25, 7.42) {(c) Inside three equal-step pairs ($e = 6$): the four counts adding to $249$, and maximum run length $K$};

\begin{scope}[shift={(0.05, 0.55)}]
  \node[box, fill=openGrey, draw=black!60, minimum width=7.05cm, minimum height=0.64cm, anchor=south west] at (0, 5.75) {};
  \node[font=\scriptsize, align=center, text=black!85] at (3.525, 6.07) {\textbf{Before:} no uniform bound known on $\rho(H)$};

  \draw[->, >=stealth, line width=1.1pt, newGreen] (3.525, 5.72) -- (3.525, 5.28);
  \node[font=\footnotesize\bfseries, anchor=west, text=newGreen!90!black] at (0, 5.00) {After (Thm.~\ref*{thm:main}): four buckets ($\le 249$):};

  \node[anchor=west, font=\scriptsize] at (0, 4.34) {Non-matched types + $3$ special $4$-sums (Sec.~\ref*{sec:nonmatched})};
  \fill[accentBlue!75, rounded corners=1.5pt] (0, 3.80) rectangle (1.98, 4.12);
  \node[right, font=\scriptsize\bfseries] at (2.04, 3.96) {$\le 60$};

  \node[anchor=west, font=\scriptsize] at (0, 3.30) {Two-pair slots $\{2i,2i{+}1\}\mid\{2j,2j{+}1\}$ (Sec.~\ref*{sec:walk_c6})};
  \fill[accentBlue!75, rounded corners=1.5pt] (0, 2.76) rectangle (2.67, 3.08);
  \node[right, font=\scriptsize\bfseries] at (2.73, 2.92) {$\le 27 K_{\max} \le 81$};

  \node[anchor=west, font=\scriptsize] at (0, 2.26) {Pair-quadruple slots $\{2i,2i{+}1\}\mid\text{rest}$ (Sec.~\ref*{sec:walk_c6})};
  \fill[accentBlue!75, rounded corners=1.5pt] (0, 1.72) rectangle (3.37, 2.04);
  \node[right, font=\scriptsize\bfseries] at (3.43, 1.88) {$\le 27 K_{\max} + 21 \le 102$};

  \node[anchor=west, font=\scriptsize] at (0, 1.22) {Three-pair $\{0,1\}\mid\{2,3\}\mid\{4,5\}$ (Sec.~\ref*{sec:three_pair})};
  \fill[accentBlue!75, rounded corners=1.5pt] (0, 0.68) rectangle (0.20, 1.00);
  \node[right, font=\scriptsize\bfseries] at (0.28, 0.84) {$\le 2 M_3 \le 6$ (sharp)};

  \draw[thick, black!60] (0, 0.36) -- (6.5, 0.36);
  \node[anchor=west, font=\footnotesize\bfseries, text=newGreen] at (0, 0.04) {Total: $\rho(H) \le 60 + 81 + 102 + 6 = 249$};
\end{scope}

\begin{scope}[shift={(7.40, 0.55)}]
  \node[box, fill=openGrey, draw=black!60, minimum width=7.15cm, minimum height=0.64cm, anchor=south west] at (0, 5.75) {};
  \node[font=\scriptsize, align=center, text=black!85] at (3.575, 6.07) {\textbf{Before:} no bound on run length $K$};

  \draw[->, >=stealth, line width=1.1pt, newGreen] (3.575, 5.72) -- (3.575, 5.28);
  \node[font=\footnotesize\bfseries, anchor=west, text=newGreen!90!black] at (0, 5.00) {After (Secs.~\ref*{sec:CBA_BB}--\ref*{sec:AA}): max run length ($K_{\max} \le 3$):};

  \node[font=\scriptsize\bfseries, text=black!75] at (4.35, 4.58) {Why the run stops at its upper end};
  \node[font=\scriptsize\bfseries] at (2.55, 4.22) {Type \textup{A}};
  \node[font=\scriptsize\bfseries] at (4.35, 4.22) {Type \textup{B}};
  \node[font=\scriptsize\bfseries] at (6.15, 4.22) {Type \textup{C}};

  \node[font=\scriptsize\bfseries, text=black!75, rotate=90] at (0.18, 2.52) {Lower end stop};
  \node[font=\scriptsize\bfseries, anchor=east] at (1.58, 3.50) {Type \textup{A}};
  \node[font=\scriptsize\bfseries, anchor=east] at (1.58, 2.52) {Type \textup{B}};
  \node[font=\scriptsize\bfseries, anchor=east] at (1.58, 1.54) {Type \textup{C}};

  \node[box, fill=newGreen, text=white, minimum width=1.68cm, minimum height=0.84cm] at (2.55, 3.50) {\textbf{$K \le 3$}\\[-1pt]{\scriptsize sharp (Sec.~\ref*{sec:AA})}};
  \node[box, fill=newGreen, text=white, minimum width=1.68cm, minimum height=0.84cm] at (4.35, 3.50) {\textbf{$K \le 3$}\\[-1pt]{\scriptsize sharp (Sec.~\ref*{sec:CBA_BB})}};
  \node[box, fill=knownGreen, minimum width=1.68cm, minimum height=0.84cm] at (6.15, 3.50) {\textbf{$K \le 1$}\\[-1pt]{\scriptsize (Sec.~\ref*{sec:CBA_BB})}};

  \node[box, fill=newGreen, text=white, minimum width=1.68cm, minimum height=0.84cm] at (2.55, 2.52) {\textbf{$K \le 3$}\\[-1pt]{\scriptsize sharp (Sec.~\ref*{sec:CBA_BB})}};
  \node[box, fill=midGreen, text=white, minimum width=1.68cm, minimum height=0.84cm] at (4.35, 2.52) {\textbf{$K \le 2$}\\[-1pt]{\scriptsize sharp (Sec.~\ref*{sec:CBA_BB})}};
  \node[box, fill=knownGreen, minimum width=1.68cm, minimum height=0.84cm] at (6.15, 2.52) {\textbf{$K \le 1$}\\[-1pt]{\scriptsize (Sec.~\ref*{sec:CBA_BB})}};

  \node[box, fill=knownGreen, minimum width=1.68cm, minimum height=0.84cm] at (2.55, 1.54) {\textbf{$K \le 1$}\\[-1pt]{\scriptsize (Sec.~\ref*{sec:CBA_BB})}};
  \node[box, fill=knownGreen, minimum width=1.68cm, minimum height=0.84cm] at (4.35, 1.54) {\textbf{$K \le 1$}\\[-1pt]{\scriptsize (Sec.~\ref*{sec:CBA_BB})}};
  \node[box, fill=knownGreen, minimum width=1.68cm, minimum height=0.84cm] at (6.15, 1.54) {\textbf{$K \le 1$}\\[-1pt]{\scriptsize (Sec.~\ref*{sec:CBA_BB})}};

  \node[font=\scriptsize, align=left, anchor=west, text=black!85] at (0.0, 0.56) {
    $K$ = number of terms in a run $h, h+\delta, \dots, h+(K-1)\delta$.\\[1pt]
    \textup{A}: missing pair enters;\quad \textup{B}: single-generator multiple;\quad \textup{C}: inter-pair edge.
  };
\end{scope}

\end{tikzpicture}
\caption{Before-and-after landscape of Bresinsky's problem (1975) in embedding dimension $e = 6$ (the color legend applies to Panels~(a)--(b)). (a)~Before and after across embedding dimensions $e$: Theorem~\ref{thm:main} proves $\rho(H) \le 249$ for three equal-step pairs, while the unrestricted problems in $e = 6$ and $e = 7$ remain open; $S(e)$ is finite for $e \le 5$~\cite{H70,B75a,GoelFocused,GoelExp} and infinite for $e \ge 8$~\cite{GoelFocused,GoelExp} (at $e = 8$ through the $4$-pair family $H_8(m)$). (b)~Left: why three equal-step pairs ($e = 6$) lack the balanced two-against-two equation behind divergence at $e = 8$; right: where the family settled here ($S_{\mathrm{CS}}(6) \le 249$) sits inside all symmetric $e = 6$ semigroups---in the expanded version~\cite{GoelBExp} (Remark~\ref{rem:scope}), the green weighted families have full bounds for each fixed $D$, the yellow single-four-sum family has paired-slot bounds, and the grey box is the unrestricted open problem. (c)~Inside constant-step $e = 6$: the four counts (drawn to scale) adding up to $\rho(H) \le 249$, and the run-length limits $K \le 1, 2, 3$ across all $9$ pairs of lower/upper stop types (\textup{A}, \textup{B}, \textup{C}), attained for \textup{AA}, \textup{AB}, \textup{BA}, and \textup{BB}.}
\label{fig:b_survey}
\end{figure}

In 1975, Henrik Bresinsky~\cite{B75a,B75b} posed \emph{Bresinsky's problem}~\cite{B75a} (highlighted as Problem~17 in Moscariello and Sammartano's open-problems survey~\cite{MS25b}, where it is described as ``arguably the oldest open problem in the theory of numerical semigroups''): is
\[
S(e) := \sup\{\rho(H) : H \text{ symmetric},\; \edim(H) = e\} < \infty
\]
for every $e \ge 2$? Alongside Herzog's classical bound $S(3) = 2$~\cite{H70}, Bresinsky~\cite{B75a,B75b} proved a striking dichotomy in embedding dimension $e = 4$: although $\rho$ is unbounded among arbitrary $4$-generated numerical semigroups, symmetry forces $\rho(H) \in \{3, 5\}$, giving $S(4) = 5$. In the first open dimension $e = 5$, Bresinsky~\cite{B79} proved the sharp partial affirmative bound $\rho(H) \le 13$ whenever four distinct generators satisfy a four-sum relation $g_i + g_j = g_k + g_\ell$ (see also~\cite[Theorem~12]{MS25b}), noting that such a relation appeared in all examples then known to him with arbitrarily large minimal presentations~\cite[p.~161]{B79}. In our posted companion preprints~\cite{GoelFocused,GoelExp}, we settled Bresinsky's problem affirmatively for all symmetric $e = 5$ semigroups, proving $S(5) \le 60$ computer-free~\cite[Theorem~1.5]{GoelFocused} and $S(5) \le 41$ computer-certified~\cite[Theorem~1.7 and Section~8]{GoelExp}, and negatively for all $e \ge 8$, proving $S(e) = \infty$~\cite[Theorem~1.1]{GoelFocused}.

\begin{table}[t]
\centering
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}llll@{}}
\toprule
\textbf{Component / Walk Type} & \textbf{Proved Bound} & \textbf{Proof or attaining example ($\langle g_0, \dots, g_5 \rangle$, $\delta$, $F$)} & \textbf{Ref.} \\
\midrule
\multicolumn{4}{@{}l}{\emph{(1) Four presentation-budget counts adding up to $249$}} \\
Non-matched + $3$ special $4$-sums & $\Delta\rho \le 60$ & Across all $10$ non-matched partition types & Sec.~\ref{sec:nonmatched} \\
Two-pair ($\{2i,2i{+}1\}\mid\{2j,2j{+}1\}$) & $\Delta\rho \le 27 K_{\max} \le 81$ & $\le 3$ chains/slot, $\le 3$ walks/chain & Prop.~\ref{prop:twopair_budget} \\
Pair-quadruple ($\{2i,2i{+}1\}\mid\text{rest}$) & $\Delta\rho \le 27 K_{\max} + 21 \le 102$ & $3$-way reduction to two-pair walks & Thm.~\ref{thm:c6_sharp} \\
Three-pair $M_3(H)$ & $M_3 \le 3$ ($\Delta\rho \le 6$, sharp) & $\langle 112, 143, 80, 111, 140, 171 \rangle$, $\delta=31$, $F=881$ & Thm.~\ref{thm:o12_sharp} \\
\midrule
\multicolumn{4}{@{}l}{\emph{(2) Maximum length $K$ of a two-pair walk (giving $K_{\max} \le 3$)}} \\
Walk with \textup{C}-stop (5 types) & $K \le 1$ & All \textup{CC}, \textup{CA}, \textup{AC}, \textup{CB}, \textup{BC} & Prop.~\ref{prop:c_kill} \\
\textup{BB} walk (doubly boundary) & $K \le 2$ (sharp) & $\langle 40, 79, 114, 153, 24, 63 \rangle$, $\delta=39$, $F=323$ & Prop.~\ref{prop:bb_sharp} \\
\textup{BA} / \textup{AB} walk (half-stopped) & $K \le 3$ (sharp) & \textup{BA}: $\langle 112,125,132,145,64,77 \rangle$, $\delta=13$, $F=707$ & Prop.~\ref{prop:ba_sharp} \\
 & & \textup{AB}: $\langle 57,64,77,84,73,80 \rangle$, $\delta=7$, $F=407$ & Prop.~\ref{prop:ba_sharp} \\
\textup{AA} walk (doubly exterior) & $K \le 3$ (sharp) & $\langle 80, 91, 88, 99, 100, 111 \rangle$, $\delta=11$, $F=605$ & Thm.~\ref{thm:aa_sharp} \\
\midrule
\textbf{Global constant-step bound} & \textbf{$\rho(H) \le 249$} & \textbf{Unconditional, computer-free ($S_{\mathrm{CS}}(6) \le 249$)} & \textbf{Thm.~\ref{thm:main}} \\
\bottomrule
\end{tabular}
\vspace{4pt}
\caption{Summary of the four presentation-budget counts ($\Delta\rho$ denotes each bucket's contribution to $\rho(H)$), the walk-length and three-pair ceilings, and, for each bound marked sharp, an explicit semigroup attaining it (we do not claim that $249$ is attained).}
\label{tab:b_summary}
\end{table}

Only two dimensions remain between uniform finiteness and unbounded divergence: $e = 6$ and $e = 7$. The $e = 8$ counterexample family $H_8(m)$ ($m \ge 2$)~\cite[Theorem~1.1]{GoelFocused} splits its eight generators into four pairs sharing a common positive step $g_{2i+1} - g_{2i} = \delta$. Its unbounded minimal presentation cardinality $\rho(H_8(m)) = 10m + 9$~\cite[Theorem~1.6 and Section~7]{GoelExp} arises from arbitrarily long step-$\delta$ runs of Betti elements (the elements of $H$ where new relations are needed). This poses a natural test in dimension $e = 6$: can three equal-step pairs $g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$---which satisfy three simultaneous four-sum relations $g_0 + g_3 = g_1 + g_2$, $g_0 + g_5 = g_1 + g_4$, and $g_2 + g_5 = g_3 + g_4$---already support arbitrarily long runs? The underlying geometric obstruction is clean: with four pairs at $e = 8$, the four odd-indexed generators $g_1, g_3, g_5, g_7$ can satisfy a balanced two-against-two equation $g_3 + g_5 = g_1 + g_7$ (relation vector $(-1, +1, +1, -1)$), and repeating it produces arbitrarily long runs. With three pairs at $e = 6$, every minimal equation among the three odd-indexed generators $g_1, g_3, g_5$ isolates one generator on one side (sign pattern $(-, +, +)$ or $(-, +, 0)$ up to order and sign), so there is no two-against-two step to repeat; in the proof this is what forces every run against the coordinate axes after at most three terms.

In this paper we turn that three-dimensional obstruction into an explicit, unconditional, computer-free upper bound. Call a $6$-generated numerical semigroup $H$ \emph{constant-step} (or \emph{three-pair equal-step}) if its minimal generating set can be labelled as $\{g_0, g_1, g_2, g_3, g_4, g_5\}$ (not necessarily increasing as a $6$-tuple) so that
\[
g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0.
\]
The family includes the semigroups generated by six integers in arithmetic progression, whose minimal graded free resolutions are known explicitly~\cite{GSS13}; the three pairs in Theorem~\ref{thm:main} need not form a progression. Let $S_{\mathrm{CS}}(6) := \sup\{\rho(H) : H \text{ symmetric, constant-step, } \edim(H) = 6\}$. To state our main theorem cleanly, recall that for each $h \in H \setminus \{0\}$, its \emph{Rosales graph} $G_h$ has vertex set $V_h := \{i \in \{0, \dots, 5\} : h - g_i \in H\}$ with an edge $i \sim j$ ($i \ne j$) whenever $h - g_i - g_j \in H$, and $h$ is a \emph{Betti element} if $G_h$ has $c(h) \ge 2$ connected components (Section~\ref{sec:prelim}). Call $\{0, 1\}, \{2, 3\}, \{4, 5\}$ the \emph{matched pairs}, call one concrete component partition of $G_h$ (such as $\{0, 1\} \mid \{4, 5\}$) a \emph{slot}, and call any edge between two distinct matched pairs an \emph{inter-pair edge} (a \emph{mixed inter-pair edge} when joining an even and an odd index). A \emph{two-pair Betti element} has $G_h$ partitioned as two isolated matched pairs $\{2i, 2i+1\} \mid \{2j, 2j+1\}$, and a \emph{three-pair Betti element} has partition $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$; let $M_3(H)$ be the number of three-pair Betti elements. A \emph{two-pair walk} (a \emph{run} in the abstract and in Figure~\ref{fig:b_survey}) is a maximal contiguous step-$\delta$ run $h_1, h_1 + \delta, \dots, h_1 + (K - 1)\delta$ of two-pair Betti elements in the same slot, and $K_{\max}(H)$ denotes the maximum length $K$ of any such walk (with $K_{\max}(H) = 0$ if none exist).

For a maximal two-pair walk $h_1, \dots, h_K$ in slot $\{0, 1\} \mid \{4, 5\}$ (with absent pair $\{2, 3\}$), put $h_0 := h_1 - \delta$ and $h_{K+1} := h_K + \delta$. In plain words, the walk ends because the missing pair becomes usable there (\textup{A}), because an inter-pair edge joins the two occupied pairs (\textup{C}), or, otherwise, because the boundary element is a multiple of a single generator (\textup{B}). Formally, each endpoint stops for one of three mutually exclusive reasons:
\begin{itemize}
\item \emph{Type~\textup{A} (exterior stop):} $h_0 - g_3 \in H$ at the lower end (called \emph{bottom-\textup{A}-stopped}), respectively $h_{K+1} - g_2 \in H$ at the upper end (called \emph{top-\textup{A}-stopped});
\item \emph{Type~\textup{C} (inter-pair edge stop):} not Type~\textup{A}, and $G_{h_0}$ (resp.\ $G_{h_{K+1}}$) has an inter-pair edge between $\{0, 1\}$ and $\{4, 5\}$;
\item \emph{Type~\textup{B} (pure-power boundary stop):} neither Type~\textup{A} nor Type~\textup{C} (so by maximality one occupied pair hits a multiple of a single generator at $h_0$ or $h_{K+1}$).
\end{itemize}
In the other two-pair slots, the even and odd generators of the absent pair take the places of $g_2$ and $g_3$.

Figure~\ref{fig:b_survey} places our main theorem inside the broader Bresinsky landscape, and Table~\ref{tab:b_summary} summarizes the proved bounds behind Theorem~\ref{thm:main} and, for each bound marked sharp, explicit semigroups attaining it.

\needspace{12\baselineskip}
\begin{theorem}[Uniform finiteness for three equal-step pairs in $e = 6$]\label{thm:main}
Let $H = \langle g_0, g_1, g_2, g_3, g_4, g_5 \rangle$ be any symmetric $6$-generated numerical semigroup whose minimal generators satisfy $g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0$. Then:
\begin{enumerate}
\item \textup{(Sharp three-pair multiplicity)} $M_3(H) \le 3$, and equality is attained.
\item \textup{(Two-pair walk ceiling across all nine stop types)} For ordered endpoint stop types $(\mathrm{lower}, \mathrm{upper})$ in $\{\textup{A}, \textup{B}, \textup{C}\}^2$: every walk with a \textup{C}-stop satisfies $K \le 1$; every \textup{BB} walk satisfies $K \le 2$ (sharp); every \textup{BA} or \textup{AB} walk satisfies $K \le 3$ (sharp); and every \textup{AA} walk satisfies $K \le 3$ (sharp). Hence $K_{\max}(H) \le 3$, and equality is attained.
\item \textup{(Global presentation bound)} The cardinality of a minimal presentation of $H$ satisfies
\begin{align*}
\rho(H) &\le 60 + 27 K_{\max}(H) + \bigl(27 K_{\max}(H) + 21\bigr) + 2 M_3(H) \\
&= 81 + 54 K_{\max}(H) + 2 M_3(H) \le 60 + 81 + 102 + 6 = 249,
\end{align*}
so in particular $S_{\mathrm{CS}}(6) \le 249$.
\end{enumerate}
\end{theorem}

\begin{remark}[Scope and companion expanded version]\label{rem:scope}
Theorem~\ref{thm:main} holds across all six relative orderings of $\{g_0, g_2, g_4\}$ and whether or not the $3$-generated subsemigroups $\langle g_1, g_3, g_5 \rangle$ and $\langle g_0, g_2, g_4 \rangle$ are complete intersections. In particular, a family with unbounded $\rho(H)$ in embedding dimension $e = 6$, if there is one, cannot use the constant-step pattern that drives the $e \ge 8$ divergence in~\cite[Theorem~1.1]{GoelFocused}. The companion expanded version~\cite{GoelBExp} treats four further families of symmetric $6$-generated numerical semigroups by computer-free methods: the divisor-weighted family $g_1 - g_0 = g_3 - g_2 = q g_5 - p g_4 = \delta$ (where $p$ is the greatest common divisor of the five generators other than $g_4$ and $q$ of the five other than $g_5$; the bound stays $\rho(H) \le 249$), the two one-weighted-pair families (either $g_1 - D g_0 = \delta$ or $D g_5 - g_4 = \delta$, the other two pairs keeping step $\delta$; the bounds are linear in $D$), and, under the single four-sum relation $g_0 + g_3 = g_1 + g_2$ with arbitrary $g_4, g_5$, bounds on the paired-slot relations only (a bound on all of $\rho(H)$ stays open there). Every proof in this paper is computer-free and independent of the companion papers (using only the classical Rosales component formula~\cite{R96,RGS09}, Dilworth's theorem, and Herzog's three-generator relation theorem~\cite{H70}).
\end{remark}

\subsection*{Organization}
Section~\ref{sec:prelim} sets up the Rosales graph, four-sum edge collapse, unique-representation (no-wrap) theorems, three-dimensional box-partition duality, and axis bounds. Section~\ref{sec:nonmatched} classifies all $13$ admissible component partitions without isolated vertices ($10$ of them non-matched) and proves the non-matched budget ($\le 60$, Proposition~\ref{prop:nonmatched_budget}). Section~\ref{sec:walk_c6} bounds the two-pair slots ($\le 27 K_{\max}(H)$, Proposition~\ref{prop:twopair_budget}) and the pair-quadruple slots ($\le 27 K_{\max}(H) + 21$, Theorem~\ref{thm:c6_sharp}). Section~\ref{sec:three_pair} proves the sharp three-pair bound $M_3(H) \le 3$ (Theorem~\ref{thm:o12_sharp}). Section~\ref{sec:CBA_BB} establishes the walk rigidity lemmas and bounds all eight non-\textup{AA} walk types (\textup{C}-stops, \textup{BA}/\textup{AB}, and \textup{BB}). Section~\ref{sec:AA} proves $K \le 3$ for \textup{AA} walks across all six generator orderings and assembles the proof of Theorem~\ref{thm:main}. Section~\ref{sec:discussion} discusses the geometric contrast between $e = 6$ and $e = 8$, states a conjecture for the one-weighted-pair families, and lists the remaining open questions in $e = 6$ and $e = 7$.

\section{Setup: Unique Representations and Box Duality}\label{sec:prelim}

Throughout the paper, unless stated otherwise, $H = \langle g_0, g_1, g_2, g_3, g_4, g_5 \rangle \subseteq \N$ is a symmetric $6$-generated numerical semigroup with Frobenius number $F = F(H)$ and constant positive step
\[
g_1 - g_0 = g_3 - g_2 = g_5 - g_4 = \delta > 0.
\]
Note that the generators are minimal, so $\delta \notin H$ (else $g_1 = g_0 + \delta$ would be redundant), and the three four-sum identities
\begin{equation}\label{eq:foursum}
g_0 + g_3 = g_1 + g_2, \qquad g_0 + g_5 = g_1 + g_4, \qquad g_2 + g_5 = g_3 + g_4
\end{equation}
hold identically. The symmetry group $S_3 \times \Z_2$ acts on the indices $\{0, 1, 2, 3, 4, 5\}$ by permuting the three matched pairs $\{0, 1\}, \{2, 3\}, \{4, 5\}$ and by the global \emph{parity (up--down) involution} $2j \leftrightarrow 2j + 1$, which reverses the step sign $\delta \mapsto -\delta$ while preserving every constant-step algebraic relation; in particular, an argument may be mirrored by parity only when it does not rely on $\delta > 0$.

For $h \in H \setminus \{0\}$, let $Z(h) := \{x \in \N^6 : \sum_{i=0}^5 x_i g_i = h\}$ be its set of factorizations, let $\nabla_h$ be the factorization graph on $Z(h)$ (adjacent when supports intersect), and let $G_h$ be the \emph{Rosales} (or \emph{generator}) \emph{graph} with vertex set $V_h := \{i \in \{0, \dots, 5\} : h - g_i \in H\}$ and an edge $i \sim j$ ($i \ne j$) whenever $h - g_i - g_j \in H$. As in~\cite{R96,RGS09}, $\nabla_h$ and $G_h$ have canonically bijective connected components; writing $c(h)$ for their common component count, $h \in \Betti(H) \iff c(h) \ge 2$ and
\begin{equation}\label{eq:rosales_b}
\rho(H) = \sum_{h \in \Betti(H)} \bigl(c(h) - 1\bigr).
\end{equation}
We write a component partition of $G_h$ by listing its vertex sets separated by bars, e.g., $\{0, 1\} \mid \{4, 5\}$ means $V_h = \{0, 1, 4, 5\}$ with exactly two connected components $\{0, 1\}$ and $\{4, 5\}$.

\begin{lemma}[Four-Sum Edge-Collapse]\label{lem:edge_collapse}
Let $h \in H \setminus \{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$. If $G_h$ contains a mixed (opposite-parity) inter-pair edge $(2i, 2j + 1)$ with $i \ne j$, then all four vertices $\{2i, 2i + 1, 2j, 2j + 1\}$ lie in the same connected component of $G_h$.
\end{lemma}

\begin{proof}
Set $x := h - g_{2i} - g_{2j+1} = h - g_{2i+1} - g_{2j} \in H$. Since $h \ne g_{2i} + g_{2j+1}$, we have $x > 0$, so $x - g_k \in H$ for some $k \in \{0, \dots, 5\}$. Then $h - g_{2i} - g_{2j+1} - g_k \in H$ and $h - g_{2i+1} - g_{2j} - g_k \in H$, so each of $2i, 2i+1, 2j, 2j+1$ equals $k$ or is joined to $k$ in $G_h$; hence all four lie in one component.
\end{proof}

For each matched pair $\{2i, 2i+1\}$, set $S_{2i, 2i+1} := \langle g_{2i}, g_{2i+1} \rangle$, $\Gamma_i := \gcd(g_{2i}, \delta) = \gcd(g_{2i}, g_{2i+1})$, and define the primitive binary period coefficients
\[
c_{2i, 2i+1} := \frac{g_{2i+1}}{\Gamma_i}, \qquad c_{2i+1, 2i} := \frac{g_{2i}}{\Gamma_i}, \qquad \text{so } c_{2i, 2i+1}\, g_{2i} = c_{2i+1, 2i}\, g_{2i+1}.
\]
An element $x \in S_{2i, 2i+1}$ is \emph{unwrapped} if it admits a representation $a g_{2i} + b g_{2i+1}$ with $a < c_{2i, 2i+1}$ and $b < c_{2i+1, 2i}$ (which is then unique in $S_{2i, 2i+1}$); otherwise $x$ is \emph{wrapped}, meaning $x = c_{2i, 2i+1} g_{2i} + u$ for some $u \in S_{2i, 2i+1}$. On $\Gamma_i \Z$, the scaled binary semigroup $S_{2i, 2i+1} = \Gamma_i \langle g_{2i}/\Gamma_i, g_{2i+1}/\Gamma_i \rangle$ satisfies Sylvester symmetry with largest gap $\Gamma_i \tilde{F}_i := c_{2i, 2i+1} g_{2i} - g_{2i} - g_{2i+1}$: for every $y \in \Gamma_i \Z$, $y \notin S_{2i, 2i+1} \iff \Gamma_i \tilde{F}_i - y \in S_{2i, 2i+1}$.

\begin{theorem}[Universal No-Wrap for Isolated Matched Pairs]\label{thm:nowrap}
Let $H = \langle g_0, \dots, g_{2k-1} \rangle$ ($k \ge 2$) be any symmetric constant-step numerical semigroup ($g_{2j+1} - g_{2j} = \delta > 0$). Suppose $h \in H$ has no edges in $G_h$ between $\{0, 1\}$ and $\{2, \dots, 2k - 1\}$ and admits at least one factorization using a generator outside $\{0, 1\}$. Then every representation of $h$ in $S_{01} = \langle g_0, g_1 \rangle$ is unwrapped ($a < c_{01}$ and $b < c_{10}$), hence unique.
\end{theorem}

\begin{proof}
Suppose for contradiction that $h = c_{01} g_0 + u$ with $u \in S_{01}$. Write $\Gamma := \Gamma_0 = \gcd(g_0, \delta)$ and $\Gamma \tilde{F} := c_{01} g_0 - g_0 - g_1$, so $h = \Gamma\tilde{F} + g_0 + g_1 + u$.

\emph{Step 1 ($H \cap \Gamma\Z = S_{01}$ and $\Gamma \ge 2$).} Take any $x \in H \cap \Gamma\Z$ and write $x = x_{01} + x_{\mathrm{rest}}$ with $x_{01} \in S_{01}$ and $x_{\mathrm{rest}} \in \langle g_2, \dots, g_{2k-1} \rangle \cap \Gamma\Z$. If $x_{\mathrm{rest}} \notin \{0, h\}$, then $h - x_{\mathrm{rest}} \notin S_{01}$ (otherwise $h - x_{\mathrm{rest}} \in S_{01} \setminus \{0\}$ gives a cross-edge between $\{0, 1\}$ and $\{2, \dots, 2k - 1\}$ in $G_h$). By Sylvester symmetry on $\Gamma\Z$, $v := \Gamma\tilde{F} - (h - x_{\mathrm{rest}}) \in S_{01}$, whence $x_{\mathrm{rest}} = g_0 + g_1 + u + v \in S_{01}$ and $x \in S_{01}$ (and if $x_{\mathrm{rest}} = h$ then $x_{\mathrm{rest}} \in S_{01}$ already). Thus $H \cap \Gamma\Z = S_{01}$; since $\edim(H) = 2k \ge 4$, we must have $\Gamma \ge 2$.

\emph{Step 2a ($\Gamma \mid F$).} Since $F \in \Gamma\Z \setminus H = \Gamma\Z \setminus S_{01}$ and every larger multiple of $\Gamma$ lies in $H \cap \Gamma\Z = S_{01}$, $F$ is the largest gap of $S_{01}$ in $\Gamma\Z$, so $F = \Gamma\tilde{F} = h - g_0 - g_1 - u$. Pick $j \in \{2, \dots, 2k - 1\}$ with $h - g_j \in H$. Because $\{0, 1\}$ has no edges to $j$ in $G_h$, $h - g_0 - g_j \notin H$. Symmetry gives $w := F - (h - g_0 - g_j) = g_j - g_1 - u \in H$, so $g_j = g_1 + u + w$, contradicting minimal generation of $g_j$.

\emph{Step 2b ($\Gamma \nmid F$).} Set $r := F \bmod \Gamma \in \{1, \dots, \Gamma - 1\}$. For every $z \in r + \Gamma\Z$, we have $F - z \in \Gamma\Z$, so symmetry of $H$ and Sylvester symmetry of $S_{01}$ give
\[
z \in H \iff F - z \notin S_{01} \iff \Gamma\tilde{F} - (F - z) \in S_{01} \iff z - y_{\min} \in S_{01},
\]
where $y_{\min} := F - \Gamma\tilde{F} = \min(H \cap (r + \Gamma\Z))$. Since $y_{\min} \equiv r \not\equiv 0 \pmod \Gamma$ while $\Gamma \mid g_0, g_1$, any factorization of $y_{\min}$ uses some $g_j$ with $j \ge 2$. If $j$ is odd, then $y_{\min} - \delta \in H \cap (r + \Gamma\Z)$ (as $\Gamma \mid \delta$), contradicting minimality of $y_{\min}$; if $j$ is even, then $y_{\min} + \delta \in H \cap (r + \Gamma\Z) = y_{\min} + S_{01}$ gives $\delta \in S_{01} \subseteq H$, contradicting minimal generation of $g_1 = g_0 + \delta$.
\end{proof}

\begin{corollary}[Dual No-Wrap and Jump-Free $X$-Shift]\label{cor:nowrap_x}
Let $X \in S_{23}$ satisfy $X - g_j \notin H$ for all $j \notin \{2, 3\}$, and put $f_1 := \Gamma_1 \tilde{F}_1 = c_{23} g_2 - g_2 - g_3$. If $m := X - f_1 \in S_{23} \setminus \{0\}$, then $\Gamma_1 \ge 2$, $H \cap \Gamma_1 \Z = S_{23}$, $\Gamma_1 \mid F$, and $X = F + m$. Consequently, writing $\mathcal{B}_{01;45}$ for the set of two-pair Betti elements with partition $\{0, 1\} \mid \{4, 5\}$ and $\mathcal{B}_{123}$ for the set of three-pair Betti elements with partition $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$:
\begin{enumerate}
\item For every $h \in \mathcal{B}_{01;45}$ (which by Theorem~\ref{thm:nowrap} has unique representations $h = a g_0 + b g_1 = c g_4 + d g_5$ with $a, b, c, d \ge 1$), the exterior dual $X(h) := F - h + g_0 + g_5 \in S_{23}$ has a unique unwrapped representation $X(h) = \gamma g_2 + \eta g_3$ satisfying the strict bounds $\gamma \le c_{23} - 2$ and $\eta \le c_{32} - 2$. Along every contiguous two-pair walk $h_1, \dots, h_K$ ($h_r = h_1 + (r - 1)\delta$), writing $X_r := X(h_r) = \gamma_r g_2 + \eta_r g_3$, no wrap jump ever occurs: $(\gamma_r, \eta_r) = (\gamma_1 + r - 1,\, \eta_1 - (r - 1))$ shifts linearly for all $1 \le r \le K$ (in particular $\eta_1 \ge K - 1$ and $\gamma_K \ge K - 1$).
\item For every $h \in \mathcal{B}_{123}$, all three complements $W_{03}(h) := F - h + g_0 + g_3 \in S_{45}$, $W_{05}(h) := F - h + g_0 + g_5 \in S_{23}$, and $W_{25}(h) := F - h + g_2 + g_5 \in S_{01}$ are unwrapped.
\end{enumerate}
\end{corollary}

\begin{proof}
Suppose $m := X - f_1 \in S_{23} \setminus \{0\}$. Take any $x \in H \cap \Gamma_1 \Z$. If $x \notin S_{23}$, Sylvester symmetry on $\Gamma_1 \Z$ gives $f_1 - x \in S_{23}$, so $X = x + (f_1 - x) + m$ expresses $X$ as $x$ plus an element of $S_{23}$; since $x \notin S_{23}$, any factorization of $x$ uses some $g_j$ with $j \notin \{2, 3\}$, giving $X - g_j \in H$, contradiction. Thus $H \cap \Gamma_1 \Z = S_{23}$, and $\Gamma_1 \ge 2$ since $\edim(H) = 6 > 2$. Step~2b of Theorem~\ref{thm:nowrap} (using only $H \cap \Gamma_1 \Z = S_{23}$, $\Gamma_1 \mid \delta$, and $\delta \notin H$) then forces $\Gamma_1 \mid F$, so $F = f_1$ (as in Step~2a) and $X = F + m$.

For $h \in \mathcal{B}_{01;45}$, since $h - g_0 - g_5 = h - g_1 - g_4 \notin H$, symmetry gives $X(h) := F - h + g_0 + g_5 \in H$, and $X(h) - g_j \notin H$ for all $j \in \{0, 1, 4, 5\}$ (e.g., $X(h) - g_0 = F - (h - g_5) \notin H$), so $X(h) \in S_{23}$; the same check places $W_{03}(h), W_{05}(h), W_{25}(h)$ on $\mathcal{B}_{123}$ in $S_{45}, S_{23}, S_{01}$, respectively. If $m := X(h) - f_1 \in S_{23} \setminus \{0\}$, then $F - h + g_0 + g_5 = X(h) = F + m$, i.e., $g_0 = (h - g_5) + m$, contradicting minimal generation of $g_0$ (as $h - g_5 \in H \setminus \{0\}$ and $m \in H \setminus \{0\}$). Hence $X(h) - f_1 \notin S_{23} \setminus \{0\}$. This rules out wrapping (where $X(h) = c_{23} g_2 + u$ gives $X(h) - f_1 = g_2 + g_3 + u \in S_{23} \setminus \{0\}$), as well as $\gamma = c_{23} - 1$ (giving $X(h) - f_1 = (\eta + 1) g_3 \in S_{23} \setminus \{0\}$) and $\eta = c_{32} - 1$ (giving $X(h) - f_1 = (\gamma + 1) g_2 \in S_{23} \setminus \{0\}$); thus $\gamma \le c_{23} - 2$ and $\eta \le c_{32} - 2$. The same cancellation rules out wrapping in $W_{03}, W_{05}, W_{25}$ on $\mathcal{B}_{123}$.

Finally, let $r \in \{2, \dots, K\}$ along a contiguous walk $h_1, \dots, h_K$. If $\eta_{r-1} = 0$, then $X_r = \gamma_r g_2 + \eta_r g_3 = \gamma_{r-1} g_2 - \delta$ rearranges to $(\gamma_{r-1} + 1 - \gamma_r) g_2 = (\eta_r + 1) g_3$ with $1 \le \eta_r + 1 \le c_{32} - 1 < c_{32}$, contradicting minimality of $c_{32}$. Hence $\eta_{r-1} \ge 1$; then $X_r = X_{r-1} - \delta = (\gamma_{r-1} + 1) g_2 + (\eta_{r-1} - 1) g_3$ is unwrapped (since $\gamma_{r-1} + 1 \le c_{23} - 1 < c_{23}$), so uniqueness forces $(\gamma_r, \eta_r) = (\gamma_{r-1} + 1, \eta_{r-1} - 1)$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  scale=0.92, transform shape,
  vtx/.style={circle, draw=black!75, fill=white, inner sep=1.8pt, minimum size=16pt, font=\footnotesize\bfseries},
  stepnode/.style={draw=black!70, rounded corners=2pt, fill=green!10, inner sep=3.5pt, font=\scriptsize, align=center},
  stopnode/.style={draw=red!65!black, rounded corners=2pt, fill=red!8, inner sep=3.5pt, font=\scriptsize, align=center}
]
\definecolor{pairA}{RGB}{34,122,68}
\definecolor{pairB}{RGB}{44,98,162}
\definecolor{absGray}{RGB}{130,130,136}

\node[font=\footnotesize\bfseries] at (1.85, 4.15) {(a) Two-pair Rosales graph $G_h$};
\node[vtx, draw=pairA, fill=pairA!14] (v0) at (0.45, 2.85) {$0$};
\node[vtx, draw=pairA, fill=pairA!14] (v1) at (0.45, 1.15) {$1$};
\node[vtx, draw=pairB, fill=pairB!14] (v4) at (3.25, 2.85) {$4$};
\node[vtx, draw=pairB, fill=pairB!14] (v5) at (3.25, 1.15) {$5$};
\node[vtx, draw=absGray, dashed, text=absGray] (v2) at (1.85, 3.35) {$2$};
\node[vtx, draw=absGray, dashed, text=absGray] (v3) at (1.85, 0.65) {$3$};

\draw[very thick, pairA] (v0) -- (v1);
\draw[very thick, pairB] (v4) -- (v5);
\draw[dashed, red!70!black] (v0) -- (v5);
\draw[dashed, red!70!black] (v1) -- (v4);
\draw[dotted, red!55!black] (v0) -- (v4);
\draw[dotted, red!55!black] (v1) -- (v5);
\node[font=\scriptsize, align=center, text=black!85] at (1.85, -0.22) {Unused pair $\{2, 3\}$ (grey); all $4$ inter-pair edges absent\\(dashed: mixed parity; dotted: same parity)};

\node[font=\footnotesize\bfseries] at (10.15, 4.15) {(b) Step-$\delta$ walk $h_1, \dots, h_K$ and dual $X_r = F - h_r + g_0 + g_5$};

\node[stopnode, minimum width=1.32cm] (h0) at (5.10, 2.80) {$h_0$\\{\scriptsize lower stop}};
\node[stepnode, minimum width=1.72cm] (h1) at (7.55, 2.80) {$h_1$\\{\scriptsize $(a_1,b_1);(c_1,d_1)$}};
\node[stepnode, minimum width=1.72cm] (h2) at (10.25, 2.80) {$h_2$\\[-1pt]{\scriptsize $(a_1{-}1,b_1{+}1)$}\\[0pt]{\scriptsize $(c_1{-}1,d_1{+}1)$}};
\node[stepnode, minimum width=1.72cm] (hk) at (12.95, 2.80) {$h_K$\\{\scriptsize $(a_K,b_K);(c_K,d_K)$}};
\node[stopnode, minimum width=1.32cm] (hk1) at (15.40, 2.80) {$h_{K+1}$\\{\scriptsize upper stop}};

\draw[->, >=stealth, thick] (h0) -- (h1) node[midway, above=2pt, font=\scriptsize] {$+\delta$};
\draw[->, >=stealth, thick] (h1) -- (h2) node[midway, above=2pt, font=\scriptsize] {$+\delta$};
\draw[->, >=stealth, thick, dotted] (h2) -- (hk) node[midway, above=2pt, font=\scriptsize] {$+\delta$};
\draw[->, >=stealth, thick] (hk) -- (hk1) node[midway, above=2pt, font=\scriptsize] {$+\delta$};

\node[draw=pairB!75, rounded corners=2pt, fill=pairB!10, inner sep=3.5pt, font=\scriptsize, align=center, minimum width=1.72cm] (x1) at (7.55, 1.00) {$X_1 \in S_{23}$\\{\scriptsize $(\gamma_1, \eta_1)$}};
\node[draw=pairB!75, rounded corners=2pt, fill=pairB!10, inner sep=3.5pt, font=\scriptsize, align=center, minimum width=1.72cm] (x2) at (10.25, 1.00) {$X_2 \in S_{23}$\\{\scriptsize $(\gamma_1{+}1, \eta_1{-}1)$}};
\node[draw=pairB!75, rounded corners=2pt, fill=pairB!10, inner sep=3.5pt, font=\scriptsize, align=center, minimum width=1.72cm] (xk) at (12.95, 1.00) {$X_K \in S_{23}$\\{\scriptsize $(\gamma_K, \eta_K)$}};

\draw[->, >=stealth, thick, pairB] (x1) -- (x2) node[midway, below=1.5pt, font=\scriptsize] {$-\delta$};
\draw[->, >=stealth, thick, dotted, pairB] (x2) -- (xk) node[midway, below=1.5pt, font=\scriptsize] {$-\delta$};
\draw[<->, >=stealth, dashed, black!55] (h1) -- (x1);
\draw[<->, >=stealth, dashed, black!55] (hk) -- (xk);

\node[font=\scriptsize, align=flush center, text width=9.4cm, text=black!85] at (10.15, -0.30) {$(a_r, b_r); (c_r, d_r)$ means $h_r = a_r g_0 + b_r g_1 = c_r g_4 + d_r g_5$. Each $+\delta$ step shifts $g_0 \to g_1$ and $g_4 \to g_5$, while $X_r = \gamma_r g_2 + \eta_r g_3$ shifts $(\gamma_r, \eta_r)$ by $(+1, -1)$ with no wrap jump (Cor.~\ref{cor:nowrap_x}).};
\end{tikzpicture}
\caption{(a)~A two-pair Betti element $h \in \mathcal{B}_{01;45}$ has isolated matched components $\{0, 1\}$ and $\{4, 5\}$: all four inter-pair edges $(0,4), (1,5), (0,5), (1,4)$ are absent in $G_h$ (dotted: same parity; dashed: mixed parity), and by $g_0 + g_5 = g_1 + g_4$, either mixed inter-pair edge $(0, 5)$ or $(1, 4)$ would merge all four vertices (Lemma~\ref{lem:edge_collapse}). (b)~Along a maximal contiguous step-$\delta$ walk $h_1, \dots, h_K$, the unique representations $h_r = a_r g_0 + b_r g_1 = c_r g_4 + d_r g_5$ shift linearly by $(-1, +1)$ while the dual sequence $X_r = F - h_r + g_0 + g_5 = \gamma_r g_2 + \eta_r g_3 \in S_{23} = \langle g_2, g_3 \rangle$ decreases by $\delta$ per step with $(\gamma_r, \eta_r)$ shifting by $(+1, -1)$ and no wrap jump.}
\label{fig:b_walk_dual}
\end{figure}

The main geometric tool of Sections~\ref{sec:CBA_BB}--\ref{sec:AA} converts membership questions in $H$ into coordinatewise comparisons in $\N^3$: by symmetry of $H$, a combination $x \cdot (g_1, g_3, g_5) + \delta$ fails to lie in $H$ if and only if $x$ is dominated coordinatewise by a factorization of $F - \delta$ in $\langle g_1, g_3, g_5 \rangle$ (illustrated in Figure~\ref{fig:b_box_duality}(a)). Formally, define the upper and lower $3$-generated submonoids $\SUP := \langle g_1, g_3, g_5 \rangle$ and $\SDN := \langle g_0, g_2, g_4 \rangle$, with generator vectors $\mathbf{g}_{\mathrm{up}} := (g_1, g_3, g_5)$ and $\mathbf{g}_{\mathrm{dn}} := (g_0, g_2, g_4)$. For $x \in \N^3$, set $W_{\mathrm{UP}}(x) := x \cdot \mathbf{g}_{\mathrm{up}} + \delta$ and $W_{\mathrm{DN}}(x) := x \cdot \mathbf{g}_{\mathrm{dn}} - \delta$. Define
\begin{align*}
\IUP &:= \{x \in \N^3 : W_{\mathrm{UP}}(x) \in H\}, & \DUP &:= \bigcup_{P \in \ZUP(F - \delta)} [0, P],\\
\IDN &:= \{x \in \N^3 : W_{\mathrm{DN}}(x) \in H\}, & \DDN &:= \bigcup_{Q \in \ZDN(F + \delta)} [0, Q],
\end{align*}
where $\ZUP(n) := \{x \in \N^3 : x \cdot \mathbf{g}_{\mathrm{up}} = n\}$, $\ZDN(n) := \{x \in \N^3 : x \cdot \mathbf{g}_{\mathrm{dn}} = n\}$, and $[0, P] := \{x \in \N^3 : x \le P \text{ coordinatewise}\}$. Let $m_1, m_3, m_5$ be the minimal positive multiples of $g_1, g_3, g_5$ expressible in the other two generators of $\SUP$:
\[
m_1 g_1 = r_{13} g_3 + r_{15} g_5, \qquad m_3 g_3 = r_{31} g_1 + r_{35} g_5, \qquad m_5 g_5 = r_{51} g_1 + r_{53} g_3,
\]
with Herzog relation vectors $\mathbf{v}_1 := (-m_1, r_{13}, r_{15})$, $\mathbf{v}_3 := (r_{31}, -m_3, r_{35})$, $\mathbf{v}_5 := (r_{51}, r_{53}, -m_5)$. Dividing $(g_1, g_3, g_5)$ by $\gcd(g_1, g_3, g_5)$ preserves its integer relation lattice $\ker_\Z(g_1, g_3, g_5)$ and reduces to a $3$-generated numerical semigroup, so by Herzog's theorem~\cite{H70}: when $\SUP$ is not a complete intersection (\emph{non-CI}), $\mathbf{v}_1 + \mathbf{v}_3 + \mathbf{v}_5 = \mathbf{0}$ and any two of $\{\mathbf{v}_1, \mathbf{v}_3, \mathbf{v}_5\}$ form a $\Z$-basis of $\ker_\Z(g_1, g_3, g_5)$; when $\SUP$ is a complete intersection (\emph{CI}), choose a pair of equal critical degrees and take their pure $2$-generator relation in opposite orientations for the two corresponding vectors (so $\mathbf{v}_1 = -\mathbf{v}_3$, $\mathbf{v}_3 = -\mathbf{v}_5$, or $\mathbf{v}_1 = -\mathbf{v}_5$); together with the critical relation for the remaining generator, this pure relation gives a $\Z$-basis of $\ker_\Z(g_1, g_3, g_5)$. Make the analogous choice for $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$, $m'_2 g_2 = r'_{20} g_0 + r'_{24} g_4$, $m'_4 g_4 = r'_{40} g_0 + r'_{42} g_2$ and vectors $\mathbf{v}'_0, \mathbf{v}'_2, \mathbf{v}'_4$ of $\SDN$.

\begin{proposition}[Three-Dimensional Box-Partition Duality]\label{prop:z3dual}
For every constant-step symmetric $e = 6$ numerical semigroup $H$:
\begin{enumerate}
\item $\N^3 = \IUP \sqcup \DUP$ and $\N^3 = \IDN \sqcup \DDN$ are exact disjoint partitions.
\item Every $P = (u, v, w) \in \ZUP(F - \delta)$ satisfies $u < c_{10}$, $v < c_{32}$, $w < c_{54}$, and every $Q = (u', v', w') \in \ZDN(F + \delta)$ satisfies $u' < c_{01}$, $v' < c_{23}$, $w' < c_{45}$.
\item $|\ZUP(F - \delta)| = 1$ if and only if $m_1 g_1 + \delta, m_3 g_3 + \delta, m_5 g_5 + \delta \in H$ (and symmetrically for $\ZDN(F + \delta)$ with $m'_{2i} g_{2i} - \delta \in H$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~If $x \in \IUP$ and $x \le P \in \ZUP(F - \delta)$, then $F = W_{\mathrm{UP}}(x) + (P - x) \cdot \mathbf{g}_{\mathrm{up}} \in H$, contradiction; hence $\IUP \cap \DUP = \emptyset$. If $x \notin \IUP$, then $W_{\mathrm{UP}}(x) \notin H$, so symmetry gives $Y := F - W_{\mathrm{UP}}(x) \in H$. For each $j \in \{0, 1, 2\}$, $Y - g_{2j} = F - ((x + e_{j+1}) \cdot \mathbf{g}_{\mathrm{up}}) \notin H$, so $Y = y \cdot \mathbf{g}_{\mathrm{up}} \in \SUP$ and $x \le x + y \in \ZUP(F - \delta)$, giving $x \in \DUP$. The $\SDN$ partition is the parity mirror.

(2)~Note $c_{10} g_1 + \delta = (c_{01} - 1) g_0 + g_1 \in H$, so $(c_{10}, 0, 0) \in \IUP$ and $u < c_{10}$; similarly for the remaining five coordinates.

(3)~First, $\ZUP(F - \delta) \ne \emptyset$: since $\delta \notin H$, we have $(0, 0, 0) \in \DUP$, so (1) supplies at least one corner in $\ZUP(F - \delta)$ (and symmetrically $-\delta \notin H$ gives $\ZDN(F + \delta) \ne \emptyset$). If $m_1 g_1 + \delta \notin H$, then $Y := F - (m_1 g_1 + \delta) \in \SUP$ (same even-generator exclusions as in (1)); choosing any factorization $y \in \ZUP(Y)$ produces two distinct corners $y + (m_1, 0, 0)$ and $y + (0, r_{13}, r_{15})$ in $\ZUP(F - \delta)$. Conversely, for any distinct $P_1, P_2 \in \ZUP(F - \delta)$, writing $P_2 - P_1 = R^+ - R^-$ with disjoint supports forces one of $R^+, R^-$ to have support size $1$, say $R^+ = (A, 0, 0)$ with $A \ge m_1$, giving $(m_1, 0, 0) \le P_2 \in \DUP$, hence $m_1 g_1 + \delta \notin H$.
\end{proof}

\begin{lemma}[Unconditional Axis Bounds]\label{lem:axis_uncond}
Let $h_1, \dots, h_K$ ($h_r = h_1 + (r - 1)\delta$, $K \ge 2$) be a contiguous step-$\delta$ walk of elements all in $\mathcal{B}_{01;45}$ or all in $\mathcal{B}_{123}$, with unique unwrapped representations $h_r = a_r g_0 + b_r g_1 = c_r g_4 + d_r g_5$ (and also $h_r = c'_r g_2 + d'_r g_3$ when $h_r \in \mathcal{B}_{123}$), and set $h_0 := h_1 - \delta$, $h_{K+1} := h_K + \delta$.
\begin{enumerate}
\item If $h_0 = p g_1 + v g_3 + s g_5 \in \SUP$, then $p \le b_1$ and $s \le d_1$ (and $v \le d'_1$ on $\mathcal{B}_{123}$).
\item Symmetrically, if $h_{K+1} = p' g_0 + v' g_2 + s' g_4 \in \SDN$, then $p' \le a_K$ and $s' \le c_K$ (and $v' \le c'_K$ on $\mathcal{B}_{123}$).
\end{enumerate}
\end{lemma}

\begin{proof}
We prove $s \le d_1$; all remaining inequalities follow by pair and parity symmetry. Set $t := d_1 + 1 \ge 2$. Since $h_1 = c_1 g_4 + d_1 g_5$ is unique on the isolated pair $\{4, 5\}$, we have $h_1 - t g_5 \notin H$, whereas $K \ge 2$ gives $h_2 - t g_5 = (h_1 + \delta) - (d_1 + 1) g_5 = (c_1 - 1) g_4 \in H$. Suppose for contradiction $s \ge t$. Then $W_{\mathrm{UP}}(p, v, s - t) = h_1 - t g_5 \notin H$, so by Proposition~\ref{prop:z3dual}(1) some corner $P = (u_1, v_1, w_1) \in \ZUP(F - \delta)$ covers $(p, v, s - t)$; moreover $W_{\mathrm{UP}}(p, v, s - t + 1) = h_1 - d_1 g_5 = c_1 g_4 \in H$ forces $w_1 = s - t$. Computing $F - (h_1 - t g_5) = (P \cdot \mathbf{g}_{\mathrm{up}} + \delta) - (h_0 + \delta - t g_5)$ yields
\[
F - (h_1 - t g_5) = (u_1 - p) g_1 + (v_1 - v) g_3.
\]
If $(u_1 - p) + (v_1 - v) \ge 1$, subtracting $\delta$ converts one $g_1 \to g_0$ or $g_3 \to g_2$, giving $F - (h_2 - t g_5) \in H$, contradicting $h_2 - t g_5 \in H$. If $u_1 = p$ and $v_1 = v$, then $F = h_1 - t g_5$; hence $g_0 = (F - h_1 + g_0 + g_5) + (t - 1) g_5 = W_{05}(h_1) + d_1 g_5$ (with $W_{05}(h_1) := F - h_1 + g_0 + g_5 \in H$ by Corollary~\ref{cor:nowrap_x}, where it is denoted $X(h_1)$ on $\mathcal{B}_{01;45}$, and $d_1 \ge 1$), contradicting minimal generation of $g_0$.
\end{proof}

\section{All Ways $G_h$ Can Split and the Non-Matched Bound ($\le 60$)}\label{sec:nonmatched}

We now show that the Betti elements outside the three pure-matched orbits (two-pair, pair-quadruple, and three-pair) together contribute at most $60$ to $\rho(H)$ (Proposition~\ref{prop:nonmatched_budget}).

We first account for all \emph{singleton-containing} Betti elements (those whose Rosales graph $G_h$ has at least one isolated vertex $\{i\}$)---including any element of $\{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$ having a singleton component---via Lemma~\ref{lem:orbits13}(1) below. Next, among the at most $3$ remaining singleton-free special four-sum elements in $\{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$, every component has size at least $2$, so $c(h) \le 6/2 = 3$ and $c(h) - 1 \le 2$, contributing at most $3 \cdot 2 = 6$ in total regardless of their partition.

\begin{lemma}[Singleton budget and complete singleton-free classification]\label{lem:orbits13}
\leavevmode
\begin{enumerate}
\item The total contribution $\sum (c(h) - 1)$ over all singleton-containing Betti elements of $H$ is at most $12$.
\item For every singleton-free Betti element $h \notin \{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$, the component partition of $G_h$ lies in one of exactly $13$ orbits under $S_3 \times \Z_2$: the $3$ pure-matched orbits $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$ (three-pair), $\{0, 1\} \mid \{2, 3\}$ (two-pair), and $\{0, 1\} \mid \{2, 3, 4, 5\}$ (pair-quadruple), together with exactly $10$ non-matched orbits:
\begin{itemize}
\item the seven four-sum-witness orbits $\{0, 2\} \mid \{1, 3\}$, $\{0, 2, 4\} \mid \{1, 3, 5\}$, $\{0, 1\} \mid \{2, 4\} \mid \{3, 5\}$, $\{0, 1, 2\} \mid \{3, 4, 5\}$, $\{0, 2\} \mid \{1, 4, 5\}$, $\{0, 2\} \mid \{1, 3, 5\}$, and $\{0, 2\} \mid \{1, 3, 4, 5\}$;
\item the $(2, 2)$ orbit $\{0, 2\} \mid \{1, 5\}$ ($6$ slots); and
\item the two matched-pair/non-matched orbits $\{0, 1\} \mid \{2, 4\}$ ($6$ slots) and $\{0, 1\} \mid \{2, 3, 4\}$ ($12$ slots).
\end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~At a Betti element $h \in \Betti(H)$, each generator $g_i$ forms a singleton component of $G_h$ only at its unique minimal positive multiple $m^*_i g_i \in \langle g_j : j \ne i \rangle$ (any larger multiple connects $i$ to an outside generator). If $G_h$ has $s \ge 1$ singleton components and $r \ge 0$ non-singleton components, then $s + 2r \le 6$, which gives $c(h) - 1 = s + r - 1 \le 2s$ for all $s \in \{1, \dots, 6\}$. Summing over all singleton-containing Betti elements yields $\sum (c(h) - 1) \le 2 \sum s \le 12$.

(2)~By Lemma~\ref{lem:edge_collapse}, no $2$-element component can be a cross-pair $\{2i, 2j+1\}$ ($i \ne j$), so every $2$-element component is either \emph{matched} $\{2i, 2i+1\}$ or \emph{same-parity} $\{2i, 2j\}$ / $\{2i+1, 2j+1\}$. Exhausting the five possible component-size multisets on $\le 6$ vertices:
\begin{itemize}
\item \emph{$(2, 2, 2)$:} Cannot have $3$ same-parity pairs (only $3$ vertices of each parity), so either $3$ matched pairs ($\{0,1\} \mid \{2,3\} \mid \{4,5\}$) or $1$ matched and $2$ same-parity ($\{0,1\} \mid \{2,4\} \mid \{3,5\}$): $2$ orbits.
\item \emph{$(2, 2)$:} Either $2$ matched ($\{0,1\} \mid \{2,3\}$), $1$ matched and $1$ same-parity ($\{0,1\} \mid \{2,4\}$), or $2$ same-parity of opposite parity (cannot share the same parity on $3$ vertices), occupying either the same two pairs ($\{0,2\} \mid \{1,3\}$) or overlapping in one pair ($\{0,2\} \mid \{1,5\}$): $4$ orbits.
\item \emph{$(2, 3)$:} If the pair is matched ($\{0,1\}$), the triple omits one of $\{2,3,4,5\}$, giving $\{0,1\} \mid \{2,3,4\}$. If the pair is same-parity ($\{0,2\}$), the triple omits one of $\{1,3,4,5\}$: omitting $4$ gives $\{0,2\} \mid \{1,3,5\}$; omitting $3$ (or $1$) gives $\{0,2\} \mid \{1,4,5\}$; omitting $5$ leaves $\{1, 3, 4\}$, where vertex $4$ can only attach via forbidden cross-edges $(1, 4)$ or $(3, 4)$, impossible: $3$ orbits.
\item \emph{$(3, 3)$:} Splitting $\{0,2,4\}$ as $(3, 0)$ gives $\{0,2,4\} \mid \{1,3,5\}$. Splitting as $(2, 1)$ gives a component $\{0, 2, v\}$ with $v \in \{1, 3, 5\}$: taking $v \in \{1, 3\}$ yields $\{0,1,2\} \mid \{3,4,5\}$; taking $v = 5$ isolates $5$ inside $\{0, 2, 5\}$ since both $(0, 5)$ and $(2, 5)$ are forbidden cross-edges, impossible: $2$ orbits.
\item \emph{$(2, 4)$:} The $2$-element component is either matched ($\{0,1\} \mid \{2,3,4,5\}$) or same-parity ($\{0,2\} \mid \{1,3,4,5\}$): $2$ orbits.
\end{itemize}
In total, $2 + 4 + 3 + 2 + 2 = 13$ orbits.
\end{proof}

\begin{proposition}[Unified Six-Slot Collapse for the Seven Witness Orbits]\label{prop:unified6}
Across all three four-sum targets in $\{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$, the combined contribution to $\rho(H)$ from all singleton-free Betti elements $h \notin \{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$ lying in the seven orbits $\{0,2\}\mid\{1,3\}$, $\{0,2,4\}\mid\{1,3,5\}$, $\{0,1\}\mid\{2,4\}\mid\{3,5\}$, $\{0,1,2\}\mid\{3,4,5\}$, $\{0,2\}\mid\{1,4,5\}$, $\{0,2\}\mid\{1,3,5\}$, and $\{0,2\}\mid\{1,3,4,5\}$ is at most $6$.
\end{proposition}

\begin{proof}
Fix a four-sum target, without loss of generality $g_0 + g_5 = g_1 + g_4$, with complementary pair $\{2, 3\}$, and define three sets of Betti elements:
\begin{itemize}
\item $\mathcal{P}_{05}$: all $h$ in $\{0,4\}\mid\{1,5\}$ (orbit of $\{0,2\}\mid\{1,3\}$, $3$ slots across the $3$ targets), $\{0,2,4\}\mid\{1,3,5\}$ ($1$ slot; by pigeonhole, at least one matched pair of same-parity edges $(2i, 2j)$ and $(2i+1, 2j+1)$ is present, assigning $h$ to target $05$ only when both $(0, 4)$ and $(1, 5)$ are edges of $G_h$), or $\{2,3\}\mid\{0,4\}\mid\{1,5\}$ (orbit of $\{0,1\}\mid\{2,4\}\mid\{3,5\}$, $3$ slots). For each such $h$, $W_{05}(h) := F - h + g_0 + g_5 = F - h + g_1 + g_4 \in H$ excludes $0, 1, 4, 5$, so $W_{05}(h) \in S_{23}$, while both $W_{05}(h) - \delta = F - (h - g_0 - g_4) \notin H$ and $W_{05}(h) + \delta = F - (h - g_1 - g_5) \notin H$, forcing $W_{05}(h) = 0$, i.e., $h = F + g_0 + g_5$. Thus $|\mathcal{P}_{05}| \le 1$, $c(h) - 1 \le 2$, and the component of $3$ (and of $2$) in $G_h$ has size $\le 3$.
\item $\mathcal{U}_{05, 3}$: all $h$ in the six slots $\{0,2,3\}\mid\{1,4,5\}$ and $\{0,1,5\}\mid\{2,3,4\}$ (orbit of $\{0,1,2\}\mid\{3,4,5\}$, $6$ slots), $\{0,2\}\mid\{1,4,5\}$ and $\{2,4\}\mid\{0,1,5\}$ (orbit of $\{0,2\}\mid\{1,4,5\}$, $12$ slots), $\{1,5\}\mid\{0,2,4\}$ (orbit of $\{0,2\}\mid\{1,3,5\}$, $6$ slots), and $\{1,5\}\mid\{0,2,3,4\}$ (orbit of $\{0,2\}\mid\{1,3,4,5\}$, $6$ slots). Each has $c(h) - 1 = 1$, $|V_h| \ge 5$, and component of $3$ of size $\le 4$ (empty when $3 \notin V_h$).
\item $\mathcal{U}_{05, 2}$: the parity mirror of $\mathcal{U}_{05, 3}$ ($2j \leftrightarrow 2j+1$).
\end{itemize}
Under $S_3 \times \Z_2$, the sets $\mathcal{P}_{2i, 2j+1}$ and $\mathcal{U}_{2i, 2j+1;\, r}$ over the $3$ targets $g_{2i} + g_{2j+1}$ and $2$ complementary indices $r \notin \{2i, 2i+1, 2j, 2j+1\}$ cover all $3 + 1 + 3 + 6 + 12 + 6 + 6 = 37$ slots of the seven orbit families.

For every $h \in \mathcal{U}_{05, 3}$, vertices $0, 1, 4, 5$ all lie in $V_h$ with either $0, 5$ or $1, 4$ separated, so $W_{05}(h) \in H \cap S_{23}$. Moreover, edge $(1, 5)$ is present in $G_h$ (directly in $\{1, 5\}$, and by Lemma~\ref{lem:edge_collapse} forbidding $(1, 4)$ in $\{1, 4, 5\}$ and $(0, 5)$ in $\{0, 1, 5\}$), so $W_{05}(h) + \delta = F - (h - g_1 - g_5) \notin H$, forcing $W_{05}(h) = \beta g_3$ ($\beta \ge 0$). Symmetrically, every $h \in \mathcal{U}_{05, 2}$ satisfies $W_{05}(h) = \alpha g_2$ ($\alpha \ge 0$).

Now suppose $h_1, h_2 \in \mathcal{P}_{05} \cup \mathcal{U}_{05, 3}$ are distinct, with $W_{05}(h_1) = \beta_1 g_3$ and $W_{05}(h_2) = \beta_2 g_3$. Without loss of generality $\beta_1 > \beta_2 \ge 0$, so $h_1 \in \mathcal{U}_{05, 3}$ and $h_2 = h_1 + k g_3$ with $k := \beta_1 - \beta_2 \ge 1$. Then $h_2 - g_3 \in H$, and for every $v \in V_{h_1} \setminus \{3\}$ we have $h_2 - g_v - g_3 = (h_1 - g_v) + (k - 1) g_3 \in H$, placing all of $V_{h_1}$ (size $\ge 5$) inside the connected component of $3$ in $G_{h_2}$ (size $\le 4$ in $\mathcal{U}_{05, 3}$ and $\le 3$ in $\mathcal{P}_{05}$), contradiction. Thus $|\mathcal{P}_{05} \cup \mathcal{U}_{05, 3}| \le 1$, and symmetrically $|\mathcal{P}_{05} \cup \mathcal{U}_{05, 2}| \le 1$. If $\mathcal{P}_{05} \ne \emptyset$ then $\mathcal{U}_{05, 3} = \mathcal{U}_{05, 2} = \emptyset$ ($\Delta\rho \le 2$); if $\mathcal{P}_{05} = \emptyset$ then $|\mathcal{U}_{05, 3}| + |\mathcal{U}_{05, 2}| \le 2$ ($\Delta\rho \le 2$). Summing over all $3$ targets yields $\Delta\rho \le 6$.
\end{proof}

\begin{proposition}[Bounds for the remaining three non-matched orbits]\label{prop:rem3}
\leavevmode
\begin{enumerate}
\item Every slot of the orbit $\{0, 2\} \mid \{1, 5\}$ ($6$ slots) contains at most $2$ Betti elements (contributing at most $12$).
\item For each matched pair (say $\{0, 1\}$) and each excluded generator outside it (say $g_5$, $12$ slots total), the union $\mathcal{B}_{01;\bar{5}}$ of Betti elements in $\{0, 1\} \mid \{2, 4\}$ and $\{0, 1\} \mid \{2, 3, 4\}$ has cardinality at most $2$ (contributing at most $24$).
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Let $h_1, h_2, h_3$ be three distinct Betti elements in $\{0, 2\} \mid \{1, 5\}$. Writing $h_k = a_k g_0 + b_k g_2 = c_k g_1 + d_k g_5$ ($a_k, b_k, c_k, d_k \ge 1$), the pairs $(a_k, b_k)$ form a strict antichain (else the larger $h_k$ mixes $\{0, 2\}$ with $\{1, 5\}$); order them $a_1 < a_2 < a_3$ ($b_1 > b_2 > b_3 \ge 1$). For each $k$, $U_k := F - h_k + g_3 \in H$ satisfies $U_k - g_3 = F - h_k \notin H$, $U_k - g_2 = F - (h_k - \delta) \notin H$ (since $c_k \ge 1$), and $U_k - g_1 = F - (h_k - g_2 + g_0) \notin H$, $U_k - g_5 = F - (h_k - g_2 + g_4) \notin H$ (since $b_k \ge 1$). Thus $U_k = \alpha_k g_0 + \beta_k g_4$, giving a corner $Q_k := (u_k, b_k - 1, \beta_k) \in \ZDN(F + \delta)$ with $u_k := a_k + \alpha_k$. Meanwhile $h_k - \delta = c_k g_1 + (d_k - 1) g_5 + g_4 \in H$ puts $(a_k, b_k, 0) \in \IDN$. Since $b_1 - 1 \ge b_2$ and $b_2 - 1 \ge b_3$, Proposition~\ref{prop:z3dual}(1) forces $u_1 < a_2 \le u_2 < a_3$. Subtracting $h_1 + U_1 = F + g_3 = h_2 + U_2$ yields
\[
(u_2 - u_1) g_0 + (\beta_2 - \beta_1) g_4 = (b_1 - b_2) g_2, \qquad 1 \le u_2 - u_1 < a_3,\;\; 1 \le b_1 - b_2 < b_1.
\]
If $\beta_2 > \beta_1$, substituting $(b_1 - b_2) g_2$ into $h_1$ yields $h_1 - g_4 \in H$, contradiction; if $\beta_2 = \beta_1$, then $h_1 - h_2 = (\alpha_2 - \alpha_1) g_0$ mixes $\{0, 2\}$ and $\{1, 5\}$, contradiction; if $\beta_2 < \beta_1$, substituting $(u_2 - u_1) g_0$ into $h_3$ yields $h_3 - g_4 \in H$, contradiction.

(2)~For every $h \in \mathcal{B}_{01;\bar{5}}$, Lemma~\ref{lem:edge_collapse} forbids edge $(3, 4)$ in $\{2, 3, 4\}$ (since $5 \notin V_h$), so no factorization of $h$ uses both $g_3$ and $g_4$; since $\{2, 3, 4\}$ is connected and $4$ is adjacent only to $2$, choosing a factorization realizing the edge $(2, 4)$ uses only $\{2, 4\}$, giving a representation $h = c g_2 + d g_4$ ($c, d \ge 1$) alongside $h = a g_0 + b g_1$ ($a, b \ge 1$). Assume $h_1, h_2, h_3 \in \mathcal{B}_{01;\bar{5}}$ are ordered $c_1 < c_2 < c_3$ ($d_1 > d_2 > d_3 \ge 1$). Here $W_5(h_k) := F - h_k + g_5 \in H$ excludes $g_5, g_4, g_1, g_3$ (using $h_k - \delta \in H$ and $d_k \ge 1$), so $W_5(h_k) = \gamma_k g_0 + \eta_k g_2$, giving $Q_k := (\gamma_k, v_k, d_k - 1) \in \ZDN(F + \delta)$ ($v_k := c_k + \eta_k$) while $(0, c_k, d_k) \in \IDN$. As in (1), $v_1 < c_2 \le v_2 < c_3$, and subtracting $h_1 + W_5(h_1) = h_2 + W_5(h_2)$ gives $(\gamma_2 - \gamma_1) g_0 + (v_2 - v_1) g_2 = (d_1 - d_2) g_4$, yielding a forbidden cross-edge with $g_0$ in $h_1$ (if $\gamma_2 > \gamma_1$), a forbidden $g_2$-difference $h_1 - h_2 = (\eta_2 - \eta_1) g_2 \ne 0$ mixing $\{0, 1\}$ with $g_2$ in $h_1$ or $h_2$ (if $\gamma_2 = \gamma_1$), or a forbidden cross-edge with $g_0$ in $h_3$ (if $\gamma_2 < \gamma_1$).
\end{proof}

\begin{proposition}[Non-matched and special four-sum budget]\label{prop:nonmatched_budget}
The total contribution to $\rho(H)$ from all singleton-containing Betti elements, the at most three special four-sum elements $g_0 + g_3, g_0 + g_5, g_2 + g_5$, and all Betti elements in the $10$ non-matched orbits of Lemma~\ref{lem:orbits13}(2) is at most $60$.
\end{proposition}

\begin{proof}
Summing the special four-sum elements ($\le 6$), Lemma~\ref{lem:orbits13}(1) ($\le 12$), Proposition~\ref{prop:unified6} ($\le 6$), and Proposition~\ref{prop:rem3} ($\le 12 + 24$) yields $6 + 12 + 6 + 12 + 24 = 60$.
\end{proof}

\section{Counting Walks: Two-Pair and Pair-Quadruple Elements}\label{sec:walk_c6}

Fix the two-pair slot $\{0, 1\} \mid \{4, 5\}$ (absent pair $\{2, 3\}$; $3$ slots total) and let $\mathcal{B}_{01;45}$ be the set of all Betti elements in this slot. By Theorem~\ref{thm:nowrap}, every $h \in \mathcal{B}_{01;45}$ has unique representations $h = a g_0 + b g_1 = c g_4 + d g_5$ with $a < c_{01}, b < c_{10}, c < c_{45}, d < c_{54}$. Because $h - g_0, h - g_1, h - g_4, h - g_5 \in H$ (each component has size $2$), uniqueness immediately forces $a, b, c, d \ge 1$---no pure-power element exists in $\mathcal{B}_{01;45}$.

Given two elements $h = a g_0 + b g_1 = c g_4 + d g_5$ and $h' = a' g_0 + b' g_1 = c' g_4 + d' g_5$ with unwrapped representations on two matched pairs $\{0, 1\}$ and $\{4, 5\}$, we say that $(h, h')$ has the \emph{same antichain orientation} on $\{0, 1\}$ and $\{4, 5\}$ if either ($a > a', b < b'$ and $c > c', d < d'$) or ($a < a', b > b'$ and $c < c', d > d'$); otherwise, when $(a, b)$ and $(a', b')$ are strictly incomparable in the opposite direction to $(c, d)$ and $(c', d')$, we say that $(h, h')$ has \emph{opposite orientation}. We state the next lemma with the exact inter-pair edge hypotheses needed in both Sections~\ref{sec:walk_c6} and~\ref{sec:three_pair}.

\begin{lemma}[Same-Orientation Walk Lock]\label{lem:walklock}
Let $h = a g_0 + b g_1 = c g_4 + d g_5$ and $h' = a' g_0 + b' g_1 = c' g_4 + d' g_5$ be two elements of $H$ with unwrapped representations on $\{0, 1\}$ and $\{4, 5\}$ ($a, a' < c_{01}$, $b, b' < c_{10}$, $c, c' < c_{45}$, $d, d' < c_{54}$) satisfying $a > a' \ge 1$, $0 \le b < b'$, $c > c' \ge 1$, and $0 \le d < d'$. Suppose that:
\begin{enumerate}
\item $h$ has no $\{0, 1\}$--$\{4, 5\}$ inter-pair edge of any kind (\emph{pure-\textup{UP}}: two odd indices; \emph{pure-\textup{DN}}: two even indices; \emph{mixed}: opposite parity); and
\item $h'$ has no non-pure-\textup{UP} $\{0, 1\}$--$\{4, 5\}$ inter-pair edge (that is, $h' - g_0 - g_4$, $h' - g_0 - g_5$, $h' - g_1 - g_4 \notin H$), and if $b = 0$ or $d = 0$ then $h'$ has no pure-\textup{UP} edge $(1, 5)$ either.
\end{enumerate}
Then $h' - h = (a - a')\delta = (c - c')\delta$. The exact same conclusion holds for any two matched pairs $\{2i, 2i+1\}$ and $\{2j, 2j+1\}$, and in particular for every same-orientation pair in $\mathcal{B}_{01;45}$ or $\mathcal{B}_{123}$.
\end{lemma}

\begin{proof}
Set $k_1 := a - a' \in [1, a - 1]$, $k_2 := b' - b \in [1, b']$, $m_1 := c - c' \in [1, c - 1]$, and $m_2 := d' - d \in [1, d']$. Notice that $h' - h = k_2 g_1 - k_1 g_0 = m_2 g_5 - m_1 g_4$. We rule out all three cases where $(k_1, m_1) \ne (k_2, m_2)$:
\begin{itemize}
\item \emph{Case 1 ($k_2 > k_1$ and $m_2 > m_1$):} We cannot have both $k_1 \ge c$ and $m_1 \ge a$, since $a > k_1$ and $c > m_1$ would give $a > k_1 \ge c > m_1 \ge a$. If $k_1 < c$, then $h' = (h + k_1 \delta) + (k_2 - k_1) g_1 = (c - k_1) g_4 + (d + k_1) g_5 + (k_2 - k_1) g_1$ has $c - k_1 \ge 1$ and $k_2 - k_1 \ge 1$, creating the forbidden mixed edge $(1, 4)$ in $h'$. Symmetrically, if $m_1 < a$, then $h' = (h + m_1 \delta) + (m_2 - m_1) g_5 = (a - m_1) g_0 + (b + m_1) g_1 + (m_2 - m_1) g_5$ has $a - m_1 \ge 1$ and $m_2 - m_1 \ge 1$, creating the forbidden mixed edge $(0, 5)$ in $h'$.
\item \emph{Case 2 ($k_2 < k_1$ and $m_2 < m_1$):} We cannot have both $k_2 > d'$ and $m_2 > b'$ (since $b' \ge k_2$ and $d' \ge m_2$ would give $b' \ge k_2 > d' \ge m_2 > b'$). If $k_2 \le d'$, then $h = (h' - k_2 \delta) + (k_1 - k_2) g_0 = (c' + k_2) g_4 + (d' - k_2) g_5 + (k_1 - k_2) g_0$ has $c' + k_2 \ge 2$ and $k_1 - k_2 \ge 1$, creating the forbidden edge $(0, 4)$ in $h$. Symmetrically, if $m_2 \le b'$, then $h = (h' - m_2 \delta) + (m_1 - m_2) g_4$ creates $(0, 4)$ in $h$.
\item \emph{Case 3 ($k_2 \ge k_1$ and $m_2 \le m_1$ with not both equal, or symmetrically $k_2 \le k_1, m_2 \ge m_1$):} Rewriting $h' - h = k_1 \delta + (k_2 - k_1) g_1 = m_2 \delta - (m_1 - m_2) g_4$ gives
\[
(m_2 - k_1)\delta = (k_2 - k_1) g_1 + (m_1 - m_2) g_4 > 0,
\]
so $1 \le m_2 - k_1 < m_2 \le d'$ and $m_1 - k_1 \ge m_2 - k_1 \ge 1$. Rewriting $(m_2 - k_1) g_5 = (m_1 - k_1) g_4 + (k_2 - k_1) g_1$ and substituting into $h' = c' g_4 + d' g_5$ yields $h' = (c' + m_1 - k_1) g_4 + (d' - m_2 + k_1) g_5 + (k_2 - k_1) g_1$ with $c' + m_1 - k_1 \ge 2$. When $k_2 > k_1$, this creates the forbidden mixed edge $(1, 4)$ in $h'$; when $k_2 = k_1$, it gives $(m_2 - k_1) g_5 = (m_1 - k_1) g_4$ with $1 \le m_2 - k_1 < d' < c_{54}$, contradicting minimality of $c_{54}$.
\end{itemize}
Hence $k_1 = k_2$ and $m_1 = m_2$, giving $h' - h = k_1 \delta = m_1 \delta$. (The symmetry between $\{0, 1\}$ and $\{4, 5\}$ uses only hypothesis~(2) on $h'$ because every contradiction in $h'$ above produces $(0, 5)$ or $(1, 4)$, never $(1, 5)$.)
\end{proof}

\begin{lemma}[At Most Three Same-Orientation Chains of Walks]\label{lem:opp3}
Every set of pairwise opposite-orientation elements in $\mathcal{B}_{01;45}$ has size at most $3$. Consequently, $\mathcal{B}_{01;45}$ partitions into at most $3$ same-orientation chains of whole maximal contiguous walks, each chain lying on a single step-$\delta$ line (coset of $\delta\Z$).
\end{lemma}

\begin{proof}
For any opposite-orientation pair $(h_i, h_j)$ with $a_i < a_j, b_i > b_j$ and $c_i > c_j, d_i < d_j$, set $A := a_j - a_i$, $B := b_i - b_j$, $C := c_i - c_j$, $D := d_j - d_i \ge 1$. Since $(A - B) g_0 + (C - D) g_4 = (B + D)\delta > 0$, each pair falls into one of three types:
\begin{itemize}
\item \emph{Type~\textup{I} ($A > B, C > D$):} $h_j = (A - B) g_0 + (h_i - B\delta)$ forces $B > d_i$ (else $h_i - B\delta \in S_{45}$ mixes $g_0$ into $h_j$), and symmetrically $h_i = (C - D) g_4 + (h_j - D\delta)$ forces $D > b_j$.
\item \emph{Type~\textup{II} ($A > B, C \le D$):} As above, $B > d_i$. Putting $p := A - B \ge 1$ and $r := D - C \ge 0$, we have $p g_0 = r g_4 + (B + D)\delta$. For any third opposite-orientation element $h_k$ ($a_k > a_j$), if $B + D \le a_k - p$ then substituting $p g_0$ into $h_k = a_k g_0 + b_k g_1$ gives $h_k = (a_k - p - B - D) g_0 + (b_k + B + D) g_1 + r g_4$, either mixing $g_4$ into $h_k$ (if $r \ge 1$) or contradicting $a_k < c_{01}$ (if $r = 0$, as $(p + B + D) g_0 = (B + D) g_1$); hence $D > a_k - A = (a_k - a_j) + a_i$.
\item \emph{Type~\textup{III} ($A \le B, C > D$):} By $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry, $D > b_j$, and for any earlier opposite-orientation element $h_\ell$ ($c_\ell > c_i$), $B > (c_\ell - c_i) + c_j$.
\end{itemize}
On any opposite-orientation triple $(h_1, h_2, h_3)$, eight of the nine pairs $(\mathrm{type}(1, 2), \mathrm{type}(2, 3))$ fail immediately:
$(\textup{I}, \textup{I}), (\textup{I}, \textup{II}), (\textup{III}, \textup{I}), (\textup{III}, \textup{II})$ give $d_2 > D_{12} > b_2$ and $b_2 > B_{23} > d_2$;
$(\textup{II}, \textup{I}), (\textup{II}, \textup{II})$ give $d_2 > D_{12} > A_{23} + a_1 > B_{23} + a_1 > d_2$;
$(\textup{I}, \textup{III}), (\textup{III}, \textup{III})$ give $b_2 > B_{23} > C_{12} + c_3 > D_{12} + c_3 > b_2$.
Only $(\textup{II}, \textup{III})$ can survive. Thus on any $4$-tuple $(h_1, h_2, h_3, h_4)$, $\mathrm{type}(2, 3)$ would have to be both Type~\textup{III} and Type~\textup{II}, impossible. Partially ordering $\mathcal{B}_{01;45}$ by $h <_P h'$ iff $a < a'$ and $c < c'$ makes opposite-orientation sets exact antichains. Moreover, every maximal contiguous walk $W \subseteq \mathcal{B}_{01;45}$ is a chain in $<_P$ with uniform comparisons to every outside element: for adjacent $h, h + \delta \in W$, shifting one positive coefficient shows $a$ and $c$ each drop by $1$ (with uniqueness by Theorem~\ref{thm:nowrap}), so $h + \delta <_P h$; any outside $x \in \mathcal{B}_{01;45} \setminus W$ has $a$- and $c$-coordinates distinct from every point of $W$ (by strict incomparability on each binary component), so $x$ cannot lie between consecutive integers and therefore bears the exact same $<_P$-relation to $h + \delta$ as to $h$. Applying Dilworth's theorem to the induced quotient poset of maximal contiguous walks (whose antichains have size at most $3$) partitions $\mathcal{B}_{01;45}$ into at most $3$ same-orientation chains of whole maximal contiguous walks, each chain lying on a single step-$\delta$ line by Lemma~\ref{lem:walklock}.
\end{proof}

\begin{lemma}[No Cross-Edge Gaps and Walk-Gap Lock]\label{lem:gaplock}
Let $\mathcal{C} \subseteq \mathcal{B}_{01;45}$ be a same-orientation chain of whole maximal contiguous walks.
\begin{enumerate}
\item \textup{(No cross-edge gaps)} Between any two same-orientation elements $h_1 < h_2$ in $\mathcal{B}_{01;45}$ ($h_2 - h_1 = m\delta$, $m \ge 2$), no intermediate element $x = h_1 + r\delta$ ($1 \le r \le m - 1$) admits a representation in $\langle g_0, g_1, g_4, g_5 \rangle$ using generators from both $\{0, 1\}$ and $\{4, 5\}$. Consequently, every contiguous walk in $\mathcal{C}$ except possibly the topmost is top-\textup{A}-stopped ($h^{(i)} + \delta - g_2 \in H$).
\item \textup{(Top-\textup{A} walk lock)} $\mathcal{C}$ carries at most $2$ top-\textup{A}-stopped walks, hence at most $3$ contiguous walks in total.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Suppose $x = h_1 + r\delta = y_0 g_0 + y_1 g_1 + y_4 g_4 + y_5 g_5$ with $y_0 + y_1 \ge 1$ and $y_4 + y_5 \ge 1$. Avoiding mixed representations in $h_2 = x + (m - r)\delta$ and $h_1 = x - r\delta$ forces $y_0 + y_4 \le m - r - 1$ and $y_1 + y_5 \le r - 1$, so $y_0 + y_1 + y_4 + y_5 \le m - 2$. Subtracting $y_0 g_0 + y_1 g_1$ from $x = (a_1 - r) g_0 + (b_1 + r) g_1$ gives $y_4 g_4 + y_5 g_5 = (a_1 - r - y_0) g_0 + (b_1 + r - y_1) g_1$ (both right-hand coefficients $\ge 2$). If $y_5 \le d_1$, substituting into $h_1 = c_1 g_4 + d_1 g_5$ mixes $g_4$ with $g_0$ (as $y_4 < m < c_1$). If $y_5 > d_1$, set $t := y_5 - d_1 \in [1, r - y_1 - 1]$; subtracting $t\delta$ gives $(y_4 + t) g_4 + d_1 g_5 = (a_1 - r - y_0 + t) g_0 + (b_1 + r - y_1 - t) g_1$ with $y_4 + t = y_4 + y_5 - d_1 \le m - 3 < c_1$, again mixing $g_4$ with $\{0, 1\}$ in $h_1$. Now take $h_1 = h^{(i)}$ to be the top endpoint of any non-topmost walk in $\mathcal{C}$ and pick any element $h_2 \in \mathcal{C}$ in a higher walk (so $h_1, h_2$ are same-orientation with $h_2 - h_1 = m\delta$, $m \ge 2$, and $a_1, c_1 \ge m + 1 \ge 3$ by Lemma~\ref{lem:walklock}): if $h_1 + \delta - g_2 \notin H$, then since $h_1 + \delta - g_3 = h_1 - g_2 \notin H$, every factorization of $h_1 + \delta$ lies in $\langle g_0, g_1, g_4, g_5 \rangle$, so $h_1 + \delta$ has no $\{0, 1\}$--$\{4, 5\}$ inter-pair edge; moreover $h_1 + \delta = (a_1 - 1) g_0 + (b_1 + 1) g_1 = (c_1 - 1) g_4 + (d_1 + 1) g_5$ has all four coefficients $\ge 2$ (precluding a Type-\textup{B} boundary stop), which would force $h_1 + \delta \in \mathcal{B}_{01;45}$, contradicting maximality of the walk. Hence $h^{(i)} + \delta - g_2 \in H$.

(2)~Suppose $\mathcal{C}$ carries three top-\textup{A}-stopped walks with top endpoints $h^{(1)} < h^{(2)} < h^{(3)}$, writing $h^{(2)} - h^{(1)} = D_{12}\delta$ and $h^{(3)} - h^{(2)} = D_{23}\delta$ ($D_{12}, D_{23} \ge 2$). Since $h^{(1)}, h^{(2)}, h^{(3)} \in \mathcal{C}$ are pairwise same-orientation, Lemma~\ref{lem:walklock} gives $a^{(1)}, c^{(1)} \ge D_{12} + D_{23} + 1$. For each $i \in \{1, 2, 3\}$, $W_i := F - h^{(i)} + g_2 \in H$ satisfies $W_i - \delta = F - (h^{(i)} + \delta - g_2) \notin H$ and excludes $g_1, g_2, g_3, g_5$ (using $h^{(i)} + \delta - g_2 \in H$), so $W_i = \alpha_i g_0 + \gamma_i g_4$ with $W_1 - W_2 = D_{12}\delta$ and $W_2 - W_3 = D_{23}\delta$.

In $(\alpha_1 - \alpha_2) g_0 + (\gamma_1 - \gamma_2) g_4 = D_{12}\delta$, same-sign differences fail ($\le 0$ is impossible, and $\ge 0$ writes $h^{(2)} = h^{(1)} + u g_0 + v g_4$, mixing components in $h^{(2)}$). Thus $\alpha_1 - \alpha_2$ and $\gamma_1 - \gamma_2$ have opposite signs. If $\alpha_2 + \gamma_2 \ge D_{12} - 1$, picking $0 \le r_0 \le \alpha_2, 0 \le r_4 \le \gamma_2$ with $r_0 + r_4 = D_{12} - 1$ gives $W_1 - \delta = W_2 + (D_{12} - 1)\delta = (\alpha_2 - r_0) g_0 + r_0 g_1 + (\gamma_2 - r_4) g_4 + r_4 g_5 \in H$, contradiction; hence $\alpha_2 + \gamma_2 \le D_{12} - 2$.

Similarly, $\alpha_2 - \alpha_3$ and $\gamma_2 - \gamma_3$ have opposite signs; by $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry, assume $p := \alpha_2 - \alpha_3 \ge 1$ and $q := \gamma_3 - \gamma_2 \ge 1$ (so $p \le \alpha_2 \le D_{12} - 2$), giving $p g_0 = q g_4 + D_{23}\delta$. If $q \ge D_{23}$, then $p g_0 = (q - D_{23}) g_4 + D_{23} g_5$ ($p < a^{(1)}$); if $q < D_{23}$, setting $s := D_{23} - q \ge 1$ gives $(p + s) g_0 = s g_1 + q g_5$ ($p + s \le D_{12} + D_{23} - 3 < a^{(1)}$). In either case substituting into $h^{(1)} = a^{(1)} g_0 + b^{(1)} g_1$ mixes $\{0, 1\}$ with $g_5$, contradiction.
\end{proof}

\begin{lemma}[Bottom-\textup{A} Walk Lock]\label{lem:gaplock_dn}
Every same-orientation chain $\mathcal{C} \subseteq \mathcal{B}_{01;45}$ of whole maximal contiguous walks carries at most $2$ bottom-\textup{A}-stopped walks.
\end{lemma}

\begin{proof}
Apply the parity involution $2j \leftrightarrow 2j + 1$ to Lemma~\ref{lem:gaplock}(2): three bottom-\textup{A}-stopped walk endpoints $u^{(1)} < u^{(2)} < u^{(3)}$ in $\mathcal{C}$ produce witnesses $\widetilde{W}_i := F - u^{(i)} + g_3 = \beta_i g_1 + \varepsilon_i g_5$ with $\widetilde{W}_1 - \widetilde{W}_2 = D_{12}\delta$ and $\widetilde{W}_2 - \widetilde{W}_3 = D_{23}\delta$. Neither $(\beta_1 - \beta_2, \varepsilon_1 - \varepsilon_2)$ nor $(\beta_2 - \beta_3, \varepsilon_2 - \varepsilon_3)$ can have the same weak sign (otherwise one of the two endpoints equals the other plus a nonzero nonnegative combination of $g_1, g_5$, and substituting the $\{4, 5\}$ or $\{0, 1\}$ representation of the smaller creates an inter-pair edge in the larger---a sign-independent argument requiring no use of $\delta > 0$). The remaining steps mirror Lemma~\ref{lem:gaplock}(2) verbatim, forcing $\beta_2 + \varepsilon_2 \le D_{23} - 2$ and substituting into $u^{(3)}$ to mix components, contradiction.
\end{proof}

\begin{proposition}[Two-pair walk-count budget]\label{prop:twopair_budget}
Each of the three two-pair slots $\{2i, 2i+1\} \mid \{2j, 2j+1\}$ partitions into at most $3$ same-orientation chains of whole maximal contiguous walks (each chain lying on a single step-$\delta$ line and carrying at most $3$ contiguous walks, with at most $2$ top-\textup{A}-stopped and at most $2$ bottom-\textup{A}-stopped). Across all three two-pair slots, there are at most $27 K_{\max}(H)$ Betti elements.
\end{proposition}

\begin{proof}
Combining Lemmas~\ref{lem:opp3}, \ref{lem:gaplock}, and~\ref{lem:gaplock_dn}, each two-pair slot partitions into at most $3$ same-orientation chains of whole maximal contiguous walks, each carrying at most $3$ walks of length at most $K_{\max}(H)$. Thus every two-pair slot satisfies $|\mathcal{B}_{2i,2i+1;\,2j,2j+1}| \le 9 K_{\max}(H)$, contributing at most $27 K_{\max}(H)$ across all $3$ slots.
\end{proof}

We now turn to the three pair-quadruple slots $\{2i, 2i+1\} \mid \{0, \dots, 5\} \setminus \{2i, 2i+1\}$ (excluding $\{g_0 + g_3, g_0 + g_5, g_2 + g_5\}$, already counted in Section~\ref{sec:nonmatched}). In slot $\{0, 1\} \mid \{2, 3, 4, 5\}$, Theorem~\ref{thm:nowrap} gives unique $h = a g_0 + b g_1$ ($a, b \ge 1$). At most $2$ elements per slot have $a = 1$ or $b = 1$ (antichain on $\{0, 1\}$), contributing at most $6$ across all $3$ slots. For every remaining element ($a, b \ge 2$), set
\[
W_{03}(h) := F - h + g_0 + g_3 = u_4 g_4 + u_5 g_5 \in S_{45}, \qquad W_{05}(h) := F - h + g_0 + g_5 = v_2 g_2 + v_3 g_3 \in S_{23},
\]
and define the two injective dual maps
\[
\psi^*(h) := W_{03}(h) + g_4 = W_{05}(h) + g_2 = F - h + g_0 + g_2 + g_4 + \delta = (v_2 + 1) g_2 + v_3 g_3 = (u_4 + 1) g_4 + u_5 g_5,
\]
\[
\psi_*(h) := \psi^*(h) + \delta = v_2 g_2 + (v_3 + 1) g_3 = u_4 g_4 + (u_5 + 1) g_5.
\]
Since $a, b \ge 2$, both $\psi^*(h)$ and $\psi_*(h)$ have zero $\{2, 3\}$--$\{4, 5\}$ inter-pair edges: in particular, $\psi^*(h) - g_3 - g_5 = F - (h - g_0 + \delta) \notin H$ (using $a \ge 2$), $\psi_*(h) - g_2 - g_4 = F - (h - g_1 - \delta) \notin H$ (using $b \ge 2$), while $\psi^*(h) - g_2 - g_4 = F - (h - g_1) \notin H$, $\psi_*(h) - g_3 - g_5 = F - (h - g_0) \notin H$, and the mixed inter-pair edges subtract $h - g_0$ or $h - g_1$ from $F$. They also satisfy the four exact membership identities
\begin{align*}
\psi^*(h) - g_0 &= F - (h - g_2 - g_5), & \psi^*(h) - g_1 &= F - (h - g_2 - g_4),\\
\psi_*(h) - g_0 &= F - (h - g_3 - g_5), & \psi_*(h) - g_1 &= F - (h - g_2 - g_5).
\end{align*}
Define the cross-edge signature $(e_{24}, e_{25}, e_{35}) := (\mathbf{1}[h - g_2 - g_4 \in H], \mathbf{1}[h - g_2 - g_5 \in H], \mathbf{1}[h - g_3 - g_5 \in H])$. Connectivity of $\{2, 3, 4, 5\}$ forbids $(0, 0, 0)$, and pattern $(0, 1, 0)$ forces $h = g_2 + g_5$ (if $h = g_2 + g_5 + u$ with $u \in H \setminus \{0\}$, any generator $g_k$ with $u - g_k \in H$ creates $e_{24} = 1$, $e_{35} = 1$, or an inter-pair edge to $\{0, 1\}$), which was already excluded.

\begin{proposition}[Minimal-Multiple Exclusion Across All Three Slots]\label{prop:c6_minmult}
Across all three pair-quadruple slots combined (excluding $\{g_0+g_3, g_0+g_5, g_2+g_5\}$ and the $\le 6$ elements with $a = 1$ or $b = 1$), let $S_{\mathrm{pure}}$ be the set of elements having signature $(1, 0, *)$ or $(0, 0, 1)$, or hitting a pure generator multiple via $\psi^*$ (when $v_3 = 0$ or $u_5 = 0$ in $(1, 1, 1)$ or $(1, 1, 0)$) or via $\psi_*$ (when $v_2 = 0$ or $u_4 = 0$ in $(1, 1, 1)$ or $(0, 1, 1)$). Then $|S_{\mathrm{pure}}| \le 6$.
\end{proposition}

\begin{proof}
Note that $\psi^*$ only hits pure multiples of even generators $g_0, g_2, g_4$, while $\psi_*$ only hits pure multiples of odd generators $g_1, g_3, g_5$, and each map is injective within its slot. Fix any generator, without loss of generality $g_0$, and let $m^*_0 := \min\{m \ge 1 : m g_0 \in \langle g_1, \dots, g_5 \rangle\}$. Three slot-cases can produce a pure multiple of $g_0$:
\begin{itemize}
\item \emph{Slot $\{0, 1\} \mid \{2, 3, 4, 5\}$, signature $(1, 0, *)$:} Here $y := \psi^*(h) - g_0 \in H$ satisfies $y - \delta = F - (h - g_2 - g_4) \notin H$ (so $y \in \SDN$), $y - g_2 = F - (h - g_5) \notin H$, and $y - g_4 = F - (h - g_3) \notin H$. Thus $y = m' g_0$ with $m' < m^*_0$, giving $\psi^*(h) = m^*_0 g_0$ with $(m^*_0 g_0 - g_2 \in H,\; m^*_0 g_0 - g_4 \in H) = (\textup{T}, \textup{T})$.
\item \emph{Slot $\{2, 3\} \mid \{0, 1, 4, 5\}$, pure-$g_0$ hit:} Here $\psi^*(h) = k g_0 = (u_4 + 1) g_4 + u_5 g_5$ excludes $g_2, g_3$ and has zero $\{0, 1\}$--$\{4, 5\}$ inter-pair edges. Theorem~\ref{thm:nowrap} applied directly to $z = k g_0$ forces $m^*_0 \le k < c_{01}$, so every outside representation of $m^*_0 g_0$ uses at least one generator from $\{g_2, g_3, g_4, g_5\}$. If $k > m^*_0$, substituting into $k g_0$ either introduces $g_2, g_3$ or creates a $\{0, 1\}$--$\{4, 5\}$ inter-pair edge, contradiction. Thus $\psi^*(h) = m^*_0 g_0$ with signature $(\textup{F}, \textup{T})$.
\item \emph{Slot $\{4, 5\} \mid \{0, 1, 2, 3\}$, pure-$g_0$ hit:} Symmetrically $\psi^*(h) = m^*_0 g_0$ with signature $(\textup{T}, \textup{F})$.
\end{itemize}
The three signatures $(\textup{T}, \textup{T}), (\textup{F}, \textup{T}), (\textup{T}, \textup{F})$ are pairwise mutually exclusive, so at most $1$ element across all three slots hits a pure multiple of $g_0$. Summing over $g_0, \dots, g_5$ gives $|S_{\mathrm{pure}}| \le 6$.
\end{proof}

In slot $\{0, 1\} \mid \{2, 3, 4, 5\}$, let $S_{\mathrm{main}}$ be the set of remaining pair-quadruple Betti elements (with $a, b \ge 2$ and outside $S_{\mathrm{pure}}$), partitioned by cross-edge signature $\sigma = (e_{24}, e_{25}, e_{35})$ as $S_{\mathrm{main}} = S'_{(1,1,1)} \sqcup S'_{(1,1,0)} \sqcup S'_{(0,1,1)}$. Fix a partition of $\mathcal{B}_{23;45}$ into at most $3$ same-orientation chains $\mathcal{C}$ of whole maximal contiguous walks (Lemma~\ref{lem:opp3}), and for each chain $\mathcal{C}$ write $S_{\mathrm{main}}(\mathcal{C})$ for the subset of $h \in S_{\mathrm{main}}$ whose dual image ($\psi^*(h)$ on $S'_{(1,1,1)} \sqcup S'_{(1,1,0)}$, or $\psi_*(h)$ on $S'_{(0,1,1)}$) lands in $\mathcal{C}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  scale=1.05, transform shape,
  bucket/.style={draw=black!70, rounded corners=2.5pt, inner sep=4pt, align=center, font=\scriptsize},
  tgt/.style={draw=black!70, rounded corners=2.5pt, inner sep=4pt, align=center, font=\scriptsize}
]
\definecolor{cGreen}{RGB}{34,122,68}
\definecolor{cBlue}{RGB}{44,98,162}
\definecolor{cAmber}{RGB}{214,148,26}

\node[font=\footnotesize\bfseries] at (7.0, 4.45) {Counting pair-quadruple elements ($\{0, 1\} \mid \{2, 3, 4, 5\}$): each $h \in S_{\mathrm{main}}$ maps into a chain $\mathcal{C} \subseteq \mathcal{B}_{23;45}$};

\node[bucket, fill=cGreen!16, draw=cGreen, minimum width=3.85cm] (s111) at (2.15, 3.30) {\textbf{$S'_{(1,1,1)}$}\\[1pt]{\scriptsize $e_{24} = e_{25} = e_{35} = 1$}};
\node[bucket, fill=cBlue!16, draw=cBlue, minimum width=3.85cm] (s110) at (2.15, 1.98) {\textbf{$S'_{(1,1,0)}$}\\[1pt]{\scriptsize $e_{24} = e_{25} = 1,\; e_{35} = 0$}};
\node[bucket, fill=cAmber!22, draw=cAmber, minimum width=3.85cm] (s011) at (2.15, 0.66) {\textbf{$S'_{(0,1,1)}$}\\[1pt]{\scriptsize $e_{24} = 0,\; e_{25} = e_{35} = 1$}};

\node[tgt, fill=cGreen!10, draw=cGreen!80, minimum width=5.90cm] (t111) at (10.70, 3.30) {Adjacent pairs $(b, b{+}\delta)$ inside walks in $\mathcal{C}$\\[1pt]{\scriptsize count $\le \sum_{i=1}^{N_{\mathcal{C}}} (K_i - 1) \le N_{\mathcal{C}}(K_{\max} - 1)$}};
\node[tgt, fill=cBlue!10, draw=cBlue!80, minimum width=5.90cm] (t110) at (10.70, 1.98) {Top-\textup{A}-stopped walk endpoints in $\mathcal{C}$\\[1pt]{\scriptsize count $\le \min(N_{\mathcal{C}}, 2)$ by Lemma~\ref{lem:gaplock}(2)}};
\node[tgt, fill=cAmber!14, draw=cAmber!90!black, minimum width=5.90cm] (t011) at (10.70, 0.66) {Bottom-\textup{A}-stopped walk endpoints in $\mathcal{C}$\\[1pt]{\scriptsize count $\le \min(N_{\mathcal{C}}, 2)$ by Lemma~\ref{lem:gaplock_dn}}};

\draw[->, >=stealth, thick, cGreen] (s111.east) -- (t111.west) node[midway, above, font=\scriptsize] {$h \mapsto (\psi^*(h), \psi_*(h))$};
\draw[->, >=stealth, thick, cBlue] (s110.east) -- (t110.west) node[midway, above, font=\scriptsize] {$h \mapsto \psi^*(h)$};
\draw[->, >=stealth, thick, cAmber!75!black] (s011.east) -- (t011.west) node[midway, above, font=\scriptsize, text=cAmber!65!black] {$h \mapsto \psi_*(h)$};

\node[draw=cGreen, fill=cGreen!8, rounded corners=2pt, inner sep=4.5pt, font=\scriptsize, align=center] at (7.0, -0.55) {
  Per chain $\mathcal{C}$ ($N_{\mathcal{C}} \le 3$ walks): $|S_{\mathrm{main}}(\mathcal{C})| \le N_{\mathcal{C}}(K_{\max} - 1) + 2\min(N_{\mathcal{C}}, 2) \le 3 K_{\max} + 1$.\\
  Across $\le 9$ chains: $\le 27 K_{\max} + 9$ (plus $\le 6$ boundary and $\le 6$ minimal-multiple elements $\implies 27 K_{\max} + 21$).
};
\end{tikzpicture}
\caption{How pair-quadruple Betti elements in slot $\{0, 1\} \mid \{2, 3, 4, 5\}$ are counted via the dual maps $\psi^*(h) = F - h + g_0 + g_2 + g_4 + \delta$ and $\psi_*(h) = \psi^*(h) + \delta$ (Theorem~\ref{thm:c6_sharp}). Here $e_{ij} = 1$ if $h - g_i - g_j \in H$ (the edge $i\text{--}j$ lies in $G_h$) and $0$ otherwise; $S_{\mathrm{main}}$ is the set of elements with $a, b \ge 2$ outside the minimal-multiple subset $S_{\mathrm{pure}}$; and $N_{\mathcal{C}} \le 3$ is the number of walks in a same-orientation chain $\mathcal{C} \subseteq \mathcal{B}_{23;45}$. Adding the at most six boundary elements ($a = 1$ or $b = 1$) and the at most six minimal-multiple elements in $S_{\mathrm{pure}}$ (Proposition~\ref{prop:c6_minmult}) gives at most $27 K_{\max}(H) + 21 \le 102$ pair-quadruple elements across all three slots.}
\label{fig:b_c6_injection}
\end{figure}

\needspace{8\baselineskip}
\begin{theorem}[Three-Way Pair-Quadruple Reduction]\label{thm:c6_sharp}
In slot $\{0, 1\} \mid \{2, 3, 4, 5\}$, each of the at most $3$ same-orientation chains $\mathcal{C} \subseteq \mathcal{B}_{23;45}$ receives at most $|S_{\mathrm{main}}(\mathcal{C})| \le 3 K_{\max}(H) + 1$ elements of $S_{\mathrm{main}}$ under the dual maps $\psi^*, \psi_*$. Consequently, across all three pair-quadruple slots (excluding $\{g_0+g_3, g_0+g_5, g_2+g_5\}$), there are at most $27 K_{\max}(H) + 21$ Betti elements.
\end{theorem}

\begin{proof}
Figure~\ref{fig:b_c6_injection} summarizes the injective maps on the three disjoint subsets $S'_{(1,1,1)}, S'_{(1,1,0)}, S'_{(0,1,1)}$ into each same-orientation chain $\mathcal{C} \subseteq \mathcal{B}_{23;45}$ carrying $N_{\mathcal{C}} \in \{0, 1, 2, 3\}$ maximal contiguous walks of lengths $K_i \le K_{\max}(H)$:
\begin{itemize}
\item On $S'_{(1,1,1)}$, both $\psi^*(h)$ and $\psi_*(h) = \psi^*(h) + \delta$ exclude $g_0, g_1$ and have positive coefficients on $\{2, 3\}$ and $\{4, 5\}$, so both belong to the same maximal contiguous walk of $\mathcal{B}_{23;45}$ (and hence to the same chain $\mathcal{C}$). Thus $h \mapsto \psi^*(h)$ injects into adjacent pairs $(b, b + \delta)$ inside walks in $\mathcal{C}$, contributing at most $\sum_{i=1}^{N_{\mathcal{C}}} (K_i - 1) \le N_{\mathcal{C}}(K_{\max} - 1)$.
\item On $S'_{(1,1,0)}$, $\psi^*(h) \in \mathcal{B}_{23;45}$ and $e_{35} = 0$ gives $(\psi^*(h) + \delta) - g_0 = F - (h - g_3 - g_5) \in H$, so $\psi^*(h)$ is the top endpoint of a top-\textup{A}-stopped walk in $\mathcal{C}$, contributing at most $\min(N_{\mathcal{C}}, 2)$ by Lemma~\ref{lem:gaplock}(2).
\item On $S'_{(0,1,1)}$, $\psi_*(h) \in \mathcal{B}_{23;45}$ and $e_{24} = 0$ gives $(\psi_*(h) - \delta) - g_1 = F - (h - g_2 - g_4) \in H$, so $\psi_*(h)$ is the bottom endpoint of a bottom-\textup{A}-stopped walk in $\mathcal{C}$, contributing at most $\min(N_{\mathcal{C}}, 2)$ by Lemma~\ref{lem:gaplock_dn}.
\end{itemize}
When $K_{\max}(H) = 0$, we have $\mathcal{B}_{23;45} = \emptyset$, so $S_{\mathrm{main}} = \emptyset$ and the bound $|S_{\mathrm{main}}(\mathcal{C})| \le 3 K_{\max}(H) + 1 = 1$ holds trivially. When $K_{\max}(H) \ge 1$, summing over $N_{\mathcal{C}} \in \{0, 1, 2, 3\}$ gives $|S_{\mathrm{main}}(\mathcal{C})| \le N_{\mathcal{C}}(K_{\max} - 1) + 2\min(N_{\mathcal{C}}, 2) \in \{0,\; K_{\max} + 1,\; 2K_{\max} + 2,\; 3K_{\max} + 1\} \le 3 K_{\max}(H) + 1$. Across all $\le 9$ chains of the three slots, $|S_{\mathrm{main}}| \le 27 K_{\max}(H) + 9$; adding the $\le 6$ boundary elements ($a = 1$ or $b = 1$) and $|S_{\mathrm{pure}}| \le 6$ (Proposition~\ref{prop:c6_minmult}) gives $27 K_{\max}(H) + 21$.
\end{proof}

\needspace{5\baselineskip}
\section{At Most Three Elements Split Into All Three Pairs ($M_3(H) \le 3$)}\label{sec:three_pair}

Let $\mathcal{B}_{123}$ be the set of three-pair Betti elements (Rosales graph $\{0, 1\} \mid \{2, 3\} \mid \{4, 5\}$), with $M_3(H) := |\mathcal{B}_{123}|$. Matching the notation of Lemma~\ref{lem:axis_uncond}, by Theorem~\ref{thm:nowrap} every $h \in \mathcal{B}_{123}$ has unique unwrapped representations
\[
h = a g_0 + b g_1 = c' g_2 + d' g_3 = c g_4 + d g_5
\]
with all six coefficients $\ge 1$, and by Corollary~\ref{cor:nowrap_x}(2) its three complements $W_{25}(h) = \mu g_0 + \nu g_1$, $W_{05}(h) = \gamma g_2 + \eta g_3$, and $W_{03}(h) = \alpha g_4 + \beta g_5$ are unwrapped. Call an inter-pair edge of $G_x$ \emph{pure-\textup{UP}} if it joins two odd indices $(1, 3), (1, 5), (3, 5)$, \emph{pure-\textup{DN}} if it joins two even indices $(0, 2), (0, 4), (2, 4)$, and \emph{mixed} if it has opposite parity. Define the involution (matching Section~\ref{sec:walk_c6}, since $g_0 + g_2 + g_5 = g_0 + g_2 + g_4 + \delta$)
\[
\psi^*(h) := F - h + g_0 + g_2 + g_5 = (\mu + 1) g_0 + \nu g_1 = (\gamma + 1) g_2 + \eta g_3 = (\alpha + 1) g_4 + \beta g_5.
\]

\begin{lemma}[Single Line, Self-Line Involution, and No Third-Pair Wrap]\label{lem:o12_line}
\leavevmode
\begin{enumerate}
\item All elements of $\mathcal{B}_{123}$ lie on a single step-$\delta$ line.
\item For every $h \in \mathcal{B}_{123}$, all $9$ non-pure-\textup{UP} inter-pair edges of $\psi^*(h)$ vanish ($\psi^*(h) - g_{2i} - g_{2j}, \psi^*(h) - g_{2i} - g_{2j+1} \notin H$ for $i \ne j$), and $\psi^*(h) - h = s\delta$ for some $s \in \Z$.
\item Whenever $s \ge 1$ or $s \le -2$, all three matched pairs shift linearly between $h$ and $\psi^*(h)$: $(\mu+1, \nu) = (a - s, b + s)$, $(\gamma+1, \eta) = (c' - s, d' + s)$, and $(\alpha+1, \beta) = (c - s, d + s)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~For any distinct $h, h' \in \mathcal{B}_{123}$, writing $h' = \hat{a} g_0 + \hat{b} g_1 = \hat{c}' g_2 + \hat{d}' g_3 = \hat{c} g_4 + \hat{d} g_5$, the three differences $a - \hat{a}$, $c' - \hat{c}'$, and $c - \hat{c}$ are nonzero (since all three pairs have unique unwrapped representations and zero inter-pair edges); by pigeonhole, two pairs share the same orientation, so Lemma~\ref{lem:walklock} forces $h' - h \in \delta\Z$.

(2)~Using $g_0 + g_2 + g_5 = g_0 + g_3 + g_4 = g_1 + g_2 + g_4$, we have $\psi^*(h) - g_0 - g_2 = F - (h - g_5) \notin H$ and $\psi^*(h) - g_0 - g_3 = \psi^*(h) - g_1 - g_2 = F - (h - g_4) \notin H$, and cyclically across all three pairs; hence all $9$ non-pure-\textup{UP} inter-pair edges of $\psi^*(h)$ vanish. If $\psi^*(h) = h$, then $s = 0$ and we are done. Suppose $\psi^*(h) \ne h$. On pair $\{0, 1\}$, $(a, b)$ and $(\mu + 1, \nu)$ are strictly incomparable:
if $(a, b) \le (\mu + 1, \nu)$ with strict inequality in one coordinate, then $\psi^*(h) - h = (\mu + 1 - a) g_0 + (\nu - b) g_1 > 0$; substituting $h = c' g_2 + d' g_3$ ($c', d' \ge 1$) into $\psi^*(h)$ creates either $(0, 2)$ or $(1, 2)$ in $\psi^*(h)$, contradiction;
if $(\mu + 1, \nu) \le (a, b)$ strictly, substituting $\psi^*(h) = (\gamma + 1) g_2 + \eta g_3$ ($\gamma + 1 \ge 1$, even if $\eta = 0$) into $h$ creates an inter-pair edge $(0, 2)$ or $(1, 2)$ in $h$, contradiction.
The same holds on $\{2, 3\}$ and $\{4, 5\}$. By pigeonhole, two pairs---without loss of generality $\{0, 1\}$ and $\{2, 3\}$---share the same orientation between $h$ and $\psi^*(h)$.
\begin{itemize}
\item \emph{Subcase $a > \mu + 1, b < \nu$ and $c' > \gamma + 1, d' < \eta$:} Here $b \ge 1$, $d' \ge 1$, $\mu + 1 \ge 1$, $\gamma + 1 \ge 1$, $h$ has no inter-pair edges, and $\psi^*(h)$ has no non-pure-\textup{UP} inter-pair edges. Thus Lemma~\ref{lem:walklock} applies directly with $(h, h') = (h, \psi^*(h))$ on $\{0, 1\}$ and $\{2, 3\}$, giving $\psi^*(h) = h + s\delta$ with $s = a - (\mu + 1) = c' - (\gamma + 1) \ge 1$.
\item \emph{Subcase $a < \mu + 1, b > \nu$ and $c' < \gamma + 1, d' > \eta$:} Set $k_1 := (\mu + 1) - a \in [1, \mu]$, $k_2 := b - \nu \in [1, b]$, $m_1 := (\gamma + 1) - c' \in [1, \gamma]$, and $m_2 := d' - \eta \in [1, d']$, so $h - \psi^*(h) = k_2 g_1 - k_1 g_0 = m_2 g_3 - m_1 g_2$.
  \begin{itemize}
  \item If $k_2 > k_1$ and $m_2 > m_1$: since $k_1 < \mu + 1$ and $m_1 < \gamma + 1$ cannot satisfy both $k_1 \ge \gamma + 1$ and $m_1 \ge \mu + 1$, either $k_1 \le \gamma$ (so $h = (\psi^*(h) + k_1\delta) + (k_2 - k_1) g_1 = (\gamma + 1 - k_1) g_2 + (\eta + k_1) g_3 + (k_2 - k_1) g_1$ creates $(1, 2)$ in $h$) or $m_1 \le \mu$ (so $h = (\psi^*(h) + m_1\delta) + (m_2 - m_1) g_3$ creates $(0, 3)$ in $h$).
  \item If $k_2 < k_1$ and $m_2 < m_1$: since $k_2 \le b$ and $m_2 \le d'$ cannot satisfy both $k_2 > d'$ and $m_2 > b$, either $k_2 \le d'$ (so $\psi^*(h) = (h - k_2\delta) + (k_1 - k_2) g_0 = (c' + k_2) g_2 + (d' - k_2) g_3 + (k_1 - k_2) g_0$ creates $(0, 2)$ in $\psi^*(h)$) or $m_2 \le b$ (so $\psi^*(h) = (h - m_2\delta) + (m_1 - m_2) g_2$ creates $(0, 2)$ in $\psi^*(h)$).
  \item If $k_2 \ge k_1$ and $m_2 \le m_1$ with not both equal (symmetric to $k_2 \le k_1, m_2 \ge m_1$): then $(m_2 - k_1)\delta = (k_2 - k_1) g_1 + (m_1 - m_2) g_2 > 0$ gives $1 \le m_2 - k_1 < d'$. Rewriting $(m_2 - k_1) g_3 = (m_1 - k_1) g_2 + (k_2 - k_1) g_1$ and substituting into $h = c' g_2 + d' g_3$ either creates $(1, 2)$ in $h$ (if $k_2 > k_1$) or contradicts $d' < c_{32}$ (if $k_2 = k_1$).
  \end{itemize}
  Hence $k_1 = k_2$ and $m_1 = m_2$, giving $\psi^*(h) = h - k_1 \delta$ (so $s = -k_1 \le -1$) with linear shifts on $\{0, 1\}$ and $\{2, 3\}$.
\end{itemize}

(3)~Write $\alpha + 1 = c - s + k_4 c_{45}$ and $\beta = d + s - k_4 c_{54}$ with $k_4 \in \Z$.

\emph{Case $s \ge 1$.} By (2), $(\mu + 1, \nu) = (a - s, b + s)$ and $(\gamma + 1, \eta) = (c' - s, d' + s)$, so $a - s \ge 1$, $b + s < c_{10}$, $c' - s \ge 1$, and $d' + s < c_{32}$.
\begin{itemize}
\item If $k_4 \le -1$: then $\beta = d + s - k_4 c_{54} > c_{54}$, contradicting unwrappedness of $W_{03}(h)$.
\item If $k_4 \ge 2$: then $\alpha + 1 \le c_{45}$ forces $s > c_{54}$, so $\psi^*(h) = (a - s + c_{54}) g_0 + (b + s - c_{54}) g_1 + (c_{45} - c_{54}) g_4$ has $a - s + c_{54} \ge 2$ and $c_{45} - c_{54} \ge 1$, creating the forbidden edge $(0, 4)$ in $\psi^*(h)$.
\item If $k_4 = 1$: set $t_0 := c_{54} - d \in [1, s]$, so $\beta = s - t_0 \in [0, s - 1]$. First check that for every $t \in [1, s]$, all $8$ inter-pair edges between $\{4, 5\}$ and $\{0, 1, 2, 3\}$ vanish in $h + t\delta$: indeed, $W_{05}(h) = \gamma g_2 + (d' + s) g_3$ has $\eta = d' + s \ge s + 1 \ge t + 1$, so $F - (h + t\delta - g_0 - g_5) = W_{05}(h) - t\delta \in H$, $F - (h + t\delta - g_0 - g_4) = W_{05}(h) - (t + 1)\delta \in H$, and $F - (h + t\delta - g_1 - g_5) = W_{05}(h) - (t - 1)\delta \in H$ (using $\eta \ge t + 1$ for $t \le s$), excluding all four $\{0, 1\}$--$\{4, 5\}$ edges in $h + t\delta$; the same check with $W_{25}(h)$ ($\nu = b + s \ge t + 1$) excludes all four $\{2, 3\}$--$\{4, 5\}$ edges.

At $t = t_0$, using $c_{54} g_5 = c_{45} g_4$ gives $h + t_0\delta = (c - t_0) g_4 + c_{54} g_5 = (c_{45} + c - t_0) g_4$. If $c \ge t_0$, then $h + t_0\delta$ is wrapped on $\{4, 5\}$ while admitting the outside representation $(a - t_0) g_0 + (b + t_0) g_1$ with zero $\{4, 5\}$-edges, contradicting Theorem~\ref{thm:nowrap}. Thus $c < t_0$, so $M := c_{45} - (t_0 - c) < c_{45}$ and $(h + t_0\delta) - g_5 \notin H$ by Theorem~\ref{thm:nowrap}. Set $Y := F - (h + t_0\delta - g_5) \in H$. We exclude $g_5, g_4, g_1, g_3$ from $Y$:
first, $Y - g_5 = F - (h + t_0\delta) \notin H$ and $Y - g_4 = F - (h + (t_0 - 1)\delta) \notin H$ (since $h + (t_0 - 1)\delta = (a - t_0 + 1) g_0 + (b + t_0 - 1) g_1 \in H$);
second, since $h + t_0\delta = M g_4$ ($M \ge 1$) and $g_1 - g_5 = g_0 - g_4$, we have $h + t_0\delta - g_5 + g_1 = (M - 1) g_4 + g_0 \in H$, so $Y - g_1 \notin H$, and symmetrically $h + t_0\delta - g_5 + g_3 = (M - 1) g_4 + g_2 \in H$, so $Y - g_3 \notin H$.
Therefore $Y = u_0 g_0 + v_0 g_2 \in \langle g_0, g_2 \rangle$. Adding $g_0 + g_2$ and using $F - (h + t_0\delta) + g_0 + g_2 + g_5 = \psi^*(h) - t_0\delta = h + \beta\delta$ yields
\[
h + \beta\delta = (u_0 + 1) g_0 + (v_0 + 1) g_2.
\]
If $\beta = 0$, this gives $h = (u_0 + 1) g_0 + (v_0 + 1) g_2$, creating a forbidden $(0, 2)$ edge in $h \in \mathcal{B}_{123}$. If $1 \le \beta \le s - 1$, compare $(u_0 + 1) g_0 + (v_0 + 1) g_2$ with $h + \beta\delta = (a - \beta) g_0 + (b + \beta) g_1 = (c' - \beta) g_2 + (d' + \beta) g_3$:
  \begin{itemize}
  \item if $u_0 + 1 \le a - \beta$ and $v_0 + 1 \le c' - \beta$, then subtracting $(u_0 + 1) g_0$ from $(a - \beta) g_0 + (b + \beta) g_1$ gives $(v_0 + 1) g_2 = (a - \beta - u_0 - 1) g_0 + (b + \beta) g_1$; substituting $(v_0 + 1) g_2$ into $h = c' g_2 + d' g_3$ (valid since $v_0 + 1 \le c' - \beta < c'$) creates a forbidden $(1, 3)$ edge in $h$;
  \item if $u_0 + 1 > a - \beta$ (or symmetrically $v_0 + 1 > c' - \beta$), then $(b + \beta) g_1 = (u_0 + 1 - a + \beta) g_0 + (v_0 + 1) g_2$; substituting $(b + \beta) g_1$ into $\psi^*(h) = (a - s) g_0 + (b + s) g_1$ (valid since $b + \beta < b + s$) creates the forbidden edge $(0, 2)$ in $\psi^*(h)$.
  \end{itemize}
\end{itemize}
Hence $k_4 = 0$.

\emph{Case $s \le -2$.} Write $\psi^*(h) = h - s'\delta$ ($s' \ge 2$) and consider $\psi_*(h) := \psi^*(h) + \delta = h - (s' - 1)\delta$, which has no non-pure-\textup{DN} inter-pair edges (exact parity mirror of $\psi^*(h)$: $\psi_*(h) - g_1 - g_3 = F - (h - g_4) \notin H$, etc.). Here $\alpha = c + (s' - 1) + k_4 c_{45}$ and $\beta + 1 = d - (s' - 1) - k_4 c_{54}$. If $k_4 \ge 1$ then $\alpha > c_{45}$, contradicting unwrappedness of $W_{03}(h)$. If $k_4 \le -2$, then $\alpha \ge 0$ and $c < c_{45}$ force $s' - 1 \ge 2 c_{45} - c > c_{45}$, so $b \ge s' > c_{45}$ (from $\nu = b - s' \ge 0$); using $c_{45}\delta = (c_{45} - c_{54}) g_5$ with $c_{45} > c_{54}$ gives $h = (a + c_{45}) g_0 + (b - c_{45}) g_1 + (c_{45} - c_{54}) g_5$, creating the forbidden edge $(0, 5)$ in $h$. If $k_4 = -1$, setting $t_0 := c_{45} - c \in [1, s' - 1]$ gives $h - t_0\delta = (d - t_0 + c_{54}) g_5$; if $d \ge t_0$, this wraps on $\{4, 5\}$ while admitting an outside representation $(a + t_0) g_0 + (b - t_0) g_1$ with zero $\{4, 5\}$-edges (excluded identically to the positive-shift case), contradicting Theorem~\ref{thm:nowrap}. Hence $d < t_0$, so $h - t_0\delta = M' g_5$ ($1 \le M' < c_{54}$) with $Y' := F - (h - t_0\delta - g_4) = u'_0 g_1 + v'_0 g_3$ (excluding $g_4, g_5$ by membership and $g_0, g_2$ via $(M' - 1) g_5 + g_1, (M' - 1) g_5 + g_3 \in H$), whence $h - (s' - 1 - t_0)\delta = (u'_0 + 1) g_1 + (v'_0 + 1) g_3$ yields the exact parity-mirror contradiction in $h$ or $\psi_*(h)$. Hence $k_4 = 0$.
\end{proof}

\begin{theorem}[Sharp Three-Pair Bound $M_3(H) \le 3$]\label{thm:o12_sharp}
In every constant-step symmetric $e = 6$ numerical semigroup $H$, either $\mathcal{B}_{123} = \emptyset$ (so $M_3(H) = 0$, as in $\langle 7, 8, 9, 10, 11, 12 \rangle$) or $\mathcal{B}_{123}$ forms a single contiguous step-$\delta$ walk $h_1, \dots, h_K$ satisfying $\psi^*(h_1) \in \{h_K, h_K - \delta\}$ and $M_3(H) = K \le 3$. Equality $M_3(H) = 3$ is attained.
\end{theorem}

\begin{proof}
If $\mathcal{B}_{123} = \emptyset$, then $M_3(H) = 0$ and there is nothing to prove; assume henceforth that $\mathcal{B}_{123} \ne \emptyset$. By Lemma~\ref{lem:o12_line}(3), if $h \in \mathcal{B}_{123}$ has $\psi^*(h) = h + s\delta$ ($s \ge 1$), then for every $1 \le t \le s$, $h + t\delta$ has positive coefficients on all six generators and zero inter-pair edges (e.g., $W_{03}(h) - (t + 1)\delta \in H$ since $\beta = d + s \ge s + 1 > t$), so $h + t\delta \in \mathcal{B}_{123}$; symmetrically, if $\psi^*(h) = h - s'\delta$ ($s' \ge 2$), then $h - t\delta \in \mathcal{B}_{123}$ for all $1 \le t \le s' - 1$. Writing $h_1 < \dots < h_K$ for the min-to-max span of $\mathcal{B}_{123}$ along its step-$\delta$ line, we have $\psi^*(h_1) - h_K = \psi^*(h_K) - h_1$: if this difference were $\ge \delta$ then $h_K + \delta \in \mathcal{B}_{123}$, and if it were $\le -2\delta$ then $h_1 - \delta \in \mathcal{B}_{123}$. Hence $h_1 - \delta \le \psi^*(h_K)$ and $\psi^*(h_1) \le h_K$, so $\mathcal{B}_{123} = \{h_1, \dots, h_K\}$ is a single contiguous walk with $\psi^*(h_1) \in \{h_K, h_K - \delta\}$, i.e., $h_1 + h_K \in \{F + g_0 + g_2 + g_5,\; F + g_0 + g_2 + g_5 + \delta\}$.

Assume for contradiction $K \ge 4$ (so $a_1, b_K, c'_1, d'_K, c_1, d_K \ge K \ge 4$). Look at the neighboring degrees $h_0 := h_1 - \delta$ and $h_{K+1} := h_K + \delta$. Since $h_1, h_K \in \mathcal{B}_{123}$, $h_0$ has no pure-\textup{DN} or mixed inter-pair edges (only possible pure-\textup{UP} edges $(1, 3), (1, 5), (3, 5)$) and $h_{K+1}$ has no pure-\textup{UP} or mixed inter-pair edges (only possible pure-\textup{DN} edges $(0, 2), (0, 4), (2, 4)$).
\begin{itemize}
\item \emph{Case 1 (At least one end has an inter-pair edge):} By parity and pair symmetry, assume $h_{K+1} - g_0 - g_2 \in H$. Since $h_{K+1}$ excludes $g_1, g_3, g_5$ from $h_{K+1} - g_0 - g_2$, we have $h_{K+1} = (p' + 1) g_0 + (q' + 1) g_2 + s' g_4 \in \SDN$. By Lemma~\ref{lem:axis_uncond}(2), $A := a_K - (p' + 1) \ge 0$, $C' := c'_K - (q' + 1) \ge 0$, and $C := c_K - s' \ge 0$. Subtracting $h_{K+1} = h_K + \delta$ from $3 h_K = (a_K g_0 + b_K g_1) + (c'_K g_2 + d'_K g_3) + (c_K g_4 + d_K g_5)$ yields $2 h_K - \delta = A g_0 + C' g_2 + C g_4 + b_K g_1 + d'_K g_3 + d_K g_5$. Substituting $h_1 + h_K = 2 h_K - (K - 1)\delta$ into $F = h_1 + h_K - g_0 - g_2 - g_5$ (when $\psi^*(h_1) = h_K$) and using $g_1 + g_3 + g_5 - (g_0 + g_2 + g_5) = 2\delta$ gives
\[
F = A g_0 + C' g_2 + C g_4 + (b_K - 1) g_1 + (d'_K - 1) g_3 + (d_K - 1) g_5 - (K - 4)\delta.
\]
Converting $K - 4$ copies of $g_1 \to g_0 + \delta$ (valid since $b_K - 1 \ge K - 1 > K - 4$) yields $F \in H$, contradiction. (When $\psi^*(h_1) = h_K - \delta$, the shift is $-(K - 3)\delta$, ruling out every $K \ge 3$.)
\item \emph{Case 2 (Neither end has an inter-pair edge):} Because $h_{K+1}$ has no inter-pair edge and does not lie in $\mathcal{B}_{123}$, at least one of $a_K, c'_K, c_K$ equals $1$ (if all three were $\ge 2$, then $h_{K+1} = (a_K - 1) g_0 + (b_K + 1) g_1 = (c'_K - 1) g_2 + (d'_K + 1) g_3 = (c_K - 1) g_4 + (d_K + 1) g_5$ would belong to $\mathcal{B}_{123}$); similarly at least one of $b_1, d'_1, d_1$ equals $1$. We cannot have both $b_1 = d'_1 = d_1 = 1$ and $a_K = c'_K = c_K = 1$ (else $h_0 = (K+1) g_0 = (K+1) g_2 = (K+1) g_4 \implies g_0 = g_2 = g_4$). Without loss of generality (by parity and pair symmetry), $c_K = 1$ and $a_K \ge 2$, so $h_{K+1} = (a_K - 1) g_0 + (b_K + 1) g_1 = (d_K + 1) g_5$ and $h_{K+2} = (a_K - 2) g_0 + (b_K + 2) g_1 \in H$. Since $h_{K+1}$ has no inter-pair edges, Theorem~\ref{thm:nowrap} gives $h_{K+1} - g_4 \notin H$, so $Y_{\mathrm{top}} := F - h_{K+1} + g_4 \in H$. Check every generator in $Y_{\mathrm{top}}$: $Y_{\mathrm{top}} - g_4 = F - h_{K+1} \notin H$; $Y_{\mathrm{top}} - g_5 = F - h_{K+2} \notin H$; and for $j \in \{0, 2\}$, $Y_{\mathrm{top}} - g_j = F - (h_{K+1} - g_4 + g_j) = F - (d_K g_5 + g_{j+1}) \notin H$ (since $d_K \ge 1$). Hence $Y_{\mathrm{top}} = u_0 g_1 + v_0 g_3 \in \langle g_1, g_3 \rangle$. Rewriting via $\psi^*(h_K) = F - h_K + g_0 + g_2 + g_5 = (F - h_{K+1} + g_4) + g_1 + g_3 = Y_{\mathrm{top}} + g_1 + g_3$ gives $\psi^*(h_K) = (u_0 + 1) g_1 + (v_0 + 1) g_3$, creating a forbidden $(1, 3)$ inter-pair edge in $h_1$ (if $\psi^*(h_1) = h_K$, so $\psi^*(h_K) = h_1$) or in $h_0$ (if $\psi^*(h_1) = h_K - \delta$, so $\psi^*(h_K) = h_1 - \delta = h_0$, contradicting the assumption that $h_0$ has no inter-pair edge), contradiction.
\end{itemize}
Hence $M_3(H) = K \le 3$. Sharpness is attained, for example, by $H = \langle 112, 143, 80, 111, 140, 171 \rangle$ ($\delta = 31$, $F = 881$), whose three-pair Betti walk is $\{591, 622, 653\}$.
\end{proof}

\section{How Long a Walk Can Be: All Stop Types Except \textup{AA}}\label{sec:CBA_BB}

Throughout Sections~\ref{sec:CBA_BB} and~\ref{sec:AA}, fix a maximal contiguous two-pair walk $h_1, \dots, h_K$ ($h_r = h_1 + (r - 1)\delta$, $K \ge 1$) in slot $\mathcal{B}_{01;45}$ (absent pair $\{2, 3\}$). By Theorem~\ref{thm:nowrap}, every $h_r$ has unique unwrapped representations
\[
h_r = a_r g_0 + b_r g_1 = c_r g_4 + d_r g_5 \qquad (1 \le a_r < c_{01},\; 1 \le b_r < c_{10},\; 1 \le c_r < c_{45},\; 1 \le d_r < c_{54}),
\]
with linear shifts $a_r = a_K + K - r$, $b_r = b_1 + r - 1$, $c_r = c_K + K - r$, $d_r = d_1 + r - 1$ (hence $a_1, b_K, c_1, d_K \ge K$). Put $h_0 := h_1 - \delta$ and $h_{K+1} := h_K + \delta$. Since $h_1, h_K \in \mathcal{B}_{01;45}$, we automatically have $h_0 - g_2 = h_1 - g_3 \notin H$, $h_{K+1} - g_3 = h_K - g_2 \notin H$, and zero mixed inter-pair edges $(0, 5), (1, 4)$ at both $h_0$ and $h_{K+1}$. At each end, the walk stops for one of three exhaustive reasons (reading ordered stop types as $(\text{lower}, \text{upper}) \in \{\textup{A}, \textup{B}, \textup{C}\}^2$):
\begin{itemize}
\item \emph{Type~\textup{A} (exterior stop):} $h_0 - g_3 \in H$ (lower), respectively $h_{K+1} - g_2 \in H$ (upper);
\item \emph{Type~\textup{C} (inter-pair edge stop):} not Type~\textup{A}, and $G_{h_0}$ (resp.\ $G_{h_{K+1}}$) has an inter-pair edge between $\{0, 1\}$ and $\{4, 5\}$;
\item \emph{Type~\textup{B} (pure-power boundary stop):} neither Type~\textup{A} nor Type~\textup{C} (forcing $b_1 = 1$ or $d_1 = 1$ at $h_0$, resp.\ $a_K = 1$ or $c_K = 1$ at $h_{K+1}$, by maximality of the walk).
\end{itemize}
Write $X_r := F - h_r + g_0 + g_5 = \gamma_r g_2 + \eta_r g_3 \in S_{23}$ ($1 \le r \le K$; unwrapped by Corollary~\ref{cor:nowrap_x}(1)).

\subsection{Foundational walk barriers}

\begin{lemma}[Six-Axis Membership and Herzog Barriers]\label{lem:6axis}
For every two-pair walk $h_1, \dots, h_K$ ($K \ge 2$):
\begin{enumerate}
\item $K + 1 \le \min(c_{10}, c_{32}, c_{54})$.
\item $m_1 \ge b_K + 1$, $m_5 \ge d_K + 1$, $m'_0 \ge a_1 + 1$, $m'_4 \ge c_1 + 1$, $m_3 \ge \eta_1 + 1$ (and $m_3 \ge \eta_1 + \min(\gamma_1, r_{31} + r_{35}) + 1$, so $m_3 \ge \eta_1 + 2$ whenever $\gamma_1 \ge 1$ and $m_3 \ge \eta_1 + 3$ whenever $\gamma_1 \ge 2$), and symmetrically $m'_2 \ge \gamma_K + \min(\eta_K, r'_{20} + r'_{24}) + 1$.
\item $(b_K - 1, 0, 0), (0, \eta_1 - 1, 0), (0, 0, d_K - 1) \in \DUP$ and $(a_1 - 1, 0, 0), (0, \gamma_K - 1, 0), (0, 0, c_1 - 1) \in \DDN$.
\item \textup{(Herzog substitution barrier)} For every $1 \le r \le K$, no relation $A g_1 = B g_3 + C g_5$ ($A \ge 1$) in $\SUP$ can satisfy $B \le \eta_r$ and $C \le d_r$ (or $B = \eta_r + 1$, $C \le d_r - 1$, and $\gamma_r \ge 1$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~By Theorem~\ref{thm:nowrap}, $c_{10} > b_K \ge K$ and $c_{54} > d_K \ge K$, so $K + 1 \le \min(c_{10}, c_{54})$. Moreover, since $b_1 \ge 1$, we have $h_0 = (a_1 + 1) g_0 + (b_1 - 1) g_1 \in H$ unconditionally; since $c_{32} \delta = (c_{23} - c_{32}) g_2$, having $K \ge c_{32}$ gives $h_{c_{32}} = h_0 + (c_{23} - c_{32}) g_2 \in H + g_2$, contradicting $h_{c_{32}} \in \mathcal{B}_{01;45}$. Thus $K + 1 \le c_{32}$.

(2)~If $m_1 \le b_K$, substituting $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ into $h_K = a_K g_0 + b_K g_1$ introduces $g_3$ or a $(0, 5)$ cross-edge into $h_K$; symmetrically for $m_5, m'_0, m'_4$. For $m_3$: $X_1 = \gamma_1 g_2 + \eta_1 g_3$ excludes $g_1, g_5$, forcing $m_3 \ge \eta_1 + 1$. Set $t_0 := \min(\gamma_1, r_{31} + r_{35})$ and let $t := \min(t_0, m_3)$. Pick $0 \le t_1 \le r_{31}$ and $0 \le t_5 \le r_{35}$ with $t_1 + t_5 = t$. Subtracting $t\delta$ from $m_3 g_3 = r_{31} g_1 + r_{35} g_5$ yields
\[
t g_2 + (m_3 - t) g_3 = (r_{31} - t_1) g_1 + t_1 g_0 + (r_{35} - t_5) g_5 + t_5 g_4 \in \langle g_0, g_1, g_4, g_5 \rangle \setminus \{0\}.
\]
If $m_3 \le t_0$, then $t = m_3 \le \gamma_1$, so this substitutes $m_3 g_2$ directly into $X_1 = \gamma_1 g_2 + \eta_1 g_3$, placing a generator from $\{0, 1, 4, 5\}$ in $X_1$, contradiction. Hence $m_3 > t_0$, so $t = t_0 < m_3$, and avoiding a $\{0, 1, 4, 5\}$-term inside $X_1$ forces $m_3 - t_0 \ge \eta_1 + 1$. Note that $r_{31} + r_{35} \ge 2$ by minimal generation of $g_1, g_5$.

(3)~If $b_K g_1 - g_0 = (b_K - 1) g_1 + \delta \in H$, then $h_K = (a_K + 1) g_0 + (b_K g_1 - g_0)$ forces $b_K g_1 - g_0 \in S_{01}$, contradicting $b_K < c_{10}$; hence $(b_K - 1, 0, 0) \in \DUP$ (and symmetrically the other three axes). Moreover, by Corollary~\ref{cor:nowrap_x}(1), $\eta_1 = \eta_K + K - 1 \ge 1$ and $X_1 = (\gamma_1 + 1) g_2 + ((\eta_1 - 1) g_3 + \delta)$; if $(\eta_1 - 1) g_3 + \delta \in H$, it must lie in $S_{23}$ and force $\eta_1 \ge c_{32}$, contradicting Corollary~\ref{cor:nowrap_x}(1). Thus $(0, \eta_1 - 1, 0) \in \DUP$, and symmetrically $(0, \gamma_K - 1, 0) \in \DDN$.

(4)~From $F + g_1 = h_r + X_r - g_4 = (c_r - 1) g_4 + d_r g_5 + \gamma_r g_2 + \eta_r g_3 = c_r g_4 + (d_r - 1) g_5 + (\gamma_r - 1) g_2 + (\eta_r + 1) g_3$ (the second valid when $\gamma_r \ge 1$), substituting $B g_3 + C g_5 = A g_1$ and canceling $g_1$ yields $F \in H$.
\end{proof}

\subsection{Bounds for all five \textup{C}-stopped types ($K \le 1$)}

\begin{proposition}[Bound for \textup{C}-Stopped Walks]\label{prop:c_kill}
Every two-pair walk $h_1, \dots, h_K$ in $\mathcal{B}_{01;45}$ with a Type-\textup{C} stop at either end (\textup{CC}, \textup{CA}, \textup{AC}, \textup{CB}, or \textup{BC}) satisfies $K \le 1$.
\end{proposition}

\begin{proof}
Assume for contradiction $K \ge 2$ and $h_0$ is a Type-\textup{C} stop (upper Type-\textup{C} is the parity mirror). Since $h_0 - g_2, h_0 - g_3 \notin H$ and mixed inter-pair edges $(0, 5), (1, 4)$ vanish at $h_0$, either $h_0 - g_1 - g_5 \in H$ or $h_0 - g_0 - g_4 \in H$.
\begin{itemize}
\item If $h_0 - g_1 - g_5 \in H$: any factorization of $h_0$ using both $g_1$ and $g_5$ cannot use $g_0, g_2, g_3$, or $g_4$ (else an exterior generator or forbidden mixed cross-edge occurs in $h_0$), giving $h_0 = (p + 1) g_1 + (s + 1) g_5 \in \SUP$ ($p, s \ge 0$). By Lemma~\ref{lem:axis_uncond}(1), $B := b_1 - (p + 1) \ge 0$ and $D := d_1 - (s + 1) \ge 0$. Subtracting $h_0$ from $2 h_1 = (a_1 g_0 + b_1 g_1) + (c_1 g_4 + d_1 g_5)$ yields
\[
h_2 = 2 h_1 - h_0 = a_1 g_0 + B g_1 + c_1 g_4 + D g_5,
\]
creating a forbidden $(0, 4)$ inter-pair edge in $G_{h_2}$ (since $a_1, c_1 \ge 1$ and $K \ge 2$), contradiction.
\item If $h_0 - g_0 - g_4 \in H$ (and $h_0 - g_1 - g_5 \notin H$): any factorization of $h_0$ using both $g_0$ and $g_4$ cannot use $g_1, g_2, g_3$, or $g_5$, giving $h_0 = (x + 1) g_0 + (y + 1) g_4$ ($x, y \ge 0$). If $x + 1 \ge a_1 + 1$, then $h_0 = (a_1 + 1) g_0 + (b_1 - 1) g_1$ forces $b_1 \ge 2$ and $(b_1 - 1) g_1 = (x - a_1) g_0 + (y + 1) g_4$, which substitutes into $h_1 = a_1 g_0 + b_1 g_1$ to create a $(1, 4)$ cross-edge, contradiction. Thus $x + 1 \le a_1$, and symmetrically $y + 1 \le c_1$. Subtracting $h_0$ from $2 h_1$ yields $h_2 = (a_1 - x - 1) g_0 + b_1 g_1 + (c_1 - y - 1) g_4 + d_1 g_5$, creating a forbidden $(1, 5)$ inter-pair edge in $G_{h_2}$, contradiction. \qedhere
\end{itemize}
\end{proof}

\subsection{Pure-power boundary corners and bounds for \textup{BA}/\textup{AB} walks ($K \le 3$)}

We first isolate the shared corner-comparison lemma for any walk with a lower Type-\textup{B} stop; it will be used in both Proposition~\ref{prop:ba_sharp} (\textup{BA}/\textup{AB}) and Proposition~\ref{prop:bb_sharp} (\textup{BB}).

\begin{lemma}[Corner Comparison at a Lower Type-\textup{B} Stop]\label{lem:bot_compare}
Let $h_1, \dots, h_K$ ($K \ge 2$) be a two-pair walk in $\mathcal{B}_{01;45}$ whose lower stop $h_0$ is Type-\textup{B} with $b_1 = 1$ (so $h_0 = (a_1 + 1) g_0 = (c_1 + 1) g_4 + (d_1 - 1) g_5$). Then:
\begin{enumerate}
\item $Y_{\mathrm{bot}} := F - h_0 + g_1$ lies in $\SDN$, say $Y_{\mathrm{bot}} = u'_0 g_0 + v'_0 g_2 + w'_0 g_4$ (with $u'_0 = 0$ if $d_1 \ge 2$), giving a corner $P_{\mathrm{bot}} := (a_1 + u'_0, v'_0, w'_0) \in \ZDN(F + \delta)$ that satisfies $Y_{\mathrm{bot}} + g_4 = X_1 + \delta$ and $v'_0 \le \gamma_1$.
\item For \emph{every} corner $Q = (\tilde{u}, \tilde{v}, \tilde{w}) \in \ZDN(F + \delta)$ with $\tilde{v} > v'_0$, we have $\tilde{v} - v'_0 \ge m'_2$ (and in particular $\tilde{v} \ge m'_2$ and $m'_2 g_2 - \delta \notin H$).
\end{enumerate}
Symmetrically, at an upper Type-\textup{B} stop $h_{K+1}$ with $c_K = 1$, $Y_{\mathrm{top}} := F - h_{K+1} + g_4 = u_0 g_1 + v_0 g_3 + w_0 g_5 \in \SUP$ (with $w_0 = 0$ if $a_K \ge 2$) yields a corner $P_{\mathrm{top}} := (u_0, v_0, d_K + w_0) \in \ZUP(F - \delta)$ with $Y_{\mathrm{top}} + g_1 = X_K - \delta$ and $v_0 \le \eta_K$, and any corner $P = (\tilde{u}, \tilde{v}, \tilde{w}) \in \ZUP(F - \delta)$ with $\tilde{v} > v_0$ satisfies $\tilde{v} - v_0 \ge m_3$ (and hence $m_3 g_3 + \delta \notin H$).
\end{lemma}

\begin{proof}
Since $h_0$ has an outside representation $(c_1 + 1) g_4 + (d_1 - 1) g_5$ and no inter-pair edges from $\{0, 1\}$, Theorem~\ref{thm:nowrap} gives $h_0 - g_1 \notin H$. Thus $Y_{\mathrm{bot}} := F - h_0 + g_1 \in H$. We exclude the three odd generators from $Y_{\mathrm{bot}}$: $Y_{\mathrm{bot}} - g_1 = F - h_0 \notin H$; $Y_{\mathrm{bot}} - g_3 = F - (h_0 - g_1 + g_3) = F - (a_1 g_0 + g_2) \notin H$ (since $h_0 - g_1 + g_3 = h_1 + g_2 - g_1 = a_1 g_0 + g_2 \in H$); and $Y_{\mathrm{bot}} - g_5 = F - (h_0 - g_1 + g_5) = F - (a_1 g_0 + g_4) \notin H$ (since $h_0 - g_1 + g_5 = h_1 + g_4 - g_1 = a_1 g_0 + g_4 \in H$). Hence $Y_{\mathrm{bot}} = u'_0 g_0 + v'_0 g_2 + w'_0 g_4 \in \SDN$. When $d_1 \ge 2$, we have $h_{-1} := h_0 - \delta = (c_1 + 2) g_4 + (d_1 - 2) g_5 \in H$, so $Y_{\mathrm{bot}} - g_0 = F - h_{-1} \notin H$, forcing $u'_0 = 0$. Adding $a_1 g_0 = h_0 - g_0$ to $Y_{\mathrm{bot}}$ gives $P_{\mathrm{bot}} \cdot \mathbf{g}_{\mathrm{dn}} = F + \delta$, so $P_{\mathrm{bot}} \in \ZDN(F + \delta)$, and $Y_{\mathrm{bot}} + g_4 = F - (h_1 - \delta) + g_1 + g_4 = F - h_1 + g_0 + g_5 + \delta = X_1 + \delta$.

(1)~To prove $v'_0 \le \gamma_1$, assume for contradiction $v'_0 \ge \gamma_1 + 1$ and set $t_0 := v'_0 - \gamma_1 \ge 1$. Since $K \ge 2$, Corollary~\ref{cor:nowrap_x}(1) gives $\eta_1 \ge K - 1 \ge 1$, so $W_{\mathrm{DN}}(u'_0, t_0 - 1, w'_0 + 1) = (u'_0 g_0 + t_0 g_2 + (w'_0 + 1) g_4) - g_2 - \delta = (\eta_1 - 1) g_3 + \delta$. Since $X_1 = (\gamma_1 + 1) g_2 + ((\eta_1 - 1) g_3 + \delta)$ is unwrapped in $S_{23}$, we have $(\eta_1 - 1) g_3 + \delta \notin H$. By Proposition~\ref{prop:z3dual}(1), some corner $Q' = (u'', v'', w'') \in \ZDN(F + \delta)$ covers $(u'_0, t_0 - 1, w'_0 + 1)$, so $u'' \ge u'_0$, $v'' \ge t_0 - 1$, and $w'' \ge w'_0 + 1 > w'_0$. Compare $Q'$ with $P_{\mathrm{bot}} = (a_1 + u'_0, v'_0, w'_0)$:
\begin{itemize}
\item If $u'' \ge a_1 + u'_0$: since $Q' \cdot \mathbf{g}_{\mathrm{dn}} = P_{\mathrm{bot}} \cdot \mathbf{g}_{\mathrm{dn}}$, we must have $v'' < v'_0$, giving $(v'_0 - v'') g_2 = (u'' - a_1 - u'_0) g_0 + (w'' - w'_0) g_4$ with $1 \le v'_0 - v'' \le v'_0 - (t_0 - 1) = \gamma_1 + 1$. Substituting into $X_1 = \gamma_1 g_2 + \eta_1 g_3$ (converting one $g_3 \to g_2 + \delta$ and absorbing $+\delta$ into $g_4 \to g_5$ when $v'_0 - v'' = \gamma_1 + 1$) places $g_4$ or $g_5$ inside $X_1$, contradiction.
\item If $u'' < a_1 + u'_0$ and $v'' \ge v'_0$: then $(a_1 + u'_0 - u'') g_0 = (v'' - v'_0) g_2 + (w'' - w'_0) g_4$ with $1 \le a_1 + u'_0 - u'' \le a_1$, substituting into $h_1 = a_1 g_0 + g_1$ to create a $(1, 4)$ cross-edge in $h_1$, contradiction.
\item If $u'' < a_1 + u'_0$ and $v'' < v'_0$: put $A_0 := a_1 + u'_0 - u'' \in [1, a_1]$, $B_0 := v'_0 - v'' \in [1, \gamma_1 + 1]$, and $C_0 := w'' - w'_0 \ge 1$, so $A_0 g_0 + B_0 g_2 = C_0 g_4$. Substituting into $F + g_4 = h_1 + X_1 - g_0 - g_5 + g_4 = a_1 g_0 + \gamma_1 g_2 + \eta_1 g_3$ cancels $g_4$ to give $F \in H$ if $B_0 \le \gamma_1$; if $B_0 = \gamma_1 + 1$, rewriting one $g_3 = g_2 + \delta$ gives $F + g_4 = (a_1 - A_0) g_0 + C_0 g_4 + (\eta_1 - 1) g_3 + \delta$, giving $F \in H$ if $C_0 \ge 2$ and contradicting minimal generation $g_4 = A_0 g_0 + (\gamma_1 + 1) g_2$ if $C_0 = 1$.
\end{itemize}
Thus $v'_0 \le \gamma_1$.

(2)~Let $Q = (\tilde{u}, \tilde{v}, \tilde{w}) \in \ZDN(F + \delta)$ satisfy $\tilde{v} > v'_0$. Note that if $\tilde{v} - v'_0 \ge m'_2$, then $\tilde{v} \ge m'_2$, so $(0, m'_2, 0) \le Q \in \DDN$ forces $m'_2 g_2 - \delta \notin H$ by Proposition~\ref{prop:z3dual}(1). Thus it suffices to prove $\tilde{v} - v'_0 \ge m'_2$.
\begin{itemize}
\item \emph{Subcase $d_1 \ge 2$:} Then $u'_0 = 0$, $P_{\mathrm{bot}} = (a_1, v'_0, w'_0)$, and $W_{\mathrm{DN}}(a_1 + 1, 0, 0) = h_0 - \delta = h_{-1} \in H$, so Proposition~\ref{prop:z3dual}(1) forces $\tilde{u} \le a_1$. Subtracting $Q \cdot \mathbf{g}_{\mathrm{dn}} = P_{\mathrm{bot}} \cdot \mathbf{g}_{\mathrm{dn}}$ gives
\[
(\tilde{v} - v'_0) g_2 = (a_1 - \tilde{u}) g_0 + (w'_0 - \tilde{w}) g_4.
\]
If $\tilde{w} \le w'_0$, then $(\tilde{v} - v'_0) g_2 \in \langle g_0, g_4 \rangle$, forcing $\tilde{v} - v'_0 \ge m'_2$ by definition of $m'_2$. If $\tilde{w} > w'_0$, then $a_1 - \tilde{u} \ge 1$ and $(a_1 - \tilde{u}) g_0 = (\tilde{v} - v'_0) g_2 + (\tilde{w} - w'_0) g_4$ substitutes directly into $h_1 = a_1 g_0 + g_1$, giving $h_1 - g_2 \in H$, contradiction.
\item \emph{Subcase $d_1 = 1$:} Then $h_0 = (a_1 + 1) g_0 = (c_1 + 1) g_4$. Repeatedly replacing $(a_1 + 1) g_0$ by $(c_1 + 1) g_4$ inside both $P_{\mathrm{bot}}$ and $Q$ produces corners $\widehat{P} = (\hat{u}, v'_0, \hat{w})$ and $\widetilde{Q} = (\tilde{u}_1, \tilde{v}, \tilde{w}_1)$ in $\ZDN(F + \delta)$ with $0 \le \hat{u}, \tilde{u}_1 \le a_1$.
  \begin{itemize}
  \item If $\tilde{u}_1 \le \hat{u}$ and $\tilde{w}_1 \le \hat{w}$: then $(\tilde{v} - v'_0) g_2 = (\hat{u} - \tilde{u}_1) g_0 + (\hat{w} - \tilde{w}_1) g_4 \in \langle g_0, g_4 \rangle$, so $\tilde{v} - v'_0 \ge m'_2$.
  \item If $\tilde{u}_1 < \hat{u}$ and $\tilde{w}_1 > \hat{w}$: then $(\hat{u} - \tilde{u}_1) g_0 = (\tilde{v} - v'_0) g_2 + (\tilde{w}_1 - \hat{w}) g_4$ with $1 \le \hat{u} - \tilde{u}_1 \le a_1$, substituting into $h_1 = a_1 g_0 + g_1$ to give $h_1 - g_2 \in H$, contradiction.
  \item If $\tilde{u}_1 \ge \hat{u}$ and $\tilde{w}_1 < \hat{w}$: then $(\hat{w} - \tilde{w}_1) g_4 = (\tilde{u}_1 - \hat{u}) g_0 + (\tilde{v} - v'_0) g_2$. Divide $\hat{w} - \tilde{w}_1$ by $c_1 + 1$: write $\hat{w} - \tilde{w}_1 = Q_w(c_1 + 1) + R_w$ with $Q_w \ge 0$ and $0 \le R_w \le c_1$. If $Q_w = 0$, then $1 \le \hat{w} - \tilde{w}_1 \le c_1$, so substituting into $h_1 = c_1 g_4 + g_5$ gives $h_1 - g_2 \in H$, contradiction. If $Q_w \ge 1$, replace $Q_w(c_1 + 1) g_4$ by $Q_w(a_1 + 1) g_0$ and cancel $(\tilde{u}_1 - \hat{u}) g_0$ (valid since $\tilde{u}_1 - \hat{u} \le a_1 < Q_w(a_1 + 1)$); this leaves $(\tilde{v} - v'_0) g_2 = \bigl(Q_w(a_1 + 1) - (\tilde{u}_1 - \hat{u})\bigr) g_0 + R_w g_4 \in \langle g_0, g_4 \rangle$, forcing $\tilde{v} - v'_0 \ge m'_2$.
  \end{itemize}
\end{itemize}
The upper Type-\textup{B} statement follows identically by parity and $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry.
\end{proof}

\begin{proposition}[Sharp Bound for Half-Stopped Walks]\label{prop:ba_sharp}
Every \textup{BA} or \textup{AB} two-pair walk $h_1, \dots, h_K$ in $\mathcal{B}_{01;45}$ satisfies $K \le 3$, and equality is attained.
\end{proposition}

\begin{proof}
We first outline the proof, in three short steps. Since neither Lemma~\ref{lem:bot_compare} nor the steps below rely on the sign of $\delta$, parity symmetry ($\delta \mapsto -\delta$, swapping even and odd generators) reduces \textup{AB} to \textup{BA}; we therefore treat \textup{BA} ($h_0$ Type-\textup{B}, $h_{K+1} - g_2 \in H$) with $K \ge 2$. First, Lemma~\ref{lem:bot_compare} gives a lower corner $P_{\mathrm{bot}} \in \ZDN(F + \delta)$ with $v'_0 \le \gamma_1$. Second, the upper Type-\textup{A} witness produces a corner $P'_{\mathrm{hi}} \in \ZDN(F + \delta)$ whose $g_2$-coordinate $q' < m'_2$ must satisfy $q' \le v'_0 \le \gamma_1$ by Lemma~\ref{lem:bot_compare}(2). Third, substituting $h_{K+1}$ into $F$ gives an explicit identity forcing $F \in H$ whenever $K \ge 4$.

\emph{Step 1 (Lower and upper corners).} Since $h_0$ is Type-\textup{B}, without loss of generality $b_1 = 1$, so Lemma~\ref{lem:bot_compare}(1) gives $P_{\mathrm{bot}} = (a_1 + u'_0, v'_0, w'_0) \in \ZDN(F + \delta)$ with $v'_0 \le \gamma_1$. At the upper Type-\textup{A} stop $h_{K+1} - g_2 \in H$, every factorization of $h_{K+1} - g_2$ lies in $\SDN$ (as $h_{K+1} - g_2 - g_{2j+1} = h_K - g_2 - g_{2j} \notin H$); choose $h_{K+1} - g_2 = p' g_0 + q' g_2 + s' g_4 \in \SDN$ minimizing $q' < m'_2$. As in Lemma~\ref{lem:gaplock}(2), $W_{K+1} := F - h_K + g_2 \in H$ excludes $g_1, g_2, g_3, g_5$, so $W_{K+1} = \alpha'_0 g_0 + \gamma'_4 g_4$. Adding $h_{K+1} - g_2$ to $W_{K+1}$ yields the corner $P'_{\mathrm{hi}} := (p' + \alpha'_0, q', s' + \gamma'_4) \in \ZDN(F + \delta)$.

\emph{Step 2 ($q' \le \gamma_1$).} If $q' > v'_0$, then Lemma~\ref{lem:bot_compare}(2) applied to $Q = P'_{\mathrm{hi}}$ yields $q' \ge m'_2$, contradicting $q' < m'_2$. Hence $q' \le v'_0 \le \gamma_1$.

\emph{Step 3 (Direct contradiction for $K \ge 4$).} By Lemma~\ref{lem:axis_uncond}(2), $A := a_K - p' \ge 0$ and $C := c_K - s' \ge 0$. Substituting $h_K = (a_K g_0 + b_K g_1) + (c_K g_4 + d_K g_5) - (h_{K+1} - \delta)$ directly into $F = h_K - (K - 1)\delta + \gamma_1 g_2 + \eta_1 g_3 - g_0 - g_5$ yields
\begin{equation}\label{eq:master_zc}
F = A g_0 + (b_K - 1) g_1 + (\gamma_1 - q') g_2 + (\eta_1 - 1) g_3 + C g_4 + (d_K - 1) g_5 - (K - 4)\delta.
\end{equation}
Since $K \ge 4$, Corollary~\ref{cor:nowrap_x}(1) gives $\eta_1 \ge K - 1 \ge 3$, so every coefficient in~\eqref{eq:master_zc} is nonnegative. Converting $K - 4$ copies of $g_1 \to g_0 + \delta$ (valid since $b_K - 1 \ge K - 1$) yields $F \in H$, contradiction. Thus $K \le 3$. Sharpness is attained for \textup{BA} by $\langle 112, 125, 132, 145, 64, 77 \rangle$ ($\delta = 13, F = 707$, walk $\{461, 474, 487\}$) and for \textup{AB} by $\langle 57, 64, 77, 84, 73, 80 \rangle$ ($\delta = 7, F = 407, \rho(H) = 20$, walk $\{299, 306, 313\}$ in $\{0, 1\} \mid \{4, 5\}$, with $299 = 3 g_0 + 2 g_1 = 3 g_4 + g_5$, lower Type-\textup{A} neighbor $292 = 2 g_1 + g_3 + g_5$, and upper Type-\textup{B} neighbor $320 = 5 g_1 = 4 g_5$).
\end{proof}

\subsection{Bound for all \textup{BB} walks ($K \le 2$)}

\begin{proposition}[Sharp Bound for Doubly Boundary-Stopped Walks]\label{prop:bb_sharp}
Every \textup{BB} two-pair walk $h_1, \dots, h_K$ in $\mathcal{B}_{01;45}$ satisfies $K \le 2$, and equality is attained.
\end{proposition}

\begin{proof}
Assume for contradiction $K \ge 3$. By Proposition~\ref{prop:c_kill}, neither $h_0$ nor $h_{K+1}$ has an inter-pair edge, so $b_1 = 1$ or $d_1 = 1$, and $a_K = 1$ or $c_K = 1$. We cannot have $b_1 = d_1 = a_K = c_K = 1$ (else $h_0 = (K + 1) g_0 = (K + 1) g_4 \implies g_0 = g_4$). By Corollary~\ref{cor:nowrap_x}(1), $X_1, \dots, X_K$ is jump-free with $\eta_1 = \eta_K + K - 1$ and $\gamma_K = \gamma_1 + K - 1$. Our plan is three steps: first, maximizing the $g_3$- and $g_2$-coordinates of the two Type-\textup{B} corners forces gaps $j_{\mathrm{hi}}, j_{\mathrm{lo}} \ge 3$; second, this constructs a dual element $Z_{\mathrm{hi}} \in S_{45}$ whose $g_5$-drop forces $s'_0 \ge b_K + 1$; third, comparing with the lower corner yields either $K \ge K + 1$ or $h_K - g_2 \in H$.

Since not all four of $b_1, d_1, a_K, c_K$ equal $1$, without loss of generality (by parity and $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry) $c_K = 1$ and $a_K \ge 2$. Then $h_{K+1} = (d_K + 1) g_5$ and $h_{K+2} = (a_K - 2) g_0 + (b_K + 2) g_1 \in H$, so $W_{\mathrm{UP}}(0, 0, d_K + 1) = h_{K+2} \in H$ forces $w' \le d_K$ for every \textup{UP} corner, and Lemma~\ref{lem:bot_compare}(1) gives $w_0 = 0$. Choose $P_{\mathrm{top}} = (u_0, v_0, d_K) \in \ZUP(F - \delta)$ maximizing $v_0 \le \eta_K$, and put $j_{\mathrm{hi}} := \eta_K - v_0 \ge 0$. At $h_0$ we have $b_1 = 1$ or $d_1 = 1$. We write Steps~1 and~2 for $b_1 = 1$ (choosing $P_{\mathrm{bot}} = (a_1 + u'_0, v'_0, w'_0) \in \ZDN(F + \delta)$ maximizing $v'_0 \le \gamma_1$, with $j_{\mathrm{lo}} := \gamma_1 - v'_0 \ge 0$); if instead $d_1 = 1 < b_1$, apply Lemma~\ref{lem:bot_compare} with $\{0, 1\}$ and $\{4, 5\}$ exchanged at the lower stop only, leaving $X_r$ and all upper data in Step~2 unchanged so $j_{\mathrm{lo}}, j_{\mathrm{hi}} \ge 3$ and $s'_0 \ge b_K + 1$ hold verbatim.
\begin{itemize}
\item \emph{Step 1 ($m_3 g_3 + \delta \notin H$, $m'_2 g_2 - \delta \notin H$, and $j_{\mathrm{lo}}, j_{\mathrm{hi}} \ge 3$).} Since $K \ge 3$, we have $\eta_1 - 1 = \eta_K + K - 2 \ge \eta_K + 1 > v_0$. By Lemma~\ref{lem:6axis}(3), $(0, \eta_1 - 1, 0) \in \DUP$, so some corner $P \in \ZUP(F - \delta)$ has $g_3$-coordinate $> v_0$; Lemma~\ref{lem:bot_compare}(2) therefore forces $m_3 g_3 + \delta \notin H$. Symmetrically, $m'_2 g_2 - \delta \notin H$.

Now cancel $v'_0 g_2$ from $Y_{\mathrm{bot}} + g_4 = X_1 + \delta$ to obtain
\[
u'_0 g_0 + (w'_0 + 1) g_4 = j_{\mathrm{lo}} g_2 + \eta_1 g_3 + \delta.
\]
If $j_{\mathrm{lo}} = 0$, this says $\eta_1 g_3 + \delta \in H$, which gives $m_3 g_3 + \delta \in H$ (as $m_3 \ge \eta_1 + 1$), contradiction. If $j_{\mathrm{lo}} \in \{1, 2\}$, note that $u'_0 + w'_0 + 1 \ge 2$ (otherwise $u'_0 = w'_0 = 0$ gives $g_4 = (j_{\mathrm{lo}} - 1) g_2 + (\eta_1 + 1) g_3$, contradicting minimal generation or distinctness of $g_4$). Adding $j_{\mathrm{lo}}\delta$ to both sides turns $j_{\mathrm{lo}}$ copies of $g_0, g_4$ into $g_1, g_5$ and turns $j_{\mathrm{lo}} g_2$ into $j_{\mathrm{lo}} g_3$, yielding $(\eta_1 + j_{\mathrm{lo}}) g_3 + \delta \in H$. Yet Lemma~\ref{lem:6axis}(2) gives $m_3 \ge \eta_1 + 2$ when $j_{\mathrm{lo}} = 1$ (since $\gamma_1 \ge 1$) and $m_3 \ge \eta_1 + 3$ when $j_{\mathrm{lo}} = 2$ (since $\gamma_1 \ge 2$), so $(\eta_1 + j_{\mathrm{lo}}) g_3 + \delta \in H$ implies $m_3 g_3 + \delta \in H$, contradiction. Thus $j_{\mathrm{lo}} \ge 3$, and symmetrically $j_{\mathrm{hi}} \ge 3$. Moreover, $u_0 \ge 1$: if $u_0 = 0$, then $Y_{\mathrm{top}} = v_0 g_3$ gives $g_1 = (X_K - \delta) - Y_{\mathrm{top}} = (\gamma_K + 1) g_2 + (j_{\mathrm{hi}} - 1) g_3$, contradicting minimal generation of $g_1$.

\item \emph{Step 2 (Dual element $Z_{\mathrm{hi}} \in S_{45}$ and $s'_0 \ge b_K + 1$).} Set $Z_{\mathrm{hi}} := h_{K+1} - g_4 + (v_0 + 1) g_3$, so $F - Z_{\mathrm{hi}} = Y_{\mathrm{top}} - (v_0 + 1) g_3$. Since every representation of $Y_{\mathrm{top}}$ lies in $\SUP$ and has $g_3$-coefficient at most $v_0$, we have $Y_{\mathrm{top}} - (v_0 + 1) g_3 \notin H$, so by symmetry $Z_{\mathrm{hi}} \in H$. Adding $\gamma_K g_2 + (j_{\mathrm{hi}} - 1) g_3$ to $Z_{\mathrm{hi}}$ and using $Y_{\mathrm{top}} + g_1 = X_K - \delta$ yields
\[
Z_{\mathrm{hi}} + \gamma_K g_2 + (j_{\mathrm{hi}} - 1) g_3 = F + g_1 + \delta.
\]
We exclude $g_0, g_1, g_2, g_3$ from $Z_{\mathrm{hi}}$:
$Z_{\mathrm{hi}} - g_3 = F - (Y_{\mathrm{top}} - v_0 g_3) = F - u_0 g_1 \notin H$ (since $u_0 \ge 1$);
$Z_{\mathrm{hi}} - g_2 = F - (Y_{\mathrm{top}} - v_0 g_3 - \delta) = F - ((u_0 - 1) g_1 + g_0) \notin H$ (since $u_0 \ge 1$);
$Z_{\mathrm{hi}} - g_1 \notin H$ (else $F = (Z_{\mathrm{hi}} - g_1) + (\gamma_K + 1) g_2 + (j_{\mathrm{hi}} - 2) g_3 \in H$, using $j_{\mathrm{hi}} \ge 3$);
and $Z_{\mathrm{hi}} - g_0 \notin H$ (else $F = (Z_{\mathrm{hi}} - g_0) + (\gamma_K + 2) g_2 + (j_{\mathrm{hi}} - 3) g_3 \in H$, using $j_{\mathrm{hi}} \ge 3$).
Hence $Z_{\mathrm{hi}} = y_4 g_4 + y_5 g_5 \in S_{45}$.

Set $s'_0 := d_K - y_5$. If $s'_0 < 0$ (i.e., $y_5 \ge d_K + 1$), then substituting $h_{K+1} = (d_K + 1) g_5$ into $Z_{\mathrm{hi}} = (d_K + 1) g_5 - g_4 + (v_0 + 1) g_3 = y_4 g_4 + y_5 g_5$ gives $(v_0 + 1) g_3 = (y_4 + 1) g_4 + (y_5 - d_K - 1) g_5$, which substitutes into $X_K = \gamma_K g_2 + \eta_K g_3$ (as $v_0 + 1 \le \eta_K$) to place $g_4$ in $X_K$, contradiction. Thus $s'_0 \ge 0$, and the same equation rearranges to
\[
(y_4 + 1) g_4 = (s'_0 + 1) g_5 + (v_0 + 1) g_3.
\]
Subtracting $g_5 = g_4 + \delta$ gives $y_4 g_4 - \delta = s'_0 g_5 + (v_0 + 1) g_3 \in H$, so $(0, 0, y_4) \in \IDN$ and every corner of $\ZDN(F + \delta)$ satisfies $w' \le y_4 - 1$. Moreover, $y_4 \ge s'_0 + 1$: when $\delta > 0$ ($g_5 > g_4$), this follows directly from $(y_4 + 1) g_4 = (s'_0 + 1) g_5 + (v_0 + 1) g_3$; when $\delta < 0$ (this happens only if the parity exchange was used, that is, for data with $a_K = c_K = 1$; so now $b_1 = d_1 = 1$), Lemma~\ref{lem:6axis}(3) and $(0, 0, y_4) \in \IDN$ give $y_4 \ge c_1 = K = d_K \ge s'_0$, and equality $y_4 = s'_0$ would give $h_0 = (c_1 + 1) g_4 = (s'_0 + 1) g_5 + (v_0 + 1) g_3$, contradicting Type-\textup{B} at $h_0$. Writing $Z_{\mathrm{hi}} = y_4 g_4 + (d_K - s'_0) g_5 = (y_4 - s'_0 - 1) g_4 + (g_4 + d_K g_5) - s'_0\delta = (y_4 - s'_0 - 1) g_4 + h_K - s'_0\delta$, substituting $h_K = a_K g_0 + b_K g_1$ into $Z_{\mathrm{hi}} + \gamma_K g_2 + (j_{\mathrm{hi}} - 1) g_3 = F + g_1 + \delta$, and subtracting $g_1 + \delta$ yields
\[
F = a_K g_0 + (b_K - 1) g_1 + \gamma_K g_2 + (j_{\mathrm{hi}} - 1) g_3 + (y_4 - s'_0 - 1) g_4 - (s'_0 + 1)\delta.
\]
If $s'_0 + 1 \le (b_K - 1) + (j_{\mathrm{hi}} - 1)$, converting $s'_0 + 1$ copies of $g_1 \to g_0 + \delta$ and $g_3 \to g_2 + \delta$ yields $F \in H$, contradiction. Hence $s'_0 \ge b_K + j_{\mathrm{hi}} - 2 \ge b_K + 1$.

\item \emph{Step 3 (Closing both $d_1 = 1$ and $d_1 \ge 2$).}
If $d_1 = 1$ (valid for every $b_1 \ge 1$), then $K = d_K \ge s'_0 \ge b_K + 1 \ge K + 1$, contradiction.
Otherwise $d_1 \ge 2$, which forces $b_1 = 1$ and $u'_0 = 0$, so $P_{\mathrm{bot}} = (a_1, v'_0, w'_0) \in \ZDN(F + \delta)$ satisfies $w'_0 \le y_4 - 1$ (hence $y_4 - w'_0 \ge 1$) and $(w'_0 + 1) g_4 = j_{\mathrm{lo}} g_2 + \eta_1 g_3 + \delta = (j_{\mathrm{lo}} - 1) g_2 + (\eta_1 + 1) g_3$. Subtracting this from $(y_4 + 1) g_4 = (s'_0 + 1) g_5 + (v_0 + 1) g_3$ yields
\[
(s'_0 + 1) g_5 = (y_4 - w'_0) g_4 + (j_{\mathrm{lo}} - 1) g_2 + (\eta_1 - v_0) g_3,
\]
where $y_4 - w'_0 \ge 1$, $j_{\mathrm{lo}} - 1 \ge 2$, and $\eta_1 - v_0 = j_{\mathrm{hi}} + K - 1 \ge 5$. If $y_5 \ge 1$ (so $s'_0 + 1 \le d_K$), substituting into $h_K = g_4 + d_K g_5$ gives $h_K - g_2 \in H$, contradiction; if $y_5 = 0$ (so $s'_0 + 1 = d_K + 1$), substituting into $h_{K+1} = (d_K + 1) g_5$ gives $h_{K+1} - g_2 \in H$, contradicting Type-\textup{B}.
\end{itemize}
Hence $K \le 2$. Sharpness is attained by $\langle 40, 79, 114, 153, 24, 63 \rangle$ ($\delta = 39, F = 323$, walk $\{159, 198\}$).
\end{proof}

\section{The Last Type (\textup{AA} Walks, $K \le 3$) and Proof of Theorem~\ref{thm:main}}\label{sec:AA}

Let $h_1, \dots, h_K$ ($K \ge 2$) be any double-stopped (\textup{AA}) two-pair walk in $\mathcal{B}_{01;45}$, so $h_0 - g_3 \in H$ and $h_{K+1} - g_2 \in H$. Since $(h_0 - g_3) - g_{2j} = h_1 - g_3 - g_{2j+1} \notin H$, every factorization of $h_0 - g_3$ lies in $\SUP = \langle g_1, g_3, g_5 \rangle$; symmetrically, every factorization of $h_{K+1} - g_2$ lies in $\SDN = \langle g_0, g_2, g_4 \rangle$.

\subsection*{Notation and roadmap for Section~\ref{sec:AA}}
Throughout this section we fix the following notation:
\begin{itemize}
\item $(p, q, s) \in \ZUP(h_0 - g_3)$ minimizes $q < m_3$, and $(p', q', s') \in \ZDN(h_{K+1} - g_2)$ minimizes $q' < m'_2$. By Lemma~\ref{lem:axis_uncond},
\begin{equation}\label{eq:axis_aa}
0 \le p \le b_1, \qquad 0 \le s \le d_1, \qquad 0 \le p' \le a_K, \qquad 0 \le s' \le c_K.
\end{equation}
\item $W_1 := F - h_1 + g_3$ and $W_{K+1} := F - h_K + g_2$ are the dual witnesses of the two stops; Lemma~\ref{lem:aa_setup}(1) proves that they share the same coefficients $\beta_1, \varepsilon_1 \ge 0$ with $\beta_1 + \varepsilon_1 = K$, namely $W_1 = \beta_1 g_1 + \varepsilon_1 g_5$ and $W_{K+1} = \beta_1 g_0 + \varepsilon_1 g_4$.
\item Adding $h_0 - g_3$ to $W_1$ (resp.\ $h_{K+1} - g_2$ to $W_{K+1}$) yields the reference corners
\[
P_2 := (u_2, q, w_2) \in \ZUP(F - \delta), \qquad P'_2 := (u'_2, q', w'_2) \in \ZDN(F + \delta),
\]
where $u_2 := \beta_1 + p$, $w_2 := \varepsilon_1 + s$, $u'_2 := \beta_1 + p'$, and $w'_2 := \varepsilon_1 + s'$.
\item A corner $P^* = (u^*, v^*, w^*) \in \ZUP(F - \delta)$ is called \emph{$u$-exceeding} if $u^* > u_2$ and \emph{$w$-exceeding} if $w^* > w_2$ (and analogously for $P'^* \in \ZDN(F + \delta)$).
\end{itemize}
The proof of $K \le 3$ proceeds in four stages: (i)~Lemma~\ref{lem:aa_setup} proves the weight identity $\beta_1 + \varepsilon_1 = K$, determines the Herzog vector $\mathbf{v}_3$ when $p, s, p', s' \ge 1$, and forces every $u$-exceeding corner into the form $P^* = P_2 - x \mathbf{v}_1$; (ii)~Proposition~\ref{prop:aa_interior} closes the interior case $p, s, p', s' \ge 1$; (iii)~Lemmas~\ref{lem:aa_uxkill_eta0}--\ref{lem:aa_g0_g4} rule out simultaneous same-axis exceeding corners on both $\ZUP$ and $\ZDN$ when $\min(p, s, p', s') = 0$ across all six orderings of $\{g_0, g_2, g_4\}$; and (iv)~Lemma~\ref{lem:boundary_sat} and Theorem~\ref{thm:aa_sharp} combine the resulting non-exceeding axis bounds to force $\beta_1 \le 2$ and $\varepsilon_1 \le 1$, hence $K = \beta_1 + \varepsilon_1 \le 3$.

\needspace{5\baselineskip}
\begin{lemma}[Weight Rigidity, Herzog Identification, and Exceeding Corners]\label{lem:aa_setup}
\leavevmode
\begin{enumerate}
\item \textup{(Weight rigidity and boundary exclusion)} $W_1 = \beta_1 g_1 + \varepsilon_1 g_5$ and $W_{K+1} = \beta_1 g_0 + \varepsilon_1 g_4$ are unique representations in $H$, with $\beta_1 + \varepsilon_1 = K$; hence $P_2 \in \ZUP(F - \delta)$ and $P'_2 \in \ZDN(F + \delta)$. Moreover:
\begin{itemize}
\item $V_A := (p, q + 1, 0)$ and $V_B := (0, q + 1, s)$ lie in $\IUP$;
\item $q g_3 - g_1, q g_3 - g_5 \notin H$ and $q' g_2 - g_0, q' g_2 - g_4 \notin H$;
\item if $\min(p, s) = 0$ (resp.\ $\min(p', s') = 0$), then $v \le q$ on all of $\ZUP(F - \delta)$ (resp.\ $v' \le q'$ on all of $\ZDN(F + \delta)$);
\item the boundary configuration $(c_K = 1, \beta_1 = 0, s = d_1)$ is impossible, and no relation $A g_1 = (d_K + 1) g_5$ with $A \ge b_K + 1$ holds when $\beta_1 = 0$ and $s = d_1$.
\end{itemize}
\item \textup{(Herzog relation when $p, s, p', s' \ge 1$)} Whenever $p, s \ge 1$, there is a corner $P_1 := (p - 1, q + \kappa, s - 1) \in \ZUP(F - \delta)$ with $(\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 = \kappa g_3$. Whenever $p, s, p', s' \ge 1$, we have $\kappa = \kappa' = K + 2$, $\gcd(\beta_1 + 1, \varepsilon_1 + 1) = 1$, and $\mathbf{v}_3 = (\beta_1 + 1, -(K + 2), \varepsilon_1 + 1)$ is the minimal Herzog vector of $g_3$ in $\SUP$ (and likewise $\mathbf{v}'_2 = \mathbf{v}_3$ in $\SDN$).
\item \textup{(Form of exceeding corners)} Any corner $P^* = (u^*, v^*, w^*) \in \ZUP(F - \delta)$ with $u^* > u_2$ satisfies $v^* < q$ and $w^* < w_2$, and has the exact form $P^* = P_2 - x \mathbf{v}_1$ with $x \ge 1$ and $r_{13}, r_{15} \ge 1$ (ruling out \textup{CI} relations $m_1 g_1 = m_5 g_5$ and $m_1 g_1 = m_3 g_3$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~We first establish $W_1 = \beta_1 g_1 + \varepsilon_1 g_5$ and $W_{K+1} = \beta_1 g_0 + \varepsilon_1 g_4$ with $\beta_1 + \varepsilon_1 = K$. Since $h_1 \in \mathcal{B}_{01;45}$ and $h_0 - g_3 \in H$, $W_1 = F - h_1 + g_3 \in H$ excludes $g_0, g_2, g_3, g_4$, so $W_1 = \beta_1 g_1 + \varepsilon_1 g_5$; symmetrically, $W_{K+1} = \alpha'_0 g_0 + \gamma'_4 g_4$. If $\beta_1 + \varepsilon_1 \ge K + 1$, lowering $K + 1$ summands by $\delta$ gives $W_{K+1} - \delta = W_1 - (K + 1)\delta \in H$, contradicting $h_{K+1} - g_2 \in H$. Thus $\Delta_1 := K - \beta_1 - \varepsilon_1 \ge 0$ and $\Delta_2 := K - \alpha'_0 - \gamma'_4 \ge 0$. Rewriting $W_1 - W_{K+1} = K\delta$ gives $u g_0 + v g_4 = \Delta_1 \delta$ with $u := \beta_1 - \alpha'_0$ and $v := \varepsilon_1 - \gamma'_4$:
\begin{itemize}
\item $u, v \le 0$ forces $u = v = \Delta_1 = 0$;
\item $u, v \ge 0$ with $u + v \ge 1$ has $1 \le \Delta_1 \le K \le \min(b_K, d_K)$, so substituting $u g_0 + v g_4 = \Delta_1 \delta$ into $h_K$ either mixes $\{0, 1\}$ and $\{4, 5\}$ (if $u, v \ge 1$) or violates $b_K < c_{10}$ or $d_K < c_{54}$ (if $v = 0$ or $u = 0$);
\item $u > 0, v < 0$ (put $p_0 := u$, $q_4 := -v$) gives either $p_0 g_0 = (q_4 - \Delta_1) g_4 + \Delta_1 g_5$ (if $\Delta_1 \le q_4$, with $p_0 \le \beta_1 \le K \le a_1$) or $(p_0 + \Delta_1 - q_4) g_0 = (\Delta_1 - q_4) g_1 + q_4 g_5$ (if $\Delta_1 > q_4$, with $p_0 + \Delta_1 - q_4 = \Delta_2 \le K \le a_1$), substituting into $h_1 = a_1 g_0 + b_1 g_1$ to mix $\{0, 1\}$ with $\{4, 5\}$; the case $u < 0, v > 0$ is symmetric.
\end{itemize}
Thus $u = v = \Delta_1 = 0$, proving uniqueness and $\beta_1 + \varepsilon_1 = K$. Adding $h_0 - g_3$ to $W_1$ gives $P_2 \in \ZUP(F - \delta)$.

Next, $W_{\mathrm{UP}}(V_A) = h_1 - s g_5 \in H$ and $W_{\mathrm{UP}}(V_B) = h_1 - p g_1 \in H$ by~\eqref{eq:axis_aa}, giving $V_A, V_B \in \IUP$. Because every factorization of $h_0 - g_3$ lies in $\SUP$, if $q g_3 - g_1 \in H$ then writing $h_0 - g_3 = (p + 1) g_1 + (q g_3 - g_1) + s g_5$ forces every factorization of $q g_3 - g_1$ to lie in $\SUP$ with $g_3$-coefficient $< q$, contradicting minimality of $q$; thus $q g_3 - g_1, q g_3 - g_5 \notin H$, and symmetrically $q' g_2 - g_0, q' g_2 - g_4 \notin H$. If $p = 0$ or $s = 0$, then $(0, q + 1, 0) \in \{V_A, V_B\} \subseteq \IUP$, forcing $v \le q$ on $\ZUP(F - \delta)$ by Proposition~\ref{prop:z3dual}(1).

Finally, suppose $\beta_1 = 0$ and $s = d_1$ (so $\varepsilon_1 = K$). If $c_K = 1$, then $c_1 = K = \varepsilon_1$, so $W_{K+1} = c_1 g_4 = h_1 - d_1 g_5 = (h_0 + \delta) - s g_5 = p g_1 + (q + 1) g_3 + \delta$; subtracting $\delta$ gives $W_{K+1} - \delta = p g_1 + (q + 1) g_3 \in H$, contradicting $h_{K+1} - g_2 \in H$. And if $A g_1 = (d_K + 1) g_5$ ($A \ge b_K + 1$), substituting into $h_{K+1} = (a_K - 1) g_0 + (b_K + 1) g_1 = (c_K - 1) g_4 + (d_K + 1) g_5$ yields $(a_K - 1) g_0 = (c_K - 1) g_4 + (A - b_K - 1) g_1$; this mixes $g_0, g_4$ in $h_K$ if $c_K \ge 2$, violates $a_K - 1 < c_{01}$ if $c_K = 1$ and $A > b_K + 1$, and triggers the forbidden $(c_K = 1, \beta_1 = 0, s = d_1)$ case if $c_K = 1$ and $A = b_K + 1$.

(2)~When $p, s \ge 1$, we have $W_{\mathrm{UP}}(p - 1, q + 1, s - 1) = h_1 - g_1 - g_5 \notin H$, whereas $W_{\mathrm{UP}}(p - 1, q + 1, s) = h_1 - g_1 \in H$ and $W_{\mathrm{UP}}(p, q + 1, s - 1) = h_1 - g_5 \in H$. By Proposition~\ref{prop:z3dual}(1), some corner $P_1 \in \ZUP(F - \delta)$ covers $(p - 1, q + 1, s - 1)$ with $u_1 = p - 1$ and $w_1 = s - 1$. Putting $\kappa := v_1 - q \ge 1$, comparing $P_1$ and $P_2$ gives $(\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 = \kappa g_3$ with $q + \kappa < c_{32}$ (Proposition~\ref{prop:z3dual}(2)).

When $p, s, p', s' \ge 1$, subtracting the \textup{DN} mirror $(\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 = \kappa' g_2$ gives $(\kappa - \kappa') g_2 = (K + 2 - \kappa)\delta$:
if $\kappa > \kappa'$, then $j := K + 2 - \kappa \in [1, K]$ and $h_K = h_{K-j} + (\kappa - \kappa') g_2 \in H + g_2$, contradiction;
if $\kappa < \kappa'$, then $c_{32} \mid (\kappa - K - 2)$ forces $c_{32} < \kappa$, contradicting $\kappa < c_{32}$.
Hence $\kappa = \kappa' = K + 2$. If $D := \gcd(\beta_1 + 1, \varepsilon_1 + 1) \ge 2$, then $D \mid (K + 2)$ and substituting $\frac{\beta_1+1}{D} g_1 + \frac{\varepsilon_1+1}{D} g_5 = \frac{K+2}{D} g_3$ into $W_1$ gives $W_1 - g_3 = F - h_1 \in H$, contradiction.

To verify minimality of $\mathbf{v}_3 = (\beta_1 + 1, -(K+2), \varepsilon_1 + 1)$, compare with $m_3 g_3 = r_{31} g_1 + r_{35} g_5$ ($m_3 \le K + 2$):
\begin{itemize}
\item If $r_{31} \le \beta_1 + p$ and $r_{35} \le \varepsilon_1 + s$, then $P_2 - (r_{31}, -m_3, r_{35}) \in \ZUP(F - \delta)$ must avoid dominating $V_A = (p, q+1, 0)$ and $V_B = (0, q+1, s) \in \IUP$, forcing $r_{31} \ge \beta_1 + 1$ and $r_{35} \ge \varepsilon_1 + 1$, hence $m_3 = K + 2$ and $\mathbf{v}_3 = (\beta_1 + 1, -(K+2), \varepsilon_1 + 1)$.
\item Otherwise, by symmetry assume $r_{31} > \beta_1 + p$ and $r_{35} \le \varepsilon_1$. Subtracting $m_3 g_3 = r_{31} g_1 + r_{35} g_5$ from $(K+2) g_3 = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5$ gives $(\varepsilon_1 + 1 - r_{35}) g_5 = (r_{31} - \beta_1 - 1) g_1 + (K + 2 - m_3) g_3$. By Lemma~\ref{lem:6axis}(2), $d_1 + K \le m_5 \le \varepsilon_1 + 1 - r_{35} \le K + 1$, forcing $d_1 = 1$, $\beta_1 = 0$, $r_{35} = 0$, $m_5 = d_K + 1$, and $s = 1$. Substituting $(d_K + 1) g_5 = (r_{31} - 1) g_1 + (K + 2 - m_3) g_3$ into $h_K = h_{K+1} - \delta = (c_K - 1) g_4 + (d_K + 1) g_5 - \delta$ yields $h_K - g_2 \in H$ (if $m_3 < K + 2$, converting one $g_3 - \delta = g_2$) or $(r_{31} - 1) g_1 = (d_K + 1) g_5$ (if $m_3 = K + 2$, ruled out by Part~(1)).
\end{itemize}

(3)~Let $P^* = (u^*, v^*, w^*) \in \ZUP(F - \delta)$ satisfy $u^* > u_2$. We first show $v^* < q$ and $w^* < w_2$:
\begin{itemize}
\item If $v^* < q$ and $w^* \ge w_2$: then $P^* - (\beta_1, 0, \varepsilon_1)$ lies in $\N^3$ and represents $h_0 - g_3$ with $g_3$-coefficient $v^* < q$, contradicting minimality of $q$.
\item If $v^* \ge q$ and $w^* < w_2$: then $(u^* - u_2) g_1 + (v^* - q) g_3 = (w_2 - w^*) g_5$, so $d_1 + K \le m_5 \le w_2 - w^* \le \varepsilon_1 + d_1 - w^*$ forces $\beta_1 = 0$, $\varepsilon_1 = K$, $w^* = 0$, and $s = d_1$. Since $u^* > u_2 \ge p$, avoiding $V_A = (p, q + 1, 0) \in \IUP$ forces $v^* = q$, giving $(u^* - p) g_1 = (d_K + 1) g_5$ with $u^* - p \ge m_1 \ge b_K + 1$, ruled out by Part~(1).
\end{itemize}
Thus $v^* < q$ and $w^* < w_2$. We now express $P^* - P_2$ in the Herzog lattice of $\SUP$:
\begin{itemize}
\item \emph{Non-\textup{CI} $\SUP$:} Write $P^* - P_2 = x(-\mathbf{v}_1) + y \mathbf{v}_3$, where $x \ge 1$ (since $u^* > u_2, w^* < w_2$) and $y \le 0$ (since $y \ge 1$ would give $v^* \le q - m_3 < 0$). If $-y \ge 1$, then $q - v^* = x r_{13} - (-y) m_3 \ge 1$ with $r_{13} < m_3$ forces $-y \le x - 1$ ($x \ge 2$), whence $w_2 - w^* = (x - 1) r_{15} + (-y - 1) r_{35} + m_5 \ge 1 + (d_K + 1) > \varepsilon_1 + d_1 \ge w_2$, contradiction. Hence $y = 0$ and $P^* = P_2 - x \mathbf{v}_1$ with $r_{13}, r_{15} \ge 1$.
\item \emph{\textup{CI} $\SUP$ with $m_1 g_1 = m_5 g_5$:} Then $q - v^* = y m_3 \ge m_3$ ($y \ge 1$), impossible since $q < m_3$.
\item \emph{\textup{CI} $\SUP$ with $m_1 g_1 = m_3 g_3$:} Writing $P^* - P_2 = x(-\mathbf{v}_1) + z \mathbf{v}_5$ ($z \ge 1$) gives $w_2 - w^* = z m_5 \ge d_1 + K$, forcing $\beta_1 = 0$, $s = d_1$, $w^* = 0$, and $m_5 = d_K + 1$. Substituting $(d_K + 1) g_5 = r_{51} g_1 + r_{53} g_3$ into $h_K = h_{K+1} - \delta$ yields $h_K - g_2 \in H$ if $r_{53} \ge 1$, or triggers Part~(1) if $r_{53} = 0$.
\item \emph{\textup{CI} $\SUP$ with $m_3 g_3 = m_5 g_5$:} Then $q - v^* = x r_{13} + y m_3$ and $w_2 - w^* = x r_{15} - y m_5$. Here $y \ge 1$ contradicts $q < m_3$, while $y \le -1$ forces $w_2 \ge m_5 \ge d_1 + K$, giving $\beta_1 = 0$, $s = d_1$, $m_5 = d_K + 1$, and $h_K - g_2 \in H$ via $(d_K + 1) g_5 = m_3 g_3$. Hence $y = 0$, $P^* = P_2 - x \mathbf{v}_1$, and $r_{13}, r_{15} \ge 1$. \qedhere
\end{itemize}
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize, scale=0.95, transform shape]
\definecolor{dBlue}{RGB}{44,98,162}
\definecolor{iGreen}{RGB}{34,122,68}
\definecolor{excRed}{RGB}{192,52,46}

\begin{scope}[shift={(0.0, 0.20)}]
  \node[font=\footnotesize\bfseries] at (2.85, 4.78) {(a) Box duality $\N^3 = \mathcal{I}_{\mathrm{UP}} \sqcup \mathcal{D}_{\mathrm{UP}}$ ($v = 0$ slice)};

  \fill[dBlue!18] (0, 0) rectangle (2.9, 2.75);
  \fill[excRed!14] (2.9, 0) rectangle (4.55, 1.15);
  \fill[iGreen!10] (0, 2.75) rectangle (5.45, 3.85);
  \fill[iGreen!10] (2.9, 1.15) rectangle (5.45, 2.75);
  \fill[iGreen!10] (4.55, 0) rectangle (5.45, 1.15);

  \draw[->, >=stealth, thick] (0, 0) -- (5.70, 0) node[right] {$u$ ($g_1$)};
  \draw[->, >=stealth, thick] (0, 0) -- (0, 4.05) node[above] {$w$ ($g_5$)};

  \draw[thick, dBlue] (0, 2.75) -- (2.9, 2.75) -- (2.9, 0);
  \draw[thick, excRed, dashed] (2.9, 1.15) -- (4.55, 1.15) -- (4.55, 0);

  \fill[dBlue] (2.9, 2.75) circle (2.5pt) node[above right, font=\scriptsize\bfseries, text=dBlue] {$P_2 = (\beta_1{+}p, q, \varepsilon_1{+}s)$};
  \fill[dBlue!70!black] (1.05, 1.20) circle (2.2pt) node[below right, font=\scriptsize, text=dBlue!85!black] {$P_1$};
  \fill[excRed] (4.55, 1.15) circle (2.5pt) node[above right, font=\scriptsize\bfseries, text=excRed] {$P^*$};
  \fill[dBlue] (2.25, 0) circle (2.3pt) node[below, font=\scriptsize, text=dBlue!90!black] {$b_K{-}1$};
  \fill[dBlue] (0, 2.15) circle (2.3pt) node[left, font=\scriptsize, text=dBlue!90!black] {$d_K{-}1$};

  \draw[->, >=stealth, thick, excRed] (2.9, 2.75) -- (4.49, 1.21) node[midway, above right, font=\scriptsize, text=excRed] {$-x\mathbf{v}_1$};
  \draw[->, >=stealth, thick, dBlue!80!black] (2.84, 2.70) -- (1.10, 1.25) node[midway, above left, font=\scriptsize, text=dBlue!80!black] {$-\mathbf{v}_3$};

  \node[font=\footnotesize\bfseries, text=dBlue] at (0.85, 2.30) {$\mathcal{D}_{\mathrm{UP}}$};
  \node[font=\scriptsize\bfseries, text=iGreen] at (3.95, 3.52) {$\mathcal{I}_{\mathrm{UP}}$ ($x\cdot\mathbf{g}_{\mathrm{up}}+\delta \in H$)};
  \node[font=\scriptsize, align=left, anchor=north west, text=black!85] at (-0.10, -0.52) {Blue: covered by $\mathcal{D}_{\mathrm{UP}}$;\; green: $\mathcal{I}_{\mathrm{UP}}$;\\red: box of a putative exceeding corner $P^*$ (ruled out).};
\end{scope}

\begin{scope}[shift={(7.05, 0.0)}]
  \node[font=\footnotesize\bfseries] at (3.20, 4.98) {(b) Eliminating simultaneous corners $\implies K \le 3$};

  \node[draw=dBlue!80, fill=dBlue!10, rounded corners=2.5pt, text width=6.15cm, align=flush left, inner sep=4.5pt, font=\scriptsize] at (3.20, 3.85) {
    \textbf{1.\ Interior ($p, s, p', s' \ge 1$):} $\mathbf{v}_3 = (\beta_1{+}1, -(K{+}2), \varepsilon_1{+}1)$ is primitive (Lemma~\ref*{lem:aa_setup}(2)); the Herzog lattice rules out simultaneous exceeding corners $\implies \beta_1, \varepsilon_1 \le 2$ and $\gcd(\beta_1{+}1, \varepsilon_1{+}1) = 1 \implies K \le 3$.
  };
  \node[draw=excRed!80, fill=excRed!8, rounded corners=2.5pt, text width=6.15cm, align=flush left, inner sep=4.5pt, font=\scriptsize] at (3.20, 1.98) {
    \textbf{2.\ Zero-side ($\min(p,s,p',s') = 0$):} Exhausting all $6$ orderings of $\{g_0, g_2, g_4\}$ (via the $g_2$-maximum case and direct $F \in H$ contradictions) rules out simultaneous exceeding corners on both axes.
  };
  \node[draw=iGreen!85, fill=iGreen!12, rounded corners=2.5pt, text width=6.15cm, align=flush left, inner sep=4.5pt, font=\scriptsize] at (3.20, 0.15) {
    \textbf{3.\ Boundary saturation:} Assuming $p = 0$, if UP has an exceeding corner $u^* > u_2$, then $p' \le a_K - 1$ and DN has no $u'$-exceeding corner $\implies \varepsilon_1 \le 1$; combined with $\beta_1 \le 2$, $K = \beta_1 + \varepsilon_1 \le 3$.
  };
\end{scope}
\end{tikzpicture}
\caption{(a)~Schematic $v = 0$ slice (with corners projected onto $(u, w)$) of the exact three-dimensional box partition $\N^3 = \mathcal{I}_{\mathrm{UP}} \sqcup \mathcal{D}_{\mathrm{UP}}$ (Proposition~\ref{prop:z3dual}) for a double-stopped (\textup{AA}) two-pair walk in the interior case ($p, s, p', s' \ge 1$), showing the reference corner $P_2$, the pinned corner $P_1 = (p - 1, q + \kappa, s - 1)$ (where $\kappa \ge 1$ satisfies $(\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 = \kappa g_3$, with $\kappa = K + 2$ and $P_2 - P_1 = \mathbf{v}_3$ when $p, s, p', s' \ge 1$; in this flat $(u, w)$-projection $P_1$ appears inside $[0, P_2]$, while $q + \kappa > q$ keeps it outside $[0, P_2]$ in the third coordinate $v$), the axis points $(b_K - 1, 0, 0), (0, 0, d_K - 1) \in \mathcal{D}_{\mathrm{UP}}$, and a putative $u$-exceeding corner $P^* = P_2 - x\mathbf{v}_1$. (b)~Summary of the proof of $K \le 3$ for \textup{AA} walks (Section~\ref{sec:AA}).}
\label{fig:b_box_duality}
\end{figure}

\begin{proposition}[Interior Case $p, s, p', s' \ge 1 \implies K \le 3$]\label{prop:aa_interior}
Every \textup{AA} two-pair walk $h_1, \dots, h_K$ with $p, s, p', s' \ge 1$ satisfies $K \le 3$.
\end{proposition}

\begin{proof}
Assume for contradiction $K \ge 4$. By Lemma~\ref{lem:6axis}(3), $(b_K - 1, 0, 0) \in \DUP$: if $\ZUP(F - \delta)$ has no $u$-exceeding corner, then $b_1 + \beta_1 + \varepsilon_1 - 2 = b_K - 1 \le \beta_1 + p$ forces $\varepsilon_1 \le 2 + (p - b_1) \le 2$ (and symmetrically if $\ZDN(F + \delta)$ has no $u'$-exceeding corner). Similarly, if either side lacks a $w$-exceeding corner, then $\beta_1 \le 2$. Since $K = \beta_1 + \varepsilon_1 \ge 4$ and $\gcd(\beta_1 + 1, \varepsilon_1 + 1) = 1$ (Lemma~\ref{lem:aa_setup}(2)) forbids $\beta_1 = \varepsilon_1 = 2$, either one side has both a $u$- and a $w$-exceeding corner (Case~1), or both sides have exceeding corners along the same axis (Case~2).

\emph{Case 1 (One side has both $u^* > u_2$ and $w^{**} > w_2$, say in $\ZUP(F - \delta)$).} By Lemma~\ref{lem:aa_setup}(2)--(3), $\SUP$ is non-\textup{CI} with $\mathbf{v}_3 = (\beta_1 + 1, -(K+2), \varepsilon_1 + 1)$ and $P^* = P_2 - x \mathbf{v}_1$ ($x \ge 1$). From $w^* = \varepsilon_1 + s - x r_{15} \ge 0$, we obtain $r_{15} \le (\varepsilon_1 + d_1 - w^*)/x$. Using $m_5 = r_{15} + \varepsilon_1 + 1 \ge d_1 + K$ yields $\beta_1 \le \varepsilon_1 + 1$, and symmetrically (from $w^{**} > w_2$) $\varepsilon_1 \le \beta_1 + 1$.
\begin{itemize}
\item If $K$ is even, $|\beta_1 - \varepsilon_1| \le 1$ forces $\beta_1 = \varepsilon_1 = K/2$, contradicting $\gcd(\beta_1 + 1, \varepsilon_1 + 1) = 1$.
\item If $K \ge 5$ is odd, without loss of generality $\beta_1 = \varepsilon_1 + 1$. Then equality holds throughout above, forcing $x = 1$, $s = d_1$, $w^* = 0$, and $m_5 = d_K + 1$. Substituting $(d_K + 1) g_5 = r_{51} g_1 + r_{53} g_3$ (with $r_{53} = m_3 - r_{13} \ge 1$) into $h_K = h_{K+1} - \delta$ yields $h_K - g_2 \in H$, contradiction.
\end{itemize}

\emph{Case 2 (Simultaneous same-axis exceeding corners $u^* > u_2$ and $u'^* > u'_2$, with no $w$-exceeding corner on either side).} Then $\beta_1 \le 2$ and $\varepsilon_1 \ge 3$ (by $K \ge 4$ and $\gcd(\beta_1 + 1, \varepsilon_1 + 1) = 1$). Both $\SUP$ and $\SDN$ are non-\textup{CI} (by Lemma~\ref{lem:aa_setup}(2), since $\mathbf{v}_3$ has all entries nonzero, a \textup{CI} $\SUP$ would require $m_1 g_1 = m_5 g_5$, ruled out by Lemma~\ref{lem:aa_setup}(3)), with $P^* = P_2 - x\mathbf{v}_1$ and $P'^* = P'_2 - x'\mathbf{v}'_0$; hence $u^* > m_1$, $q \ge r_{13}$, $\varepsilon_1 + s \ge r_{15}$ and $u'^* > m'_0$, $q' \ge r'_{02}$, $\varepsilon_1 + s' \ge r'_{04}$.

By Lemma~\ref{lem:aa_setup}(2), $(\beta_1 + 1)(g_2 - g_0) = (\varepsilon_1 + 1)(g_4 - g_2)$ with $\gcd(\beta_1 + 1, \varepsilon_1 + 1) = 1$, so there is a unique nonzero integer $D_g \in \Z \setminus \{0\}$ such that
\[
g_2 = g_0 + (\varepsilon_1 + 1) D_g, \qquad g_4 = g_0 + (K + 2) D_g.
\]
Set $\Delta_1 := r_{13} + r_{15} - m_1$ and $\Delta'_0 := r'_{02} + r'_{04} - m'_0$. Dotting $\mathbf{v}_1 \cdot \mathbf{g}_{\mathrm{up}} = 0$ and $\mathbf{v}'_0 \cdot \mathbf{g}_{\mathrm{dn}} = 0$ yields $\operatorname{sgn}(\Delta_1) = \operatorname{sgn}(\Delta'_0) = -\operatorname{sgn}(D_g)$, and $\mathbf{1} \cdot \mathbf{v}_3 = 0$ gives $r_{51} + r_{53} = m_5 - \Delta_1$ and $r'_{40} + r'_{42} = m'_4 - \Delta'_0$.
\begin{itemize}
\item \emph{Subcase $D_g < 0$ ($\Delta_1, \Delta'_0 \ge 1$):} Subtracting $(m_1 + 1)\delta$ from $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ (valid since $r_{13} + r_{15} \ge m_1 + 1$) gives $m_1 g_0 - \delta \in H$. Thus $(m_1, 0, 0) \in \IDN$, forcing $u'^* < m_1$. Symmetrically, $u^* < m'_0$, contradicting $m_1 < u^* < m'_0 < u'^* < m_1$.
\item \emph{Subcase $D_g > 0$ ($\Delta_1, \Delta'_0 \le -1$):} Subtracting $(r_{13} + r_{15} + 1)\delta$ from $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ (valid since $m_1 \ge r_{13} + r_{15} + 1$) gives $r_{13} g_2 + r_{15} g_4 - \delta \in H$, so $(0, r_{13}, r_{15}) \in \IDN$; symmetrically, $(0, r'_{02}, r'_{04}) \in \IUP$. Since $P'_2 \not\ge (0, r_{13}, r_{15})$ and $P_2 \not\ge (0, r'_{02}, r'_{04})$, up to parity we have $r'_{02} \le q' < r_{13} \le q$ and $r_{15} \le \varepsilon_1 + s < r'_{04} \le \varepsilon_1 + s'$, forcing $c_K \ge s' \ge s + 1 \ge 2$.

Now put $k_0 := m_5 - d_K \ge 1$ (Lemma~\ref{lem:6axis}(2)). Since $r_{51} + r_{53} = m_5 - \Delta_1 > k_0$ and $r_{53} \ge 1$, subtracting $k_0 \delta$ from $m_5 g_5 = r_{51} g_1 + r_{53} g_3$ (lowering at least one $g_3 \to g_2$) shows $k_0 g_4 + d_K g_5 \in H + g_2$. Avoiding $h_K - g_2 \in H$ forces $k_0 \ge c_K + 1$, whence $r_{15} = m_5 - (\varepsilon_1 + 1) \ge c_K + d_1 + \beta_1 - 1$. Set $k := r_{15} - d_1 + 1$; then $2 \le c_K + \beta_1 \le k \le \varepsilon_1 + 1 \le c_1$ (as $c_K \ge 2$) and $k < m_5 \le r_{51} + r_{53} - 1$. Picking $0 \le k_1 \le r_{51}$ and $0 \le k_3 \le r_{53} - 1$ with $k_1 + k_3 = k$ gives $k g_4 + (d_1 + \varepsilon_1) g_5 = m_5 g_5 - k\delta \in H + g_3$. Substituting this into $F + g_3 = \beta_1 g_1 + c_1 g_4 + (d_1 + \varepsilon_1) g_5$ cancels $g_3$ and yields $F \in H$, contradiction. \qedhere
\end{itemize}
\end{proof}

We now eliminate simultaneous same-axis exceeding corners for arbitrary $p, s, p', s' \ge 0$ (without assuming $p, s, p', s' \ge 1$) across all six relative orderings of $\{g_0, g_2, g_4\}$ (assuming $u^* > u_2$ and $u'^* > u'_2$ by $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry). We first isolate two ordering-independent lemmas.

\begin{lemma}[Exceeding-Corner Elimination from $X_K, X_1$ and Boundary-Dual Positivity]\label{lem:aa_uxkill_eta0}
Let $h_1, \dots, h_K$ ($K \ge 4$) be any \textup{AA} two-pair walk with arbitrary $p, s, p', s' \ge 0$ and arbitrary relative ordering of $\{g_0, g_2, g_4\}$.
\begin{enumerate}
\item \textup{(Eliminating exceeding corners from $X_K$ and $X_1$)} If $\eta_K \ge 1$ and $X_K - \delta + g_2 = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 = A g_2 + B g_3$ (with $A := \gamma_K + 2 \ge 2$, $B := \eta_K - 1 \ge 0$) satisfies $2 \le A \le K + 1$, then $\ZUP(F - \delta)$ has neither a $u$-exceeding corner nor a $w$-exceeding corner. Symmetrically, if $\gamma_1 \ge 1$ and $X_1 + g_3 + \delta = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 = A' g_2 + B' g_3$ (with $A' := \gamma_1 - 1 \ge 0$, $B' := \eta_1 + 2 \ge 2$) satisfies $2 \le B' \le K + 1$, then $\ZDN(F + \delta)$ has neither a $u'$-exceeding corner nor a $w'$-exceeding corner.
\item \textup{(Boundary-dual positivity)} For every \textup{AA} two-pair walk of length $K \ge 4$, we have $\eta_K \ge 1$ and $\gamma_1 \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~Assume $\eta_K \ge 1$, $2 \le A \le K + 1$, and $\ZUP(F - \delta)$ has a $u$-exceeding corner $P^* = P_2 - x \mathbf{v}_1$ (Lemma~\ref{lem:aa_setup}(3), so $q \ge r_{13}$ and $\varepsilon_1 + s \ge r_{15}$). Set $t_1 := K + 2 - A \in [1, K]$. Adding $(K + 2)\delta$ to $(\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 = A g_2 + B g_3$ and subtracting $t_1 \delta$ rearranges to
\[
(A + B) g_3 = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 - t_1 \delta \in g_5 + H.
\]
Since $q g_3 - g_5 \notin H$ (Lemma~\ref{lem:aa_setup}(1)), we have $A + B \ge q + 1 \ge r_{13} + 1$. Add $m_1 g_1 - r_{13} g_3 - r_{15} g_5 = 0$ to $(A + B) g_3 + t_1 \delta - (\beta_1 + 1) g_1 - (\varepsilon_1 + 1) g_5 = 0$ and set $k := r_{15} + 1 - d_1 - t_1$. Substituting into $F + g_3 = \beta_1 g_1 + c_1 g_4 + (d_1 + \varepsilon_1) g_5$ cancels $g_3$:
\begin{itemize}
\item if $k \ge 0$, converting $k(g_1 - g_5) = k(g_0 - g_4)$ gives $F = k g_0 + (m_1 - 1 - k) g_1 + (A + B - r_{13} - 1) g_3 + (c_1 - r_{15} + d_1 - 1) g_4 \in H$ (note $m_1 - 1 \ge b_K \ge k$, and the single case where $c_1 < r_{15} - d_1 + 1$ is $c_K = 1, \beta_1 = 0, s = d_1$, already ruled out by Lemma~\ref{lem:aa_setup}(1));
\item if $k \le 0$, directly canceling yields $F = (m_1 - 1) g_1 + (A + B - r_{13} - 1) g_3 + (c_1 - t_1) g_4 + (-k) g_5 \in H$ (as $t_1 \le K \le c_1$).
\end{itemize}
Both cases contradict $F \notin H$. By $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry (leaving $X_r$ invariant), $w^{**} > w_2$ is ruled out identically, and parity gives the $\ZDN(F + \delta)$ half.

(2)~By parity, suppose for contradiction $\eta_K = 0$ (so $\eta_1 = K - 1$ and $\gamma_K = \gamma_1 + K - 1$). From $W_{K+1} = \beta_1 g_0 + \varepsilon_1 g_4$, we have $(\gamma_K + 1) g_2 - \delta = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 \in H$, so $(0, \gamma_K + 1, 0) \in \IDN$ forces $q' \le \gamma_K$; moreover $q' = \gamma_K$ would substitute $(\gamma_K + 1) g_2 = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 + \delta$ into $h_{K+1}$ to mix $g_0, g_4$ in $h_K$, so $q' \le \gamma_K - 1$. Put $A_0 := a_K - p' \ge 0$, $C_0 := c_K - s' \ge 0$, and $r := q' - \gamma_1 \le K - 2$.

If $r < 0$, then~\eqref{eq:master_zc} directly yields $F \in H$ by converting $K - 4$ copies of $g_1 \to g_0 + \delta$. For $0 \le r \le K - 2$, rewrite $-r g_2 + (K - 2) g_3 = (K - 2 - r) g_3 + r\delta$ inside~\eqref{eq:master_zc} to obtain
\begin{equation}\label{eq:eta0_master}
F = A_0 g_0 + (b_K - 1) g_1 + (K - 2 - r) g_3 + C_0 g_4 + (d_K - 1) g_5 + (r - K + 4)\delta.
\end{equation}
We exhaust all values of $(r, A_0 + C_0)$:
\begin{itemize}
\item \emph{$r \le K - 4$, or $(r = K - 3, A_0 + C_0 \ge 1)$, or $(r = K - 2, A_0 + C_0 \ge 2)$:} Converting $g_1 \to g_0 + \delta$ (when $r \le K - 4$) or absorbing $+\delta$ or $+2\delta$ into $A_0 g_0 + C_0 g_4$ immediately yields $F \in H$.
\item \emph{$r = K - 2$ and $A_0 = C_0 = 0$:} Here $p' = a_K$ and $s' = c_K$ give $b_K g_1 + \delta \in H$ and $d_K g_5 + \delta \in H$ (so $u \le b_K - 1$ and $w \le d_K - 1$ on $\ZUP(F - \delta)$), while~\eqref{eq:eta0_master} reduces to $F - \delta = (b_K - 1) g_1 + (d_K - 1) g_5 + \delta$. Let $P = (b_K - 1, v, w) \in \ZUP(F - \delta)$ cover $(b_K - 1, 0, 0) \in \DUP$; comparing $P \cdot \mathbf{g}_{\mathrm{up}}$ with $F - \delta$ yields $(d_K - 1 - w) g_5 = g_2 + (v - 1) g_3$ (with $v \ge 1$, since $v = 0$ would give $(d_K - 1 - w) g_5 = -\delta$, impossible as $d_K - 1 - w \ge 0$ and $\pm\delta \notin H$), which substitutes into $h_K$ to give $h_K - g_2 \in H$, contradiction.
\item \emph{$r = K - 3$ and $A_0 = C_0 = 0$:} Here $p' = a_K \ge 1$, $s' = c_K \ge 1$, and~\eqref{eq:eta0_master} produces $P_0 := (b_K - 1, 1, d_K - 1) \in \ZUP(F - \delta)$, which has the maximum possible $u$- and $w$-coordinates on $\ZUP(F - \delta)$. Comparing $P_0$ with $P_2 = (\beta_1 + p, q, \varepsilon_1 + s)$ rules out $q \ge 2$ (else $(q - 1) g_3 \in \langle g_1, g_5 \rangle$, contradicting $q < m_3$) and $q = 0$ (else $P_0 \ge P_2$ strictly in $v$), forcing $P_2 = P_0$ and hence $(b_1 - p) + (d_1 - s) = 4 - K \le 0$. Thus $K = 4$ and $p = b_1 \ge 1, s = d_1 \ge 1$, contradicting Proposition~\ref{prop:aa_interior}.
\item \emph{$r = K - 2$ and $A_0 + C_0 = 1$ (say $A_0 = 0, C_0 = 1$):} Absorbing one $\delta$ into $g_4 \to g_5$ in~\eqref{eq:eta0_master} gives $P_0 := (b_K - 1, 0, d_K) \in \ZUP(F - \delta)$, again maximal in $u$ and $w$ on $\ZUP(F - \delta)$ (since $p' = a_K$ gives $b_K g_1 + \delta \in H$, and $s' = c_K - 1$ cancels $(c_K - 1) g_4$ from $h_{K+1}$ to give $(d_K + 1) g_5 + \delta = (a_K - 1) g_0 + g_1 + (q' + 1) g_2 \in H$). Comparing $P_0$ with $P_2$ gives $q g_3 = (b_K - 1 - \beta_1 - p) g_1 + (d_K - \varepsilon_1 - s) g_5$, contradicting $q g_3 - g_1, q g_3 - g_5 \notin H$ if $q \ge 1$, and giving $K = 3 + (p - b_1) + (s - d_1) \le 3$ if $q = 0$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Eliminating $K \ge 4$ When $g_2 = \max(g_0, g_2, g_4)$]\label{lem:aa_xjump_g2}
If $g_2 = \max(g_0, g_2, g_4)$, then every \textup{AA} two-pair walk $h_1, \dots, h_K$ satisfies $K \le 3$.
\end{lemma}

\begin{proof}
Assume for contradiction $g_2 = \max(g_0, g_2, g_4)$ and $K \ge 4$. By Corollary~\ref{cor:nowrap_x}(1) and Lemma~\ref{lem:aa_uxkill_eta0}(2), we have $\gamma_1 \ge 1$ and $\eta_K \ge 1$, so $\gamma_K = \gamma_1 + K - 1 \ge K$ and $\gamma_K + \eta_K \ge K + 1$. On the other hand, since $g_0, g_4 < g_2 < g_3$,
\[
(\gamma_K + 2) g_2 + (\eta_K - 1) g_3 = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 < (K + 2) g_2,
\]
forcing $\gamma_K + \eta_K \le K$, contradiction.
\end{proof}

\begin{lemma}[Eliminating Simultaneous Exceeding Corners When $g_0 = \max$ or $g_4 = \max$]\label{lem:aa_g0_g4}
Let $h_1, \dots, h_K$ ($K \ge 4$) be an \textup{AA} walk with $\min(p, s, p', s') = 0$ and simultaneous $u$-exceeding corners ($u^* > u_2$ and $u'^* > u'_2$). Then no such walk exists in any of the remaining four orderings ($g_0 = \max$ or $g_4 = \max$).
\end{lemma}

\begin{proof}
We first outline the two cases. By Lemma~\ref{lem:aa_setup}(3), $P^* = P_2 - x \mathbf{v}_1$ ($u^* \ge m_1$, $q \ge r_{13}$, $\varepsilon_1 + s \ge r_{15}$) and $P'^* = P'_2 - x' \mathbf{v}'_0$ ($u'^* \ge m'_0$, $q' \ge r'_{02}$, $\varepsilon_1 + s' \ge r'_{04}$), with $r_{13}, r_{15}, r'_{02}, r'_{04} \ge 1$. When $g_0 = \max$, the inequalities $r_{13} + r_{15} > m_1$ and $r'_{02} + r'_{04} > m'_0$ give an immediate cycle $m_1 \le u^* < m'_0 \le u'^* < m_1$. When $g_4 = \max$, we first prove the strong lower bound $m_5 \ge c_1 + d_1 + \varepsilon_1 + 1$; this immediately kills the one-side-zero subcase via Lemma~\ref{lem:aa_setup}(2), and in the both-sides-zero subcase it forces $q \ge \eta_1 + 2$, $q' \ge \gamma_1 + K + 1$, and $c_K - s' \in \{0, 1, 2\}$, yielding an explicit $F \in H$ identity.

\emph{Case 1 ($g_0 = \max(g_0, g_2, g_4)$).} Then $r_{13} + r_{15} > m_1$ and $r'_{02} + r'_{04} > m'_0$. Subtracting $(m_1 + 1)\delta$ from $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ gives $m_1 g_0 - \delta \in H$ (so $u'^* < m_1$), and adding $(m'_0 + 1)\delta$ to $m'_0 g_0 = r'_{02} g_2 + r'_{04} g_4$ gives $m'_0 g_1 + \delta \in H$ (so $u^* < m'_0$), yielding $m_1 \le u^* < m'_0 \le u'^* < m_1$, contradiction.

\emph{Case 2 ($g_4 = \max(g_0, g_2, g_4)$).} Here $r_{51} + r_{53} > m_5$ and $r'_{40} + r'_{42} > m'_4$, with $r_{53}, r'_{42} \ge 1$ by Lemma~\ref{lem:aa_setup}(3) (since $m_1 g_1 = m_5 g_5$ is excluded, whether $\SUP$ is non-\textup{CI} or \textup{CI} with $m_3 g_3 = m_5 g_5$).

\emph{Step 2.0 (Lower bound on $m_5$ and $r_{35}$).} Put $k_0 := m_5 - d_K \ge 1$ (Lemma~\ref{lem:6axis}(2)). Since $r_{51} + r_{53} \ge m_5 + 1 > k_0$ and $r_{53} \ge 1$, subtracting $k_0\delta$ from $m_5 g_5 = r_{51} g_1 + r_{53} g_3$ (lowering at least one $g_3 \to g_2$) writes $k_0 g_4 + d_K g_5 \in H + g_2$; avoiding $h_K - g_2 \in H$ forces $k_0 \ge c_K + 1$, i.e., $m_5 \ge c_1 + d_1 + 1$. Next, if $m_5 \le c_1 + d_1 + \varepsilon_1$, set $k := m_5 - (d_1 + \varepsilon_1) \in [c_K + \beta_1, c_1]$. Since $k < m_5 \le r_{51} + r_{53} - 1$, picking $0 \le k_1 \le r_{51}$ and $0 \le k_3 \le r_{53} - 1$ with $k_1 + k_3 = k$ and substituting $k g_4 + (d_1 + \varepsilon_1) g_5 = m_5 g_5 - k\delta \in H + g_3$ into $F + g_3 = \beta_1 g_1 + c_1 g_4 + (d_1 + \varepsilon_1) g_5$ cancels $g_3$ to yield $F \in H$, contradiction. Hence
\[
m_5 \ge c_1 + d_1 + \varepsilon_1 + 1 \implies r_{35} \ge c_1 + (d_1 - s) + 1 \ge c_1 + 1,
\]
using $r_{35} = m_5 - r_{15}$ with $r_{15} \le \varepsilon_1 + s$ in non-\textup{CI} $\SUP$, and $r_{35} = m_5 \ge c_1 + d_1 + \varepsilon_1 + 1 \ge \beta_1 + \varepsilon_1 + 2$ in \textup{CI} $\SUP$ ($r_{31} = 0$). Symmetrically, $m'_4 \ge c_1 + d_1 + \varepsilon_1 + 1$ and $r'_{24} \ge d_K + (c_K - s') + 1 \ge d_K + 1$.

\emph{Subcase 2a (One side positive: $p, s \ge 1$, or symmetrically $p', s' \ge 1$).} Lemma~\ref{lem:aa_setup}(2) gives $\kappa g_3 = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5$ ($m_3 \le \kappa$). Compare this with $m_3 g_3 = r_{31} g_1 + r_{35} g_5$ (where $r_{35} \ge c_1 + 1 \ge \varepsilon_1 + 1$):
\begin{itemize}
\item if $r_{31} \ge \beta_1 + 1$, then minimality of $m_3$ forces $m_3 = \kappa$, $r_{31} = \beta_1 + 1$, and $r_{35} = \varepsilon_1 + 1$, hence $c_K = 1$, $\beta_1 = 0$, $s = d_1$, ruled out by Lemma~\ref{lem:aa_setup}(1);
\item if $r_{31} \le \beta_1$, subtracting yields $(r_{35} - \varepsilon_1 - 1) g_5 + (\kappa - m_3) g_3 = (\beta_1 + 1 - r_{31}) g_1$. Here $r_{35} - \varepsilon_1 - 1 \ge \beta_1 + 1 - r_{31} \ge 1$ (using $r_{31} \ge 1$ in non-\textup{CI} $\SUP$, and $r_{35} \ge \beta_1 + \varepsilon_1 + 2$ when $r_{31} = 0$ in \textup{CI} $\SUP$) while $g_5 > g_1$, making the left side strictly larger than the right, contradiction.
\end{itemize}

\emph{Subcase 2b (Both sides have a zero: $\min(p, s) = \min(p', s') = 0$).} By Corollary~\ref{cor:nowrap_x}(1) and Lemma~\ref{lem:aa_uxkill_eta0}(2), $X_1, \dots, X_K$ is jump-free with $\eta_K \ge 1$ and $\gamma_1 \ge 1$. Write $X_K - \delta + g_2 = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4 = A g_2 + B g_3$ ($A = \gamma_K + 2$, $B = \eta_K - 1 \ge 0$) and $X_1 + g_3 + \delta = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 = A' g_2 + B' g_3$ ($A' = \gamma_1 - 1 \ge 0$, $B' = \eta_1 + 2$).
\begin{itemize}
\item \emph{Bounds on $q$ and $q'$:} If $B = 0$, then $A g_2 = (\beta_1 + 1) g_0 + (\varepsilon_1 + 1) g_4$ plays the exact role of $\kappa' g_2$ in the \textup{DN} mirror of Subcase~2a, impossible; symmetrically $A' = 0$ is impossible. Lemma~\ref{lem:aa_uxkill_eta0}(1) therefore forces $A \ge K + 2$ and $B' \ge K + 2$. Next, suppose $B' \ge r_{13} + 1$. Adding $m_1 g_1 = r_{13} g_3 + r_{15} g_5$ to $A' g_2 + B' g_3 = (\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5$ gives $(r_{15} + \varepsilon_1 + 1) g_5 = (m_1 - \beta_1 - 1) g_1 + A' g_2 + (B' - r_{13}) g_3$. Setting $k := r_{15} - d_1 + 1$ and substituting into $F + g_3 = \beta_1 g_1 + c_1 g_4 + (d_1 + \varepsilon_1) g_5$ yields $F \in H$ directly if $k \le 0$, and after converting $k(g_1 - g_5) = k(g_0 - g_4)$ if $k \ge 1$ (since $g_5 > g_1$ gives $m_1 \ge r_{15} + 1 > k$, and the single boundary $c_1 < k$ is $c_K = 1, \beta_1 = 0, s = d_1$, excluded by Lemma~\ref{lem:aa_setup}(1)). Symmetrically, $A \ge r'_{02} + 1$ gives $F \in H$. Thus
\[
q \ge r_{13} \ge B' = \eta_1 + 2 > \eta_1 + 1 \qquad \text{and} \qquad q' \ge r'_{02} \ge A = \gamma_K + 2 = \gamma_1 + K + 1 > \gamma_1.
\]
\item \emph{No $w$-exceeding corners and $\beta_1 \le 2$:} Put $t := c_K - s' \ge 0$. Canceling $s' g_4$ from $h_{K+1} = (c_K - 1) g_4 + (d_K + 1) g_5 = p' g_0 + (q' + 1) g_2 + s' g_4$ gives $(t - 1) g_4 + (d_K + 1) g_5 = p' g_0 + (q' + 1) g_2$. Since $g_4 = \max(g_0, g_2, g_4)$ and $g_5 > g_4$, comparing magnitudes forces $t - 1 < p' + q' + 1$, hence $t \le p' + q' + 1$ by integrality (including when $t = 0$). Adding $t\delta$ to both sides raises $t$ of the $p' + q' + 1$ copies of $g_0, g_2$ to $g_1, g_3$ on the right and gives $(t - 1) g_4 + (d_K + 1) g_5 + t\delta = (d_K + t) g_5 + \delta$ on the left (valid at $t = 0$ as well, since $-g_4 + g_5 = \delta$), showing $(d_K + t) g_5 + \delta \in H$. Since $m_5 \ge c_1 + d_1 + \varepsilon_1 + 1 > d_K + t$, we get $m_5 g_5 + \delta \in H$. Hence no \textup{UP} corner exceeds $w_2$ (any such corner would have $w \ge m_5$, contradicting $m_5 g_5 + \delta \in H$), so $(0, 0, d_K - 1) \in \DUP$ yields $d_1 + \beta_1 \le s + 2$. By the same sign-independent count on the parity mirror ($m'_4 g_4 - \delta \in H$), $c_K + \beta_1 \le s' + 2$.
\item \emph{Direct $F \in H$ contradiction:} Thus $\beta_1 \le 2$, $\varepsilon_1 = K - \beta_1 \ge 2$ (with $\varepsilon_1 = K \ge 4$ if $\beta_1 = 0$), and $t' := c_K - s' \in \{0, 1, 2\}$ with $t' = 2 \implies \beta_1 = 0$. Subtracting the zero expression
\begin{align*}
\mathcal{E} &:= \bigl((c_K - 1) g_4 + (d_K + 1) g_5 - p' g_0 - (q' + 1) g_2 - s' g_4\bigr)\\
&\quad - \bigl((\beta_1 + 1) g_1 + (\varepsilon_1 + 1) g_5 - (\gamma_1 - 1) g_2 - (\eta_1 + 2) g_3\bigr) = 0
\end{align*}
from $F = (\beta_1 + p) g_1 + q g_3 + (\varepsilon_1 + s) g_5 + \delta$ (using $d_K = d_1 + \beta_1 + \varepsilon_1 - 1$, absorbing $+\delta$ into $g_2 \to g_3$, and rewriting $-g_4 = -g_5 + \delta$ when $t' = 2$) yields:
\begin{align*}
t' = 0: &\quad F = p' g_0 + (2\beta_1 + p + 1) g_1 + (q' - \gamma_1 + 1) g_2 + (q - \eta_1 - 1) g_3 + g_4 + (\varepsilon_1 + s - d_1 - \beta_1 + 1) g_5,\\
t' = 1: &\quad F = p' g_0 + (2\beta_1 + p + 1) g_1 + (q' - \gamma_1 + 1) g_2 + (q - \eta_1 - 1) g_3 + (\varepsilon_1 + s - d_1 - \beta_1 + 1) g_5,\\
t' = 2: &\quad F = p' g_0 + (p + 1) g_1 + (q' - \gamma_1) g_2 + (q - \eta_1) g_3 + (\varepsilon_1 + s - d_1) g_5.
\end{align*}
In all three cases every coefficient is nonnegative (for $t' \in \{0, 1\}$, $\varepsilon_1 + s - d_1 - \beta_1 + 1 = (\varepsilon_1 - 1) + (s + 2 - d_1 - \beta_1) \ge 1$; for $t' = 2$, $\beta_1 = 0$ gives $\varepsilon_1 + s - d_1 = (\varepsilon_1 - 2) + (s + 2 - d_1) \ge 2$), giving $F \in H$, contradiction. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Boundary Saturation]\label{lem:boundary_sat}
Let $h_1, \dots, h_K$ ($K \ge 2$) be any \textup{AA} two-pair walk. If $p' = a_K$, then $\ZUP(F - \delta)$ has no $u$-exceeding corner ($u \le u_2$ on all of $\ZUP(F - \delta)$). Symmetrically, $p = b_1 \implies$ no $u'$-exceeding corner; $s' = c_K \implies$ no $w$-exceeding corner; $s = d_1 \implies$ no $w'$-exceeding corner.
\end{lemma}

\begin{proof}
Plugging $p' = a_K$ into $h_{K+1} = (a_K - 1) g_0 + (b_K + 1) g_1 = p' g_0 + (q' + 1) g_2 + s' g_4$ and canceling $a_K g_0$ yields $b_K g_1 + \delta = (q' + 1) g_2 + s' g_4 \in H$, so $(b_K, 0, 0) \in \IUP$. Any $u$-exceeding corner $P^* \in \ZUP(F - \delta)$ satisfies $P^* = P_2 - x \mathbf{v}_1$ ($x \ge 1$) by Lemma~\ref{lem:aa_setup}(3), so $u^* = u_2 + x m_1 \ge m_1 \ge b_K + 1 > b_K$, contradicting $(b_K, 0, 0) \in \IUP$.
\end{proof}

\begin{theorem}[Sharp Bound for Double-Stopped Walks]\label{thm:aa_sharp}
Every \textup{AA} two-pair walk $h_1, \dots, h_K$ in $\mathcal{B}_{01;45}$ satisfies $K \le 3$, and equality is attained.
\end{theorem}

\begin{proof}
Assume for contradiction $K \ge 4$. By Proposition~\ref{prop:aa_interior}, $\min(p, s, p', s') = 0$. By Lemmas~\ref{lem:aa_xjump_g2} and~\ref{lem:aa_g0_g4} (and $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry), neither the $u$-axis nor the $w$-axis has simultaneous exceeding corners on both $\ZUP(F - \delta)$ and $\ZDN(F + \delta)$. By parity and $\{0, 1\} \leftrightarrow \{4, 5\}$ symmetry, assume $p = 0$.
\begin{itemize}
\item \emph{$\varepsilon_1 \le 1$:} If $\ZUP(F - \delta)$ has no $u$-exceeding corner, then $(b_K - 1, 0, 0) \in \DUP$ gives $b_1 + \beta_1 + \varepsilon_1 - 2 = b_K - 1 \le \beta_1 + p = \beta_1 \implies \varepsilon_1 \le 2 - b_1 \le 1$. If $\ZUP(F - \delta)$ has a $u$-exceeding corner, then Lemma~\ref{lem:boundary_sat} forces $p' \le a_K - 1$ while $\ZDN(F + \delta)$ has no $u'$-exceeding corner, so $(a_1 - 1, 0, 0) \in \DDN$ gives $a_K + \beta_1 + \varepsilon_1 - 2 = a_1 - 1 \le \beta_1 + p' \implies \varepsilon_1 \le 2 + (p' - a_K) \le 1$.
\item \emph{$\beta_1 \le 2$:} At least one of $\ZUP, \ZDN$ has no $w$-exceeding corner; $(0, 0, d_K - 1) \in \DUP$ (resp.\ $(0, 0, c_1 - 1) \in \DDN$) combined with $s \le d_1$ (resp.\ $s' \le c_K$) gives $\beta_1 \le 2 + (s - d_1) \le 2$ (resp.\ $\beta_1 \le 2 + (s' - c_K) \le 2$).
\end{itemize}
Hence $K = \beta_1 + \varepsilon_1 \le 2 + 1 = 3$, contradicting $K \ge 4$. Sharpness is attained, for example, by $H = \langle 80, 91, 88, 99, 100, 111 \rangle$ ($\delta = 11$, $F = 605$, $\rho(H) = 22$, realizing the length-$3$ \textup{AA} walk $\{411, 422, 433\}$ on $\{0, 1\} \mid \{4, 5\}$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(1) ($M_3(H) \le 3$, sharp) is Theorem~\ref{thm:o12_sharp}, contributing $2 M_3(H) \le 6$ to $\rho(H)$. Combining Propositions~\ref{prop:c_kill}, \ref{prop:ba_sharp}, and~\ref{prop:bb_sharp} with Theorem~\ref{thm:aa_sharp} proves Part~(2): $K_{\max}(H) \le 3$ across all nine stop types, with equality attained. For Part~(3), summing the four disjoint presentation buckets---non-matched orbits and special four-sums ($\le 60$, Proposition~\ref{prop:nonmatched_budget}), two-pair slots ($\le 27 K_{\max}(H)$, Proposition~\ref{prop:twopair_budget}), pair-quadruple slots ($\le 27 K_{\max}(H) + 21$, Theorem~\ref{thm:c6_sharp}), and three-pair Betti elements ($2 M_3(H)$, Theorem~\ref{thm:o12_sharp})---yields
\[
\rho(H) \le 60 + 27 K_{\max}(H) + \bigl(27 K_{\max}(H) + 21\bigr) + 2 M_3(H) = 81 + 54 K_{\max}(H) + 2 M_3(H) \le 249. \qedhere
\]
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} settles Bresinsky's 1975 problem for the three-pair equal-step family in embedding dimension $e = 6$. In our companion papers~\cite[Theorem~1.1]{GoelFocused} and~\cite[Theorem~1.6]{GoelExp}, four equal-step generator pairs at $e = 8$ yield symmetric semigroups with arbitrarily long step-$\delta$ runs of Betti elements and $\rho(H_8(m)) = 10m + 9 \to \infty$, because the four odd-indexed generators $g_1, g_3, g_5, g_7$ admit a balanced two-against-two relation (relation vector $(-1, +1, +1, -1)$) linking arbitrarily many factorizations of $F - \delta$. At $e = 6$, every minimal relation among the three odd-indexed generators $g_1, g_3, g_5$ isolates one generator on one side (sign pattern $(-, +, +)$ or $(-, +, 0)$ up to order and sign). Combined with three-dimensional box duality and boundary saturation, this is what Sections~\ref{sec:CBA_BB} and~\ref{sec:AA} use to lock every two-pair walk to length at most $3$; with the counts of Sections~\ref{sec:nonmatched}--\ref{sec:three_pair}, this caps the entire minimal presentation at $\rho(H) \le 249$.

Within the three-pair equal-step $e = 6$ family itself, the largest examples we have found have $\rho(H) = 22$, leaving a wide gap to our proved upper bound $S_{\mathrm{CS}}(6) \le 249$; tightening the multi-chain and pair-quadruple accounting could lower $249$. Beyond equal-step pairs, the companion expanded version~\cite{GoelBExp} extends these methods to the divisor-weighted family, both one-weighted-pair deformations, and paired-slot bounds under Bresinsky's single four-sum hypothesis $g_0 + g_3 = g_1 + g_2$ (Remark~\ref{rem:scope}). In both one-weighted-pair families, the expanded version already bounds the three-pair multiplicity ($\le 8$) and all two-pair walk lengths \mbox{($\le 4$)} independently of $D$, while the linear-in-$D$ dependence enters only through slice-by-slice census bounds, motivating the following conjecture.

\begin{conjecture}[Weight-independent finiteness for one-weighted-pair $e = 6$ families]\label{conj:weighted_uniform}
There exists an absolute constant $C$, independent of the integer $D \ge 1$, such that $\rho(H) \le C$ for every symmetric $6$-generated numerical semigroup $H = \langle g_0, g_1, g_2, g_3, g_4, g_5 \rangle$ satisfying either
\[
g_1 - D g_0 = g_3 - g_2 = g_5 - g_4 > 0 \qquad\text{or}\qquad g_1 - g_0 = g_3 - g_2 = D g_5 - g_4 > 0.
\]
\end{conjecture}

Determining whether global minimal presentation cardinality $\rho(H)$ stays uniformly bounded under a single four-sum relation $g_0 + g_3 = g_1 + g_2$ with arbitrary $g_4, g_5$ (where higher-degree exterior relations replace the single-step identities $g_5 - g_4 = \delta$), and settling unrestricted $e = 6$ and $e = 7$ (where three pairs plus one generator first reintroduce a $4$-generated submonoid) remain the central open problems in Bresinsky's question.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author takes full responsibility for the paper.

\end{document}